\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Alexander zeros of random braids on any number of strands},pdfauthor={Zirun Nie},pdflang={en}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{6\baselineskip}}{}{}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Real}{\operatorname{Re}}

\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Bif}{\operatorname{Bif}}
\newcommand{\DF}{\operatorname{DF}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Lap}{\mathcal L}
\newcommand{\Proj}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Cstar}{\mathbb C^*}
\newcommand{\bn}{\mathcal B_n}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Alexander zeros of random braids\\on any number of strands\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
We prove the weak convergence and right-arc assertions of
Dunfield and Tiozzo's Conjecture 1.6 on random positive
three-braids and disprove both predicted masses.
The limiting mass of the unit circle strictly exceeds
\((5-\sqrt5)/4\). At either end of the left arc its one-sided
density is \(\coth(\pi/\sqrt3)/(8\pi)\). We obtain the same
density by counting roots exactly on the arc, and compute
the contributions of the two crossing signs. Near each endpoint
the two Lyapunov equality curves carry positive continuous
arclength densities. Adjacent sectors have positive mass
giving zero weight to every set of \(\sigma\)-finite length,
and satisfy a planar local law down to every algebraic scale.
On every subarc sufficiently near \(-1\), the left-arc measure
has no \(L^{12}\) density. At the triangle group parameters
we identify the exact local dimension as a two-sided Green
function exponent and find its full asymptotic expansion as
the parameter tends to \(-1\). We obtain a periodic small-disk law and
the Poisson law of the closest roots.
For every fixed number of strands at least three, we prove
almost sure weak convergence for every generating step law of
finite first moment, allowing both signs of crossing. The
limiting potential is the sum of the positive Burau Lyapunov
exponents. We identify a microscopic spacing law and the sharp
scale for spatial averaging on the unitary arc. For three
strands we characterize compactness of the support and find a
\(1/R\) tail at the critical drift.

\section{The limiting measure}

Dunfield and Tiozzo \cite[Conjecture 1.6]{DT} ask whether the
Alexander zeros of the closures of a random positive three-braid
converge almost surely in distribution. They choose each of
\(\sigma_1,\sigma_2\) independently with probability \(1/2\).
Their Theorem 1.19 proves convergence on an open set. Extending
their argument to the whole plane requires a condition on the
area of a Lyapunov level set \cite[Conjecture 8.24 and Proposition
8.25]{DT}. At the 2025 ICERM workshop \emph{Links in Dimensions
3 and 4}, Dunfield also asked about more strands and braids with
negative crossings \cite[slides 8, 13 and 14]{ICERM}.

Here is the difficulty already in dimension two. If \(B\) is a
reduced Burau matrix, then
\[
             \det(I-B)=1-\tr B+\det B .
\]
When the trace and the constant have the same exponential scale,
knowing their growth rates leaves open an exponentially accurate
cancellation. More strands introduce further ties. For signed
crossings even the degree used to normalize the zero count needs
to be determined. We treat all ties at once by testing a short
random initial product against the rest of the word. An integer
resultant converts a simultaneous small-value event into exact rank
loss at one nearby parameter. The same test over a field of rational
functions detects the lowest and highest powers of the determinant.

\subsection{Random braids and exterior powers}

Let \(\bn\) be the braid group on \(n\ge3\) strands and put
\(d=n-1\). Let \(X_1,X_2,\ldots\) be independent with a common
finitely supported probability law \(\mu\) on \(\bn\). Assume
that its support generates \(\bn\) as a group. In Section~\ref{sec:moment} we relax finite support to a first moment assumption
and explain the difference on two strands. Write
\[
 W_N=X_1\cdots X_N,\qquad e_N=e(W_N),\qquad
 \delta=\E e(X_1),
\]
where the exponent homomorphism \(e\) sends each standard
generator to \(1\). Let \(\Delta_N\) be the one-variable Alexander
polynomial of the oriented closure of \(W_N\). For a nonzero
Laurent polynomial we call the difference between the highest and
lowest exponents its span. Write \(r_N\) for the span of \(\Delta_N\)
and, when \(r_N>0\), set
\[
 \nu_N=\frac1{r_N}\sum_{\substack{z\in\Cstar\\\Delta_N(z)=0}}
            \operatorname{mult}_z(\Delta_N)\,\delta_z ,
\]
where \(\delta_z\) is a unit point mass. This definition is
invariant under multiplication by \(\pm t^a\). When the
polynomial is identically zero or has span zero, set \(r_N=0\)
and choose \(\nu_N=\delta_1\) by convention.

Use the reduced Burau representation \(B_t\) from
Section~\ref{sec:burau}. For a complex \(d\times d\) matrix \(T\),
put
\[
 K(T)=\max_{0\le j\le d}\norm{\bigwedge\nolimits^j T}
     =\prod_{i=1}^d\max(1,s_i(T)),
\]
where \(s_1\ge\cdots\ge s_d\) are its singular values, the norms
are Euclidean operator norms and the zeroth exterior power is \(1\).
For \(t\in\Cstar\) define
\begin{equation}\label{eq:chi}
\begin{aligned}
 \chi(t)&=\lim_{N\to\infty}\frac1N\E\log K(B_t(W_N))
        =\max_{0\le j\le d}\lambda_j(t),\\
 \lambda_j(t)&=\lim_{N\to\infty}\frac1N
      \E\log\norm{\bigwedge\nolimits^j B_t(W_N)} .
\end{aligned}
\end{equation}
Kingman's theorem \cite{Kingman} gives the corresponding almost
sure limits at each fixed parameter. The numbers \(\lambda_j\)
are partial sums of the ordered Lyapunov exponents. Thus \(\chi\)
is the sum of the positive ones. In particular
\(\lambda_0=0\) and \(\lambda_d(t)=\delta\log|t|\).

For \(v=0,\infty\) use the absolute value
\(|f|_v=\exp(-\ord_v f)\) on \(\Q(t)\), with \(|0|_v=0\).
The logarithms are minus the lowest exponent and the highest
exponent, respectively, for nonzero Laurent polynomials. Use
the maximum entry norm in the definition of \(K_v\) on matrices
over this field. Set
\begin{equation}\label{eq:kappa}
 \gamma_v=\lim_{N\to\infty}\frac1N\E\log K_v(B_t(W_N)),
 \qquad \kappa=\gamma_0+\gamma_\infty .
\end{equation}
These norms are submultiplicative, so the same limit theorem
applies. Here and below \(\Lap\) denotes the distributional
Laplacian in the plane, with \(\Lap\log|t|=2\pi\delta_0\).

\begin{theorem}\label{th:main}
We have \(\kappa>0\) and \(\gamma_\infty-\gamma_0=\delta\).
Almost surely \(\Delta_N\) is eventually nonzero,
\(r_N/N\to\kappa\), and
\begin{equation}\label{eq:limit}
 \nu_N\ \longrightarrow\ \nu=\frac{1}{2\pi\kappa}\Lap\chi
 \qquad\text{weakly on }\Cstar .
\end{equation}
The function \(\chi\) is subharmonic there. The limit is an
atomless probability invariant under \(t\mapsto1/t\).
Convergence also holds on \(\C\) upon assigning zero mass to
the origin. If the steps are positive braids, then
\(\kappa=\delta>0\), \(r_N=e_N-d\) eventually almost surely,
and \(\nu\) is supported in a compact annulus.
\end{theorem}

The drift and all exponents above are per random step. For the
two equally likely positive generators in \(\mathcal B_3\) the
formula reads
\[
  \nu=\frac1{2\pi}\Lap\max\{0,\lambda_1(t),\log|t|\},
\]
as proposed in \cite[Section 1.17]{DT}. The extension across
the exceptional level set uses no area hypothesis.

\begin{theorem}\label{th:arc}
On the open arc \(A_n=\{e^{\ii\theta}:|\theta|<2\pi/n\}\) one has
\[
       \nu|_{A_n}=\frac{|\delta|}{2\pi\kappa}\,d\theta,
       \qquad \nu(A_n)=\frac{2|\delta|}{n\kappa}.
\]
Almost surely \(\nu_N(I)\to\nu(I)\) for every subarc
\(I\subset A_n\), including \(A_n\) itself.

If \(\delta\ne0\), every compact subarc \(J\subset A_n\) has
a deterministic open neighborhood in which almost surely all
Alexander zeros lie on the unit circle for all sufficiently
large \(N\). At the same time, for every subarc \(I\subset J\)
of angular length \(L\),
\[
            \left|r_N\nu_N(I)-\frac{|e_N|L}{2\pi}\right|\le d.
\]
For finitely supported laws these two conclusions hold with
failure probability at most \(Ce^{-cN}\) for each fixed \(J\).
\end{theorem}

For positive steps this gives mass \(2/n\). In particular it gives
the right-arc assertion of \cite[Conjecture 1.6(C2)]{DT}. The
convergence of counts \emph{on} the arc needs a separate argument,
since weak convergence alone permits nearby zeros to move onto the
arc in the limit. We use a martingale decomposition of the radial
derivative to control the matrix product on a neighborhood of
the arc, then count eigenvalue crossings with their signs.
The same argument gives a microscopic limit. Locally the
zeros lie on \(d\) asymptotically periodic sequences. After
centering at the determinant phase their offsets at a regular
point have the eigenangle law of a Haar special unitary matrix
(Theorem~\ref{th:micro}).

Averaging the observation point over an interval introduces a
second scale. Let the interval vary within a compact interval
of positive regular angles, and suppose the exponent drift is
nonzero. At angular scale \(1/N\) the local roots seen by a
uniform center have the limiting law of the periodically
repeated eigenangles of a Haar unitary matrix, scaled by
\(d/|\delta|\), precisely when the averaging interval is long
compared to \(N^{-1/2}\) (Theorem~\ref{th:spatial}, convergence
in probability for the law given the braid). This criterion
comes from a quadratic spectral radius estimate at several
parameters. The exponent two persists for all tensor orders.

\subsection{The support on three strands}

For \(n=3\) let \(Z=(\sigma_1\sigma_2)^3\). The quotient
\(\mathcal B_3/\langle Z\rangle=\PSL_2(\Z)\) is the free product
of the cyclic groups generated by the images
\(a=\sigma_1\sigma_2\sigma_1\) of order two and
\(y=\sigma_1\sigma_2\) of order three. Let \(R_N\) count the
syllables \(y^{\pm1}\) in the reduced free product word of
\(W_N\). The limit \(\rho=\lim R_N/N\) exists almost surely and
in mean by subadditivity.

\begin{theorem}\label{th:tails}
For every such three-strand walk, \(\rho>0\) and
\(\kappa=\max(\rho,|\delta|)\). The support of \(\nu\) lies
in a compact annulus if and only if \(|\delta|\ne\rho\).
When \(|\delta|=\rho\) there is a constant \(b>0\) such that
\[
   \nu\{|t|>R\}=\frac{b}{\pi\kappa R}+O(R^{-2}).
\]
In this critical case the support near zero in \(\Cstar\) is a
punctured real-analytic arc through zero. The constant \(b\) is
the almost sure limiting
number per step of transitions from \(y a\) to \(y^{-1}a\) in
the reduced word.
\end{theorem}

For example, take \(X=Z^J g\), where \(g\) is uniform on the
four signed generators and \(J\) is an independent Bernoulli
variable of parameter \(0\le p<1\). We find \(\rho=1/4\),
\(\delta=6p\) and \(b=1/16\). The critical value is \(p=1/24\),
with tail \(1/(4\pi R)+O(R^{-2})\).

We also determine the support in terms of the discrete faithful
locus when the steps project to semigroup generators of
\(\PSL_2(\Z)\). This includes the original positive walk.
The support then contains an open neighborhood of every
\(t\) on the unit circle with \(\Real t<-1/2\) and \(t\ne-1\)
(Theorem~\ref{th:support}). Thus a picture consisting of the
unit circle and finitely many simple or rectifiable curves misses
part of the support. The conjectured description by the unit
circle and the Lyapunov equality set in \cite[Section 1.17]{DT}
also fails. The negative real crossing inside the unit
disk lies between \(-0.78139\) and \(-0.78138\) for the original
walk (Corollary~\ref{cor:real}). The word “continuous” in
\cite[Conjecture 1.6(C1)]{DT} allows space-filling curves.
Our result distinguishes the regular-curve interpretation from
that literal formulation.

\begin{theorem}\label{th:excess}
For the uniform positive walk on \(\sigma_1,\sigma_2\), let
\(A_L=\{t\in S^1:\Real t<-1/2\}\). Almost surely
\begin{align*}
 \nu(A_L)&\ge\liminf_N\nu_N(A_L)>\frac{7-3\sqrt5}{12},\\
 \nu(S^1)&\ge\liminf_N\nu_N(S^1)>\frac{5-\sqrt5}{4}.
\end{align*}
Every nondegenerate subarc \(I\) of \(A_L\) satisfies
\(\liminf_N\nu_N(I)>0\) on the same event.
\end{theorem}

This disproves both numerical predictions for the left arc
and the circle in \cite[Conjecture 1.6(C2)]{DT} and strictly
improves the corresponding almost sure bounds of
\cite[Corollary 1.16]{DT}. Those bounds come from a signature
calculation. In Section~\ref{sec:excess} we recover the same
numbers by counting signed crossings of a trace equation.
A finite word produces a crossing of the opposite sign.
The issue is to keep it under random extensions on both sides
and under the final closing condition for the braid. We solve
this by tracking a localized solution of the transfer equation
at a sequence of increasing lengths. Its maximum identifies
the location of the original finite word to bounded error.
This gives linearly many distinct crossings and a strictly
positive excess almost surely. The exact mass and the
absolute continuity of the measure on the entire left arc
remain open. We give a local answer to the arclength question
(C3) on the equality curves and show that positive mass escapes
every countable union of finite-length curves.

The mass on the left arc is particularly small near its
midpoint. There is a sharp asymptotic both for the limiting
measure in the plane and for the first zero in a sample.
We use natural logarithms and Euclidean disks.

\begin{theorem}\label{th:nearest}
For the uniform positive three-braid walk put
\(p=(\sqrt5-1)/2\) and \(b_0=|\log p|\).
There is a continuous, positive, nonconstant function
\(\mathcal P\) of period one, given by
\eqref{eq:profile} below, such that as \(s\downarrow0\),
\[
 \nu(B(-1,s))=p^{2\pi/s}
                \big(\mathcal P(2\pi/s)+o(1)\big).
\]
The same formula holds for \(\nu(A_L\cap B(-1,s))\).
Almost surely, if \(d_N\) is the distance from \(-1\) to the
nearest Alexander zero, then
\[
               \frac{2\pi}{d_N}=\frac{\log N}{b_0}
                                     +O(\log\log N).
\]
The same conclusion holds when the minimum is restricted to
zeros lying on the unit circle.

\end{theorem}

The constant is determined by a longest run in the reduced
modular word. An uninterrupted run of length \(m\) can produce
a zero at distance \((2\pi+o(1))/m\). To prove the opposite
bound we control complex parameters simultaneously for all
products whose runs are shorter than the critical length.
Theorem~\ref{th:poisson} gives the fluctuations on the scale
of a bounded change in \(2\pi/d_N\). The offsets are sums of
two continued fractions determined by the runs on either side.

\subsection{The two ends of the left arc}

The distribution near a primitive cube root is quite different
from that near \(-1\). Let \(I_\ell\) be the segment of \(A_L\)
of arclength \(\ell\) starting at this endpoint. For the original
uniform positive three-braid walk we obtain
\[
 \nu(I_\ell)=\frac{\coth(\pi/\sqrt3)}{8\pi}\ell+o(\ell).
\]
The same coefficient occurs almost surely for the lower and
upper limits of \(N^{-1}\) times the number of actual roots
on \(I_\ell\), with separate formulas for the two signs
(Theorem~\ref{th:trueline}). The distinction matters. Under a
planar weak limit a pair of roots approaching the circle from
opposite sides can contribute twice to the line measure even
if both miss the circle at every finite step.

We compute the line part of a rescaled planar limit and then
recover it from actual crossings. For the latter calculation we
normalize the squared amplitudes of each closed trajectory to
sum to one. This allows all possible centers to be counted.
After passage to a matrix diffusion, the two sides of a
trajectory give independent exponential functionals. A time
change yields the characteristic function
\((\xi/\sinh\xi)^2\) for the random part of the weighted
crossing formula.

There is also mass of a different kind. Near either endpoint
the Lyapunov equality set proposed in \cite[Section 1.17]{DT}
consists of two regular arcs off the circle, each carrying a
positive continuous arclength density
(Theorem~\ref{th:cubic}). Between these curves and the left
arc there is positive mass vanishing on every set of
\(\sigma\)-finite length. Theorem~\ref{th:planar} determines
the mass of shrinking disks in these sectors down to every
fixed power of their distance to the endpoint. These results
concern the local equality curves and nearby sectors.
Regularity on the entire equality locus is still open.

At the opposite end of each half of \(A_L\), close to \(-1\),
even though the total mass decays exponentially in the reciprocal
radius, every subarc contains a dense set of points with upper
local dimension strictly below \(11/12\). Thus there is no
\(L^{12}\) density on any such subarc
(Theorem~\ref{th:pressure}). We obtain these points by matching
a reduced word with its transpose. The same family of matches
gives a quantitative obstruction to bounded density on a
longer interval.

At \(t=-\exp(\pm2\pi\ii/m)\), \(m\ge7\), the specialized
projective representation is a hyperbolic triangle group.
Here the planar measure, its restriction to the circle
and the proportions of simple roots on the circle have the
same local exponent (Theorem~\ref{th:triangle}).
For the upper bound, we compare the Riesz measure of a
Lyapunov exponent with a collision probability for two
stationary directions (Proposition~\ref{pr:green}). For the
lower bound, we realize paths to inverse group elements
and control their matrices on a complex disk. The two
bounds meet because both involve products of the forward
and reverse Green functions. Their common exponent has an
asymptotic expansion in even powers of \(1/m\), with leading
term strictly between \(1/2\) and \(11/12\)
(Theorem~\ref{th:degenerate}). We distinguish returns created
by the triangle relation from those contributed by the two
sides of a retraced path. In a regular tiling by \(m\)-gons,
all but an \(O(1/m)\) proportion of the turns on a simple
cycle have the same sign. This gives an exponentially small
error in passing from group elements to labeled products.

\section{Burau matrices and algebraic escape}\label{sec:burau}

Use the standard basis \(e_i\) of \(\C^d\) with dual basis
\(e_i^*\), setting missing covectors at the ends equal to zero.
Our reduced Burau matrices are
\[
 B_i=B_t(\sigma_i)
   =I+e_i\bigl(t e_{i-1}^*-(1+t)e_i^*+e_{i+1}^*\bigr).
\]
They have determinant \(-t\). The classical closed braid formula
\cite[Sections 3.1--3.4]{KT} gives
\begin{equation}\label{eq:burau}
 D_N(t)=\det(I-B_t(W_N))\doteq H_n(t)\Delta_N(t),\qquad
 H_n(t)=1+t+\cdots+t^{n-1},
\end{equation}
where \(\doteq\) means equality up to \(\pm t^j\).
The representation preserves a form in the sense of Squier
\cite{Squier}. For clarity, if \(t\ne-1\), put
\[
 v_i=e_i^*-\frac{t e_{i-1}^*+e_{i+1}^*}{1+t},\quad
 V(t)=(v_i)_{i=1}^d,\quad P_i=e_i v_i .
\]
Here \(v_i\) are rows. Then \(P_i^2=P_i\),
\(B_i=I-(1+t)P_i\), and
\[
 (1+t)^d\det V(t)=H_n(t),\qquad
 B_{1/t}(w)^{\mathsf T}V(t) B_t(w)=V(t).
\]
The first identity follows by the tridiagonal determinant
recurrence. For the second use \(V(1/t)^{\mathsf T}=V(t)\)
and \(P_i(1/t)^{\mathsf T}V(t)=V(t)P_i(t)\) on generators.
For the difference-coordinate version of the closed braid
formula one can use the transposed generators instead. Indeed
the symmetric matrix
\(S=\operatorname{diag}(1,t^{-1},\ldots,t^{1-d})V(t)\)
satisfies \(SB_i=B_i^{\mathsf T}S\) over \(\Q(t)\).
We use a Laurent representative of \(\Delta_N\) with integral
exponents, removing any overall half power from a symmetric
normalization. Taking determinants of \(I-B_t(w)\) over
\(\Q(t)\) now yields
\begin{equation}\label{eq:recip}
 D_N(t)=(-1)^d(-t)^{e_N} D_N(1/t).
\end{equation}
On the unit circle \(V(t)\) is Hermitian. Conjugating by a
diagonal unitary makes its off-diagonal entries equal to
\(-1/|1+t|\). The sine basis then gives eigenvalues
\[
 1-\frac{\cos(j\pi/n)}{\cos(\theta/2)},\qquad
 1\le j\le d,\quad t=e^{\ii\theta},\quad -\pi<\theta<\pi .
\]
In particular the form is positive definite on \(A_n\).

\subsection{The normalized image}

Choose \(u^d=-t\) and put \(G_t(w)=u^{-e(w)}B_t(w)\in\SL_d(\C)\).
Write \(q=\ord(-t)\) for the multiplicative order, allowing
\(q=\infty\). Denote by \(\mathcal R\) the set of \(t\in\Cstar\)
satisfying
\[
  H_n(t)\ne0,\qquad q>2,\qquad (n-2)(q-2)>4 .
\]
It omits only finitely many points of \(\Cstar\). For parameters
of infinite order the relevant density also follows from Doty
and Giaquinto \cite[Theorem 5.2]{DG}. For stronger arithmetic
statements at roots of unity in specific ranges, and the
symplectic case at \(-1\), see Venkataramana \cite{Ven}.
We include an elementary proof to identify the exceptional
parameters used below.

\begin{proposition}\label{pr:dense}
For \(t\in\mathcal R\), \(G_t(\bn)\) is Zariski dense in
\(\SL_d(\C)\). At \(t=-1\) with \(n\) odd it is Zariski dense
in a symplectic group if \(u=1\). At each remaining point of
\(\Cstar\) either \(H_n(t)=0\) or the unnormalized image is finite.
\end{proposition}

\begin{proof}
Suppose \(H_n(t)\ne0\) and \(q>2\). The Lie algebra generated
by the \(P_i\) is \(\mathfrak{gl}_d\). Indeed,
\[
 [P_i,[P_i,P_j]]
   =P_iP_j+P_jP_i-2\tr(P_iP_j)P_i .
\]
Together with the first commutator this supplies both products,
hence \(e_i v_j\) for adjacent \(i,j\). Continuing along the chain
uses
\[
 [e_i v_j,e_j v_k]=e_i v_k-v_k(e_i)P_j .
\]
The \(v_i\) are a basis, as required. The same computation implies
irreducibility of the group on \(\C^d\).

The Lie algebra of the Zariski closure of \(G_t(\bn)\) is stable
under \(\operatorname{Ad}(G_t(\sigma_i))\). On the splitting
into the image and kernel of \(P_i\), this adjoint action has
eigenvalues \(1,-t,(-t)^{-1}\), respectively on the diagonal
and the two off-diagonal blocks. They are distinct. The operator
\(\operatorname{ad}(P_i)\), with corresponding eigenvalues
\(0,1,-1\), is a polynomial in that action. The Lie algebra of
the closure is therefore an ideal of \(\mathfrak{sl}_d\).
If the image is infinite, this ideal is nonzero, hence all of
\(\mathfrak{sl}_d\), which gives the asserted density.

For \(q=\infty\) already the eigenvalue ratio of one generator
has infinite order. For finite \(q>2\), conjugate the cyclotomic
field so that \(-t'=\exp(2\pi\ii/q)\). The scalar normalization
has finite order, so finiteness would imply finiteness of the
unnormalized image at \(t'\). When \((n-2)(q-2)>4\) one has
\(|\Arg t'|=\pi-2\pi/q>2\pi/n\), and \(V(t')\) is indefinite.
A finite group preserves a positive definite Hermitian form by
averaging. Irreducibility forces any invariant Hermitian form to
be a real multiple of it, a contradiction.

If \(q\ge2\) and \((n-2)(q-2)<4\), all field conjugates have
\(|\Arg t'|\le\pi-2\pi/q<2\pi/n\). Every conjugate image is
bounded by unitarity in a fixed positive form. The matrix entries
are algebraic integers in one cyclotomic field with all conjugates
bounded. There are only finitely many possibilities, by bounding
the coefficients of their minimal polynomials. Equality occurs
only for \((n,q)=(3,6),(4,4),(6,3)\), each with \(H_n(t)=0\).

It remains to treat \(t=-1\). For even \(n\) this is a root of
\(H_n\). For odd \(n\), let \(\Omega\) have superdiagonal \(1\),
subdiagonal \(-1\) and other entries zero. It is nonsingular since
\(d\) is even. The matrices \(B_i=I+e_i e_i^{\mathsf T}\Omega\)
preserve \(\Omega\). Their powers put the one-parameter unipotent
subgroups in the closure, hence \(e_i e_i^{\mathsf T}\Omega\)
in its Lie algebra. Brackets for adjacent indices give
\((e_i e_j^{\mathsf T}+e_j e_i^{\mathsf T})\Omega\) up to sign.
Bracketing such a term with \(e_{j+1}e_{j+1}^{\mathsf T}\Omega\)
for \(i<j\) replaces \(j\) by \(j+1\), since
\(\Omega_{i,j+1}=0\). This spans the symplectic Lie algebra,
and \(\Sp(\Omega,\C)\) is connected.
\end{proof}

\subsection{Uniform estimates for algebraic sets}

We will evaluate random products at parameters that vary with a
family of possible prefixes. Uniformity in the parameter and in
the defining equations is essential.

\begin{lemma}\label{lem:escape}
Let \(G=\SL_d(\C)\) for \(t\in\mathcal R\), or
\(G=\Sp(\Omega,\C)\) at the odd-strand value \(t=-1\), with
\(u=1\) there. Given a degree bound \(D\), there are
\(C,c>0\), uniform in these parameters and in the choice of
root \(u\) on \(\mathcal R\), such that for every proper closed
algebraic subset \(Y\subset G\) of degree at most \(D\),
\[
         \Proj\{G_t(W_k)\in Y\}\le C e^{-ck}.
\]
\end{lemma}

\begin{proof}
Let \(S\) be the normalized image of the step support and let
\(p>0\) be the least step probability. By
Proposition~\ref{pr:dense} and Becker and Breuillard
\cite[Proposition 3.3]{BB}, the set \(S^m S^{-m}\) generates a
Zariski-dense subgroup for some \(m\) bounded in terms of the
dimension of \(G\). We may use a common \(m\), since these sets
increase with \(m\). If \(S^m\) were contained in a coset of a
proper algebraic subgroup, \(S^m S^{-m}\) would be contained in
a proper conjugate subgroup. Hence every such coset misses an
atom of the \(m\)-step law of mass at least \(p^m\). Theorem 1.3
of \cite{BB} gives the estimate for independent blocks of \(m\)
steps. Conditioning on fewer than \(m\) last steps translates
\(Y\) by an invertible linear map and preserves its degree.
\end{proof}

\section{From small determinants to exact rank loss}

Our probability estimate uses a simultaneous lower bound in one
variable. The family in the lemma may be arbitrarily large. Write
\(\|Q\|_1\) for the sum of absolute values of the coefficients.

\begin{lemma}\label{lem:near}
Given \(B,D>0\), choose \(A>2BD+1\). Let \(\mathcal Q\) be
a finite family of integer polynomials of degree at most \(Dk\)
and coefficient norm at most \(e^{Bk}\). If for some \(t\in\C\)
\[
                    |Q(t)|\le e^{-Ak^2}\qquad(Q\in\mathcal Q),
\]
then, for all sufficiently large \(k\), the family has a common
zero \(\alpha\) with \(|\alpha-t|\le e^{-Ak/D}\).
At any fixed algebraic \(t\) a bound \(e^{-A_t k}\) with
\(A_t\) sufficiently large already implies \(Q(t)=0\) for all
\(Q\in\mathcal Q\).
\end{lemma}

\begin{proof}
We can take \(\alpha=t\) if every member vanishes identically.
Otherwise nonzero constants are excluded. Choose the closest zero
\(\alpha\) to \(t\) among all nonzero members, and let \(P\)
be one having that zero. The leading coefficient has modulus at
least one, so the product formula for \(P(t)\) gives the claimed
distance. Write \(F\) for the primitive integral minimal
polynomial of \(\alpha\). For the Mahler measure
\(M(F)=|\operatorname{lc}(F)|\prod_{F(\xi)=0}\max(1,|\xi|)\),
multiplicativity, Gauss's lemma and Jensen's formula give
\[
                 M(F)\le M(P)\le\|P\|_1\le e^{Bk}.
\]
If \(Q(\alpha)\ne0\), the resultant of \(F,Q\) is a nonzero
integer. Bounding every factor other than \(Q(\alpha)\) in its
product formula gives
\[
 1\le |\operatorname{Res}(F,Q)|
   \le M(F)^{\deg Q}\|Q\|_1^{\deg F-1}|Q(\alpha)| .
\]
Each zero \(\beta\) of \(Q\) satisfies
\(|\alpha-\beta|\le2|t-\beta|\), by the nearest-zero choice.
It follows that
\[
     |Q(t)|\ge 2^{-\deg Q}|Q(\alpha)|
              \ge 2^{-Dk}e^{-2BDk^2},
\]
a contradiction. For the last assertion use the same resultant
inequality with \(F\) the fixed minimal polynomial of \(t\).
\end{proof}

\subsection{A short random prefix}

For a braid \(P\), flatten the matrix entries in the vector
\[
 F_t(P)=\bigl(1,B_t(P),\ldots,\bigwedge\nolimits^{d-1}B_t(P)\bigr)
                \in\C^M,\qquad
 M=\sum_{j=0}^{d-1}\binom dj^2 .
\]
We omit the last exterior power, since it is a scalar determined
by \(e(P)\). For a fixed integer \(a\) and suffix \(S\), let
\[
 \ell_{a,S,t}(x)=\bigl(1+(-1)^d(-t)^{a+e(S)}\bigr)x_0
     +\sum_{j=1}^{d-1}(-1)^j
       \tr\bigl(x_j\bigwedge\nolimits^j B_t(S)\bigr).
\]
If \(e(P)=a\), this gives the identity
\begin{equation}\label{eq:linear}
      \det(I-B_t(PS))=\ell_{a,S,t}\bigl(F_t(P)\bigr).
\end{equation}

For \(z\in\mathcal R\), a proper linear subspace \(L\subset\C^M\)
and any \(a\), Lemma~\ref{lem:escape} implies
\begin{equation}\label{eq:span}
 \Proj\{e(W_k)=a,\ F_z(W_k)\in L\}\le C e^{-ck}.
\end{equation}
Indeed, take \(u^d=-z\). As \(g\) ranges over \(\SL_d(\C)\) the
vectors
\[
     \bigl(1,u^a g,\ldots,u^{a(d-1)}\bigwedge\nolimits^{d-1}g\bigr)
\]
span \(\C^M\). This follows by Schur orthogonality on
\(\operatorname{SU}(d)\), since its exterior powers of orders
\(0,\ldots,d-1\) are irreducible and pairwise inequivalent.
Equivalently, a linear relation among these minors would give a
polynomial of degree less than \(d\) vanishing on \(\det g=1\),
hence a multiple of \(\det g-1\). The minors of any given order
are linearly independent by their row and column sets. A nonzero
linear functional annihilating \(L\) thus defines a proper
algebraic test of uniformly bounded degree on the normalized
group. Apply the test to \(G_z(W_k)\) without conditioning on
the exponent. On the event \(e(W_k)=a\) it evaluates the
desired row.

Choose word representatives of the finitely many steps with at
most \(l\) letters. For a prefix \(P\) of \(k\) steps,
\(|e(P)|\le lk\). All entries of \(F_t(P)\) are integral Laurent
polynomials with exponents in \([-Ck,Ck]\) and coefficient norm
at most \(e^{Ck}\). This follows by multiplying the fixed
exterior power matrices of the steps with the coefficient norm
on each entry. The same bounds, with larger \(C\), hold for
all determinants of \(M\) such rows.

\begin{theorem}\label{th:det}
For each compact \(T\subset\mathcal R\) there are constants
\(A,C,c>0\) such that for \(1\le k\le N\) and each \(t\in T\),
\begin{equation}\label{eq:dettail}
 \Proj\{|D_N(t)|\le e^{-Ak^2}K(B_t(W_N))\}\le Ce^{-ck}.
\end{equation}
For each fixed algebraic \(t\in\mathcal R\), and also for
\(t=-1\) when \(n\) is odd, the threshold can be replaced by
\(e^{-A_t k}\) times the same norm. At the two valuations one has
\begin{equation}\label{eq:valuetail}
 \Proj\{|D_N|_v\le e^{-Ak}K_v(B_t(W_N))\}\le Ce^{-ck}.
\end{equation}
\end{theorem}

\begin{proof}
Fix \(k,N\), expose the suffix \(S=X_{k+1}\cdots X_N\) and
retain \(P=W_k\) as an independent random prefix. Fix also a
possible exponent \(a\). Constants below may depend on \(T\),
\(n\) and \(\mu\), never on \(S\) or \(N\). We use the maximum
coefficient norm for the linear functional. Uniformly on \(T\),
\begin{equation}\label{eq:norm}
 K(B_t(PS))\le e^{Ck}K(B_t(S)),\qquad
 \|\ell_{a,S,t}\|\ge e^{-Ck}K(B_t(S)).
\end{equation}
The first estimate uses submultiplicativity. The trace terms see
each interior exterior power up to a dimension constant. To
check the two remaining terms set \(R=|t|^{e(S)}\) and
\(U=|t|^a\in[e^{-Ck},e^{Ck}]\).
If \(UR\le1/2\) or \(UR\ge2\), the scalar coefficient has modulus
at least \(\max(1,UR)/2\). Otherwise \(R\) and its reciprocal
are bounded by \(2e^{Ck}\), and
\(\norm{B_t(S)}\ge R^{1/d}\). Order one is available since
\(d\ge2\).

\emph{Complex parameters.}
Call a possible prefix of exponent \(a\) bad if it satisfies
the inequality inside \eqref{eq:dettail}. By
\eqref{eq:linear} and \eqref{eq:norm}, on all these rows
\[
      |\ell_{a,S,t}(F_t(P))|\le
          e^{-Ak^2+C'k}\|\ell_{a,S,t}\| .
\]
Consider the full family of \(M\)-row determinants of bad
prefixes as Laurent polynomials in a new parameter \(z\).
At \(z=t\) replace the column of largest functional coefficient
by the linear combination of columns given by \(\ell_{a,S,t}\).
This multiplies the determinant by that coefficient. All the
other columns are bounded by \(e^{Ck}\). Expanding along the
new column and clearing negative powers by \(z^{O(k)}\) gives
integer polynomials with
\[
    |Q(t)|\le e^{-Ak^2+O(k)},\qquad
    \deg Q\le Dk,\qquad \|Q\|_1\le e^{Bk}.
\]
Choose \(A\) sufficiently large in Lemma~\ref{lem:near}. At a
single \(\alpha\) exponentially close to \(t\), every determinant
vanishes. If there are fewer than \(M\) rows take \(\alpha=t\).
For large \(k\) we have \(\alpha\in\mathcal R\) uniformly on
\(T\). Thus \(F_\alpha(P)\) for all the bad prefixes of exponent
\(a\) lie in one proper linear subspace. Both the parameter and
the subspace are fixed by the family of possible bad prefixes
once \(t,a,S\) are fixed. They are chosen before sampling \(P\).
Applying \eqref{eq:span} at \(\alpha\) bounds the probability by
\(Ce^{-ck}\). Sum over the at most \(2lk+1\) exponents, decrease
\(c\), and average over \(S\). Finitely many small \(k\) are
absorbed into \(C\). The algebraic improvement follows by using
the last assertion of Lemma~\ref{lem:near} in the same argument.

\emph{The two valuations.}
Over \(\Q(t)\), \eqref{eq:norm} holds with the corresponding
norms. Indeed, now put \(U=|t|_v^a\) and \(R=|t|_v^{e(S)}\).
For \(UR\ne1\) the scalar coefficient has norm \(\max(1,UR)\).
When \(UR=1\), use \(\|B_t(S)\|_v\ge R^{1/d}\) as before.
Use the threshold in \eqref{eq:valuetail}. The same column
replacement bounds each bad determinant in \(v\)-norm by
\(e^{-Ak+O(k)}\). Every nonzero one has norm at least \(e^{-Ck}\)
by the bounds on the Laurent exponents. Thus for large enough
\(A\) the rank drops over \(\Q(t)\). Specialize at a fixed
transcendental complex parameter and apply \eqref{eq:span}. This
uses only the complex case of the algebraic escape estimate.

\emph{The symplectic parameter.}
At \(-1\) with odd \(n\), the exponent in the scalar coefficient
drops out. Let \(E\) be the span of
\(F(g)=(1,g,\ldots,\bigwedge^{d-1}g)\) for \(g\in\Sp(\Omega,\C)\).
Write \(T_0=B_{-1}(S)\). We claim that the restriction of \(\ell\)
to \(E\) has norm at least \(c_d K(T_0)\). Use a fixed real change
of basis giving the standard symplectic form \(J\), which changes
the norms by bounded factors. In that basis write \(T_0=UP\)
in polar form. The matrix \(T_0^{\mathsf T}T_0\) is positive
symplectic, and conjugation by \(J\) carries it to its inverse.
The same holds for its positive square root \(P\), so \(U\) is
orthogonal symplectic. At the bounded choice \(g=-U^{-1}\),
\[
        |\ell(F(g))|=\det(I+P)
          =\prod_i(1+s_i(T_0))\ge K(T_0)
\]
in this basis. Transforming back proves the claim.

The bad integral rows at the threshold \(e^{-A k}K(B_{-1}(PS))\)
have norm at most \(e^{Ck}\), and their components along a unit
normal to the kernel in \(E\) are at most \(e^{-Ak+O(k)}\).
Their exterior volume in dimension \(\dim E\) is at most
\(e^{-Ak+O(k)}\), by expansion along that normal. If they span
\(E\), some maximal coordinate minor in the original integral
coordinates has absolute value at least one. This is impossible
for large \(A\). A functional cutting out a proper subspace in
\(E\) gives a proper bounded-degree test on \(\Sp(\Omega,\C)\)
by definition of \(E\). Lemma~\ref{lem:escape} finishes the proof.
\end{proof}

\begin{corollary}\label{cor:det}
For each fixed \(t\in\mathcal R\), almost surely for large \(N\),
with \(T=B_t(W_N)\),
\[
 \log|D_N(t)|=\log K(T)+O_t((\log N)^2),\qquad
 \log s_i(I-T)=\log\max(1,s_i(T))+O_t((\log N)^2)
\]
for all \(i\). For a fixed algebraic \(t\in\mathcal R\), and at
the odd-strand value \(-1\), the errors are \(O_t(\log N)\).
At every other \(t\in\Cstar\) the determinant vanishes infinitely
often almost surely. At the two valuations, almost surely
\[
             \log|D_N|_v=\log K_v(B_t(W_N))+O(\log N).
\]
\end{corollary}

\begin{proof}
Take \(k=\lceil C_0\log N\rceil\) with \(C_0\) large in
Theorem~\ref{th:det} and use Borel--Cantelli. The singular value
bound \(s_i(I-T)\le1+s_i(T)\) gives the upper estimates. Multiply
all except the \(i\)-th one and use the lower bound on the
determinant for the reverse estimate. At the valuations the
ultrametric inequality on the trace expansion gives
\(|D_N|_v\le K_v(B_t(W_N))\). For a root of \(H_n\) the
determinant vanishes identically by \eqref{eq:burau}. At the
remaining exceptional points the image is finite by
Proposition~\ref{pr:dense}, and the irreducible finite group walk
returns to the identity infinitely often.
\end{proof}

The exceptional points here concern \(D_N\). Division by \(H_n\)
removes its fixed factor. The probability-one statements for
complex parameters are for each fixed \(t\) separately.

\section{Degree growth and weak convergence}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The two valuation estimates first show that \(D_N\) is eventually
a nonzero Laurent polynomial. Write \(m_N,M_N\) for its smallest
and largest exponents. Almost surely,
\[
   -m_N/N\to\gamma_0,\qquad M_N/N\to\gamma_\infty,\qquad
   r_N=M_N-m_N-d .
\]
By \eqref{eq:recip}, \(M_N+m_N=e_N\), so
\(\gamma_\infty-\gamma_0=\delta\) by the strong law.

\emph{The potential and positivity of the span.}
Each \(f_N(t)=N^{-1}\E\log K(B_t(W_N))\) is nonnegative and
subharmonic on \(\Cstar\), by the holomorphic matrix entries
and the logarithmic norm formula. Indeed the logarithm of an
operator norm is the supremum of the logarithms of the absolute
values of its matrix coefficients on unit vectors, with the
supremum attained. The \(f_N\) are locally uniformly bounded by
submultiplicativity and finite support. The subadditive limit
\(\chi=\inf_N f_N\) is upper semicontinuous, and passing to the
limit in the submean inequality gives subharmonicity.

If \(\kappa=0\), nonnegativity gives \(\gamma_0=\gamma_\infty=0\)
and \(\delta=0\). Every minor of \(T=B_t(W_N)\) has coefficient
norm at most \(e^{CN}\) and its exponents lie in
\([-\log K_0(T),\log K_\infty(T)]\). Thus
\[
  \log K(T)\le CN+O_d(1)
    +\max\{\log K_0(T),\log K_\infty(T)\}\,|\log|t|| .
\]
Averaging, dividing by \(N\) and taking limits gives
\(0\le\chi(t)\le C\) throughout \(\Cstar\). The singularity
at zero is removable for this subharmonic function, which must
then be constant by Liouville's theorem. At \(t=1\) the matrices
factor through the finite symmetric group since \(B_i^2=I\),
so \(\chi(1)=0\).

At \(t=-2\) choose \(u=2^{1/d}\). The normalized real group is
unbounded, as it contains \(G_{-2}(\sigma_1)\) with an eigenvalue
of modulus \(2^{1-1/d}>1\). It is strongly irreducible since
a finite invariant union of nonzero proper real subspaces would
give such a union after complexification, contrary to
Proposition~\ref{pr:dense} and connectedness of \(\SL_d(\C)\).
Furstenberg's positivity theorem \cite{Furstenberg} gives a
positive top Lyapunov exponent for this unimodular product.
Undoing the scalar normalization changes that exponent by
\(\delta\log u=0\). Hence \(\chi(-2)>0\), a contradiction.

\emph{Convergence of potentials.}
For each fixed \(t\in\mathcal R\), Corollary~\ref{cor:det} gives
\(N^{-1}\log|D_N(t)|\to\chi(t)\) almost surely. By Fubini, on a
single event of full probability this holds at planar almost
every \(t\in\Cstar\). Work on this event, also imposing the
degree limits. The functions \(N^{-1}\log|D_N|\) are locally
uniformly bounded above by the matrix estimates. Their negative
parts are locally bounded in \(L^2\). Indeed, factor
\(D_N=c_N t^{m_N}\prod_i(t-z_i)\), with \(|c_N|\ge1\) and
\(M_N-m_N=O(N)\) factors. For \(\log^- r=\max(0,-\log r)\)
one has on a compact annulus \(K_0\)
\[
     \frac1N\log^-|D_N(t)|
       \le C_{K_0}+\frac1N\sum_i\log^-|t-z_i|,
\]
and each summand has \(L^2(\C)\)-norm \(\sqrt{\pi/2}\).
Uniform integrability and almost everywhere convergence give
convergence in \(L^1_{\mathrm{loc}}(\Cstar)\).
Taking distributional Laplacians yields vague convergence in
\eqref{eq:limit}, since the \(d\) fixed zeros of \(H_n\)
have vanishing weight. Local boundedness of \(\chi\) excludes
atoms by the local Riesz representation.

\emph{Tightness.}
The polynomial \(P_N=t^{-m_N}D_N\) has nonzero integer leading
and constant coefficients. On the unit circle,
\(\log|P_N|\le CN\) by finite support. Apply Jensen's formula
to \(P_N\) and its reverse to obtain
\[
          \sum_{P_N(z)=0}|\log|z||\le 2CN ,
\]
with multiplicities. The number of roots outside
\(R^{-1}\le |z|\le R\) is at most \(2CN/\log R\).
Since \(r_N/N\to\kappa>0\), the probability measures are tight
in \(\Cstar\), proving weak convergence and total mass one.
Reciprocity passes to the limit. Inclusion of \(\Cstar\) into
\(\C\) is continuous, so the asserted planar convergence follows.

\emph{Positive steps.}
Every generator occurs in the combined positive step words
since otherwise their permutations preserve a proper initial
segment. Almost surely the product eventually contains every
generator. At \(t=0\) each generator replaces \(x_i\) by
\(x_{i+1}\) with \(x_{d+1}=0\), hence is upper triangular.
The full product then has zero diagonal, so \(D_N(0)=1\).
Reciprocity gives degree \(e_N\), proving the exact span
assertion. There is a fixed block of steps with positive
probability whose Burau matrix vanishes at zero. Indeed a block
containing every generator gives a strictly upper triangular
matrix there, and one can repeat the block \(d\) times.
Consequently for some fixed \(m\),
\(\E\log\|B_t(W_m)\|\to-\infty\) as \(t\to0\), the other
terms being bounded above. The top exponent is negative in a
punctured neighborhood of zero, so \(\chi=0\) there.
Reciprocity excludes the other tail as well.
\end{proof}

\section{A neighborhood of the unitary arc}

We prove a first-order estimate for the product itself. The
average exponent drift gives the same first-order change in
every direction. This will rule out zeros near the arc that
could approach it from either side.

Fix \(\theta\) with \(|\theta|<2\pi/n\), and put
\(t_s=e^{s+\ii\theta}\). For a braid \(g\) write
\(M_g(s)=B_{t_s}(g)\) and \(U_g=M_g(0)\). Throughout this
section the adjoint and the singular values for a given
\(\theta\) use the fixed Hilbert structure \(V(t_0)\).
Equivalently, conjugate all \(M_g(s)\) by \(V(t_0)^{1/2}\)
and use the standard metric. This convention makes every
\(U_g\) unitary. Define the Hermitian matrix
\[
 A_g=\tfrac12\bigl(U_g^*M_g'(0)+M_g'(0)^*U_g\bigr).
\]
Differentiation of a product and of its determinant gives
\begin{equation}\label{eq:cocycle}
         A_{gh}=U_h^* A_g U_h+A_h,\qquad \tr A_g=e(g).
\end{equation}

\begin{lemma}\label{lem:deriv}
At each \(\theta\) in the open arc, including all parameters
with finite Burau image,
\[
              \frac1m A_{W_m}\ \longrightarrow\
                   \frac{\delta}{d}I\qquad\text{in }L^1 .
\]
\end{lemma}
\begin{proof}
The representation on \(\C^d\) is irreducible throughout the
open arc. Indeed \(H_n(t_0)\ne0,\ t_0\ne-1\), and the argument
with the \(P_i\) in Proposition~\ref{pr:dense} that they generate
\(\mathfrak{gl}_d\) uses only these two conditions. It applies
also at \(t_0=1\). On the real space of traceless Hermitian
matrices define \(L(H)=\E(U_{X_1}^*H U_{X_1})\). A fixed
point is an average of matrices with its own Hilbert--Schmidt
norm. Equality forces it to commute with every step matrix,
hence to be scalar by irreducibility and group generation.
It is therefore zero. We can solve
\[
         (I-L)H=\E A_{X_1}-\frac{\delta}{d}I.
\]
Then \(C_g=A_g-(\delta/d)I+U_g^*H U_g-H\) has mean zero
for a single step. Write \(S_i=X_{i+1}\cdots X_m\).
The product rule \eqref{eq:cocycle} gives
\[
 A_{W_m}-\frac{m\delta}{d}I+U_{W_m}^*H U_{W_m}-H
         =\sum_{i=1}^m U_{S_i}^* C_{X_i}U_{S_i}.
\]
The summands are martingale differences when the steps are
revealed in reverse order. Their squared Hilbert--Schmidt norms
have bounded expectations for finite support. Orthogonality
therefore gives \(L^2\)-norm \(O(\sqrt m)\) for the sum, and
the two remaining conjugation terms are bounded.
\end{proof}

\subsection{The radial asymptotic}

For a fixed braid \(g\),
\(M_g(s)^*M_g(s)=I+2sA_g+O_g(s^2)\). In particular the
right derivatives of the log singular values at zero are
the eigenvalues of \(A_g\), in decreasing order. The left
derivatives give the same list in reverse order. For \(s\ne0\)
define
\[
     F_g(s,\theta)=\min_{1\le i\le d}
                          \frac{\log s_i(M_g(s))}{s}.
\]
It extends continuously to \(s=0\) with value
\(\lambda_{\min}(A_g)\) by that expansion, which is locally
uniform in \(\theta\) for a fixed \(g\).
The largest log singular value of a product is subadditive and
the smallest is superadditive. Consequently
\begin{equation}\label{eq:super}
                 F_{gh}(s,\theta)\ge F_g(s,\theta)+F_h(s,\theta)
\end{equation}
also at \(s=0\). On compact subarcs and a fixed small radial
interval each \(|\log s_i(M_g(s))|\) is bounded by
\(C|g|\,|s|\), using the single generators and their inverses,
where \(|g|\) denotes signed word length.

We claim at each point of the arc that
\begin{equation}\label{eq:radial}
       \chi(t_s)=\max(0,\delta s)+o(|s|).
\end{equation}
Indeed \(\chi(t_s)\ge\max(0,\delta s)\) by the endpoint
exterior orders. For either sign \(\epsilon=\pm1\), the
directional derivative of \(\log K(M_g(\epsilon r))\) at
\(r=0^+\) is the sum of the positive eigenvalues of
\(\epsilon A_g\). Subadditivity on blocks of \(m\) steps
therefore gives
\[
 \limsup_{r\downarrow0}\frac{\chi(t_{\epsilon r})}{r}
 \le \frac1m\E\tr\bigl((\epsilon A_{W_m})_+\bigr)
        \ \longrightarrow\ \max(0,\epsilon\delta)
        \quad(m\to\infty).
\]
Here \(H_+\) replaces each negative eigenvalue of a Hermitian
matrix \(H\) by zero. The convergence follows from
Lemma~\ref{lem:deriv} and continuity with a Lipschitz bound
for the sum of positive eigenvalues. The single-letter bound
also gives \(0\le\chi(t_s)\le C|s|\) on compact subarcs.

In the conformal coordinate \(s+\ii\theta\), the Laplacian
measure of \(\chi\) pulls back to that of \(f(s,\theta)=\chi(t_s)\).
Test against \(\phi(\theta)\eta(s/\epsilon)\) for smooth
compactly supported \(\phi\) on the angular interval and
\(\eta\) on \(\R\) with \(\eta(0)=1\). On the measure side
dominated convergence restricts to the arc. The contribution
of \(\phi''\) tends to zero. With \(s=\epsilon u\), the
remaining integral tends to
\[
 \lim_{\epsilon\downarrow0}\iint
    \phi(\theta)\eta''(u)\frac{f(\epsilon u,\theta)}{\epsilon}
       \,du\,d\theta
     =|\delta|\int\phi(\theta)\,d\theta ,
\]
by \eqref{eq:radial} and the distributional second derivative
of \(u\mapsto\max(0,\delta u)\). Division by \(2\pi\kappa\)
gives the density in Theorem~\ref{th:arc}. If \(\delta=0\)
this also gives convergence of the actual counts after division
by \(r_N\) by the weak upper bound for the closed arc, since
its endpoints have zero mass.

\subsection{Exclusion of nearby zeros and phase counts}

Suppose first that \(\delta>0\). Given an interior angle
\(\theta_0\), choose \(m\) so large that
\[
         \E F_{W_m}(0,\theta_0)>m\delta/(2d)
\]
by Lemma~\ref{lem:deriv}. By continuity choose a compact
rectangle \(Q\) with \((0,\theta_0)\) in its interior and
\[
         \E\inf_{(s,\theta)\in Q}F_{W_m}(s,\theta)>m\delta/(3d).
\]
Split the walk into successive independent blocks of \(m\)
steps. Apply the strong law to their infima and use
\eqref{eq:super}. The final incomplete block has a uniformly
bounded cost. Almost surely for all sufficiently large \(N\),
\[
           \inf_{(s,\theta)\in Q}F_{W_N}(s,\theta)>
                           N\delta/(4d).
\]
Finite covers of compact subarcs and a countable exhaustion
give this estimate in a fixed neighborhood of each compact
subarc. For \(s>0\) every singular value is greater than one.
For \(s<0\) every singular value is less than one. In both
cases the product has no eigenvalue one. At \(s=0\) we get
\(A_{W_N}\ge N\delta I/(4d)\). For \(\delta<0\) apply the
same proof to the minimum of \(-\log s_i(M_g(s))/s\), continuous
at zero with value \(\lambda_{\min}(-A_g)\) and again
superadditive. Both strict inequalities reverse, and
\(A_{W_N}\) is negative definite.

With finite support the block infima are bounded independent
random variables, so the probability that their sum falls below
its mean by a fixed positive multiple of \(N\) is at most
\(Ce^{-cN}\), by the exponential Markov inequality. Indeed the
log moment generating function of a centered bounded variable
is \(O(t^2)\) at \(t=0\). The finite cover preserves the bound,
as does requiring \(|e_N/N-\delta|<|\delta|/2\).

We finish by counting the crossings at \(s=0\).
At an angle \(\theta_*\) where the unitary product \(U\) has
eigenvalue one of multiplicity \(r\), choose a basis orthonormal
for the fixed metric at \(\theta_*\) so that \(U=I_r\oplus D\)
and \(1\notin\operatorname{spec}D\). The angular derivative of
the product is \(\ii M_{W_N}'(0)\), by holomorphic dependence.
Write \(C\) for the leading \(r\times r\) block of
\(M_{W_N}'(0)\). Differentiating the identity for unitarity
with respect to the varying metric and compressing to this
block cancels the metric derivatives and gives \(C=C^*\).
Thus \(C\) is precisely the compression of \(A_{W_N}\) and is
definite with sign \(\operatorname{sgn}\delta\).

At angle \(\theta_*+h\), the Schur complement for the eigenvalues
near one is
\[
             (1-\lambda)I_r+\ii h C+O(h^2),
\]
uniformly for \(\lambda\) near one, since the complementary block
stays invertible and both off-diagonal blocks are \(O(h)\).
At \(\lambda=1\) the determinant has order exactly \(r\).
The nearby eigenvalues in the cluster have the form
\(1+\ii h(c_j+o(1))\), with \(c_j\) the eigenvalues of \(C\).
This follows by substituting \(\lambda=1+\ii h z\), dividing
the reduced determinant by \((\ii h)^r\) and taking small
disjoint circles about the distinct eigenvalues of \(C\).
All \(r\) phases therefore cross in the same direction.

Between crossings sum the arguments in \((0,2\pi)\) of all
eigenvalues. This sum lies between zero and \(2\pi d\) and
has derivative \(e_N\) by the determinant formula. At the
crossing it jumps by \(-2\pi r\operatorname{sgn}\delta\).
There are finitely many crossings since \(D_N\) is eventually
a nonzero Laurent polynomial. As \(H_n\) has no zeros on
\(A_n\), the sum of their multiplicities on any subarc \(I\)
of angular length \(L\) in the compact subarc obeys
\[
                 \left|r_N\nu_N(I)-\frac{|e_N|L}{2\pi}\right|
                          \le d .
\]
Here \(e_N\) has the sign of \(\delta\) eventually. One-sided
limits before or after each endpoint allow any choice of endpoint
inclusion. The argument first counts the roots without
normalization. Applying it on a slightly larger nondegenerate
compact subarc ensures \(r_N>0\) by the same bound for large
\(N\), with the stated failure estimate. Dividing by \(r_N\)
proves the count limit on compact
subarcs. Exhaustion from within and the upper bound for the
closure by weak convergence prove it for all subarcs, since
the endpoints have no mass. This completes the proof of
Theorem~\ref{th:arc}.

\subsection{Local spacings and the special unitary law}

Let \(\Theta_N\) be the multiset of angles in the open interval
\((-2\pi/n,2\pi/n)\) at which \(\Delta_N(e^{\ii\theta})=0\).
Take \(\Theta_N\) empty for an identically zero polynomial.
Order its elements as \(\theta_{N,j}\), retaining multiplicities.
For a fixed interior angle \(\theta\), set
\[
       \zeta_N=\exp(\ii(\theta+\pi)e_N/d).
\]
When \(e_N\ne0\), let \(\widehat\theta_N\) be a closest angle
to \(\theta\) such that
\(\exp(\ii(\widehat\theta_N+\pi)e_N/d)=1\), choosing the smaller
angle in a tie. If \(e_N=0\), set \(\widehat\theta_N=\theta\).
For \(\delta\ne0\) and \(Q\in\operatorname{U}(d)\), let
\(\mathcal Z(Q)\) be the
locally finite point measure counting the real zeros, with
multiplicity, of
\[
                       \det(I-e^{\ii\delta z/d}Q).
\]

\begin{theorem}\label{th:micro}
Suppose \(\delta\ne0\). On each compact interval of interior
angles, almost surely, uniformly for starting angles there,
\begin{equation}\label{eq:spacing}
           N(\theta_{N,j+d}-\theta_{N,j})\longrightarrow
                                     \frac{2\pi d}{|\delta|}.
\end{equation}
The indices on the left exist for all sufficiently large \(N\).
If \(e^{\ii\theta}\in\mathcal R\), then in the vague topology
of locally finite point measures on \(\R\),
\[
   \sum_{\phi\in\Theta_N}\delta_{N(\phi-\widehat\theta_N)}
                    \ \Longrightarrow\ \mathcal Z(H),
\]
where \(H\) has Haar distribution on \(\operatorname{SU}(d)\)
and the arrow denotes convergence in law. With fixed center
\(\theta\), along any subsequence on which
\(\zeta_N\) converges in law to \(\zeta\), the limit is
\(\mathcal Z(\zeta H)\) with \(H\) independent of \(\zeta\).
\end{theorem}

\begin{proof}
The same block argument as above yields, on each compact subarc,
\begin{equation}\label{eq:unifA}
           \frac1N A_{W_N}\longrightarrow\frac{\delta}{d}I
                        \quad\text{uniformly almost surely}.
\end{equation}
Indeed, for either sign \(\epsilon\) apply the argument at
\(s=0\) to the superadditive minimum eigenvalue of
\(\epsilon A_g\). Use the lower threshold
\(m(\epsilon\delta/d-\eta)\) in the expectation, for any
\(\eta>0\), by Lemma~\ref{lem:deriv}. A finite cover, the
strong law and then a countable sequence \(\eta\downarrow0\)
give both bounds.

Write \(L(\theta)=V(e^{\ii\theta})^{1/2}\) and
\(U_N(\theta)=L(\theta)B_{e^{\ii\theta}}(W_N)L(\theta)^{-1}\).
This is a differentiable unitary family. Its derivative is
\(\ii M_{W_N}'(0)+[L' L^{-1},U_N]\), with the radial derivative
taken in the fixed conjugated coordinates at that angle.
The commutator is uniformly bounded on compact subarcs, since
\(L,L^{-1},L'\) are bounded. As
\(-\ii U_N^*\partial_\theta U_N\) is Hermitian, taking Hermitian
parts gives
\[
          -\ii U_N^*\partial_\theta U_N=A_{W_N}+O(1).
\]
Integrating \eqref{eq:unifA}, for bounded real \(z\) we obtain
\[
    U_N(\theta+z/N)=e^{\ii\delta z/d}U_N(\theta)+o(1)
\]
uniformly in \(\theta\) on compact subarcs. One may replace
\(L(\theta+z/N)\) by \(L(\theta)\) on the left with an error
\(O(|z|/N)\). With this fixed conjugation the left side is
holomorphic in complex \(z\) and has norm at most
\(\exp(C|z|\sum_{i\le N}|X_i|/N)\) on each fixed disk for all
large \(N\). This follows by comparing every signed generator
with its unitary value at \(z=0\). Normal families therefore
give local uniform convergence of the difference to zero in
complex \(z\) as well, uniformly in the center. Otherwise one
could take offending centers and a subsequential holomorphic
limit vanishing on the real line.

Consequently, along any sequence of centers in a compact subarc
for which \(U_N\) at those centers tends to \(Q\), the rescaled
determinants tend locally uniformly to
\(\det(I-e^{\ii\delta z/d}Q)\). The latter is nonzero as a
function, has only real zeros and has \(d\) of them counted
with multiplicities in any half-open period of length
\(2\pi d/|\delta|\). Rouché's theorem and the exclusion of
nearby off-circle zeros give convergence of point measures,
since \(H_n\) has no zeros on the open arc.

To see \eqref{eq:spacing}, take any sequence of starting angles
from \(\Theta_N\) in the compact interval, extract a convergent
matrix subsequence, and let \(T=2\pi d/|\delta|\). The limit
has a zero at zero. Choose a small \(a>0\) so that the only
limiting zeros in the \(a\)-neighborhoods of \(0,T\) are the
ones at their centers, each of multiplicity \(r\).
For large \(N\) the first neighborhood contains \(r\) points,
the gap to the second contains \(d-r\), and the second contains
\(r\). Regardless of the chosen rank in the first cluster, the
point \(d\) positions later is in the second. Let \(a\downarrow0\).
The compactness argument works for every sequence of centers,
proving uniformity.

At the fixed regular angle, define the normalized product
\(Q_N=\zeta_N^{-1}U_N(\theta)\in\operatorname{SU}(d)\).
The subgroup generated by the normalized step matrices is
topologically dense in \(\operatorname{SU}(d)\). Its compact
closure is infinite by Proposition~\ref{pr:dense}. Its Lie
algebra is nonzero, and the complexification is invariant
under the Zariski-dense subgroup, hence under \(\SL_d(\C)\).
Simplicity gives all of \(\mathfrak{sl}_d\), and the dimension
and connectedness of \(\operatorname{SU}(d)\) give the claim.

For a nontrivial irreducible unitary representation \(\pi\)
of \(\operatorname{SU}(d)\) and any integer \(k\),
\[
       \E[\zeta_N^k\pi(Q_N)]
              =\bigl(\E[\zeta_1^k\pi(Q_1)]\bigr)^N
                        \longrightarrow 0.
\]
Indeed, if the average contraction on the right had an eigenvalue
of modulus one, equality in the triangle inequality would give a
common invariant line for every step. Density would extend it to
the full group. The group has no nontrivial characters, contradicting
irreducibility and nontriviality. By the Peter--Weyl theorem
these identities show that along any indicated subsequence
\((\zeta_N,Q_N)\) tends in law to \((\zeta,H)\) with independent
components. In particular \(Q_N\) alone tends to Haar measure.

Finally \(z_N=N(\widehat\theta_N-\theta)\) is almost surely
bounded eventually, since \(|z_N|\le\pi d N/|e_N|\) and
\(e_N/N\to\delta\ne0\). The centering choice gives
\[
      \zeta_N e^{\ii\delta z_N/d}
       =\exp\bigl(\ii(\delta-e_N/N)z_N/d\bigr)\longrightarrow1.
\]
Thus \(U_N(\widehat\theta_N)=Q_N+o(1)\) almost surely. The
map \(Q\mapsto\mathcal Z(Q)\) is continuous in the vague
topology by the same zero-counting argument. For any continuous
compactly supported test function the discrepancy between the
rescaled zeros at a chosen center and \(\mathcal Z\) of its
matrix tends to zero almost surely, by compactness and the
subsequence argument above. This proves both distributional
limits.
\end{proof}

\subsection{The scale for spatial averaging}

A single sample also has a limiting local law if we average
the center over an angular interval. We determine the smallest
scale for this convergence in probability. Fix a nondegenerate
compact interval \(J\subset(0,2\pi/n)\) such that
\(e^{\ii\theta}\in\mathcal R\) on \(J\). Conjugation gives
the same result on the negative side. For an interval
\(I\subset J\) of positive length let \(\mathcal P_{N,I}\)
be the probability distribution, for the given braid, of
\[
       \Xi_N(\theta)=\sum_{\phi\in\Theta_N}\delta_{N(\phi-\theta)}
                 \qquad(\theta\text{ uniform on }I).
\]
Thus \(\mathcal P_{N,I}\) itself is random through the choice
of the braid. We use weak convergence of laws on the space of
locally finite point measures with its vague topology.

\begin{theorem}\label{th:spatial}
Suppose \(\delta\ne0\) and let \(\mathcal P\) be the law of
\(\mathcal Z(Q)\) for Haar \(Q\in\operatorname U(d)\).
For every deterministic sequence of intervals \(I_N\subset J\),
\begin{equation}\label{eq:threshold}
 \mathcal P_{N,I_N}\ \longrightarrow\ \mathcal P
       \quad\text{in probability}
 \quad\Longleftrightarrow\quad
              \sqrt N\,|I_N|\longrightarrow\infty .
\end{equation}
For each \(\eta>0\) the convergence is almost sure, uniformly
over all intervals \(I\subset J\) with
\(|I|\ge N^{-1/2+\eta}\). In particular one may average over
any fixed interval of positive length in the open unitary arc.
\end{theorem}

The matrix estimate behind this theorem separates the spectral
radius of a joint average from one in terms of coincidences
among its parameters. It is important here that the exponent
in the bound is two independently of the number of factors.

\begin{lemma}\label{lem:joint}
Let \(l\ge2\). For \(1\le i\le l\) let \(\pi_i\) be irreducible
unitary representations of \(\operatorname U(d)\) whose
restrictions to \(\operatorname{SU}(d)\) are nontrivial. For
\(\vartheta=(\theta_1,\ldots,\theta_l)\in J^l\), let \(D(\vartheta)\)
be the Euclidean distance in \(\R^l\) to the union of the
linear subspaces on which coordinates agree within each block
of a partition of \(\{1,\ldots,l\}\) having no singleton
blocks. Put
\[
       T(\vartheta)=\E\bigotimes_{i=1}^l
                           \pi_i(U_{X_1}(\theta_i)).
\]
There are \(c,C>0\), depending on these representations,
\(J\) and the step law, such that
\[
  1-\rho_{\rm sp}(T(\vartheta))\ge cD(\vartheta)^2,
  \qquad
  \norm{T(\vartheta)^N}\le C e^{-cN D(\vartheta)^2},
\]
where \(\rho_{\rm sp}\) denotes the spectral radius.
\end{lemma}

\begin{proof}
First the normalized braid image at any finite list of distinct
angles in \(J\) is jointly dense in the corresponding product
of special unitary groups. Each projection is dense by the
argument for Theorem~\ref{th:micro}. The Lie algebra of the
compact closure projects onto each simple factor. If it is
proper, its projection onto some pair is the graph of an
isomorphism. To see this, decompose the compact Lie algebra
into its center and simple ideals. The center projects to zero
in every simple factor. In each projection precisely one simple
ideal maps onto the factor, isomorphically, since the projected
ideals commute. A proper subalgebra therefore has two projections
using the same ideal. The whole closure normalizes this graph,
so the two adjoint actions have identical traces at every group
element. For the first braid generator these traces are
\[
                      |d-1-e^{\ii\theta}|^2-1 ,
\]
which separate distinct angles of \(J\). This proves joint
density by connectedness.

Suppose the spectral radius bound fails. Take a sequence with
\(D>0\) and \(1-\rho_{\rm sp}(T)=o(D^2)\), with angles tending
to \(\vartheta^0\) and unit eigenvectors \(v\) for
eigenvalues \(\lambda\) of maximum modulus tending to \(v_0\).
Use the same continuous choice of unitary bases at each angle
in \(J\) to diagonalize the first generator as
\(\operatorname{diag}(-e^{\ii\theta},1,\ldots,1)\). Such a
choice exists since the eigenspaces form bundles over an
interval. For a braid \(g\) denote the tensor unitary in the
average by \(T_g\). Then
\[
        \E\norm{T_{X_1}v-\lambda v}^2=1-|\lambda|^2=o(D^2).
\]
Each fixed support element thus preserves the line of \(v\)
up to \(o(D)\) in norm, meaning that \(T_g v\) differs from
a unit multiple of \(v\) by \(o(D)\). This propagates to any
fixed word in these elements and their inverses.

At the limiting tuple, the line of \(v_0\) is invariant under
all braids. Removing scalar phases preserves this property
because the center acts by scalars on each irreducible
representation. Group the indices into blocks of equal limiting
angle. Joint density and absence of nontrivial characters give
invariance of \(v_0\) itself under the diagonal
\(\operatorname{SU}(d)\) in each block, independently.
Each \(\pi_i\) remains irreducible on the special unitary group
since the center acts by scalars. Hence no block is a singleton,
and \(D\to0\).

Use a weight basis for the one-parameter subgroup
\(\operatorname{diag}(e^{\ii u},1,\ldots,1)\) on each factor,
so the first generator acts by
\(\exp(\ii m\cdot(\vartheta+\pi\mathbf 1))\) on a
tensor coordinate of weight \(m\in\Z^l\). For any two weights
\(m,m'\) occurring with nonzero coordinates in \(v_0\), the
corresponding phases on the sequence differ by \(o(D)\).
Indeed the two coordinates of \(v\) are bounded away from zero,
and the same unit scalar approximates the action on both to
this accuracy. Their limiting phases agree. Subtraction gives
\[
          (m-m')\cdot(\vartheta-\vartheta^0)
                         =o(D).
\]
Put \(H=\ii\operatorname{diag}(1,0,\ldots,0)-(\ii/d)I\).
Write \(d\pi_i(H)\) for the differential acting on tensor factor
\(i\). The subspace of solutions to all the corresponding
homogeneous linear equations is
\[
 \mathcal L_0=\left\{u\in\R^l:
       \sum_i u_i\,d\pi_i(H)v_0\in\C v_0\right\}.
\]
Subtracting the scalar part in \(H\) does not change the
equations. Since their coefficient matrix is fixed,
\(\operatorname{dist}(\vartheta-\vartheta^0,
\mathcal L_0)=o(D)\).

We identify this real subspace. For \(u\in\mathcal L_0\)
average the defining relation over the independent diagonal
groups of the blocks. Each conjugate of \(H\) has mean zero
under this averaging, and \(v_0\) is fixed. The scalar on the
right must be zero. Averaging over all blocks but one then
gives zero separately for that block. Conjugating there and
using simplicity, the span of the conjugates of \(H\) is
\(\mathfrak{su}_d\). Consequently the relation with zero on
the right holds for every Lie algebra element in place of \(H\).
Taking brackets for two vectors \(u,w\in\mathcal L_0\) shows
that their coordinatewise product also lies in \(\mathcal L_0\),
since different tensor factors commute and the Lie algebra is
perfect.

This subalgebra contains each equal-angle block indicator and
thus the constant vector. It consists precisely of the vectors
constant on the blocks of a partition refining those blocks.
Indeed group coordinates that agree on the whole algebra,
take one element with distinct values on the resulting blocks
by avoiding finitely many hyperplanes, and interpolate their
indicators by polynomials. A singleton would force the full Lie
algebra of that factor to kill \(v_0\), contradicting the
absence of invariant vectors in its irreducible representation.
Thus \(\mathcal L_0\) is one of the subspaces in the definition
of \(D\), and \(\vartheta^0\in\mathcal L_0\).
This contradicts
\(D\le\operatorname{dist}(\vartheta,\mathcal L_0)=o(D)\).

For the norm estimate let \(a=1-\rho_{\rm sp}(T)>0\) and
\(m=\lceil1/a\rceil\). The contraction \(T^m\) has spectral
radius at most \(e^{-1}\). In fixed dimension the \(k\)-th
power of any such contraction has norm at most \(Ce^{-k/2}\)
by triangularizing unitarily and summing the terms with at
most dimension minus one strictly upper triangular factors.
Apply this to \(k=\lfloor N/m\rfloor\), using \(m\le2/a\).
The case \(a=0\) follows directly from contractivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:spatial}]
The local approximation in the proof of Theorem~\ref{th:micro}
identifies \(\Xi_N(\theta)\) with
\(\mathcal Z(U_N(\theta))\) up to an error tending to zero
uniformly over \(\theta\in J\) in the vague topology. More
precisely their evaluations under any fixed bounded continuous
functional differ by \(o(1)\) uniformly almost surely, by
subsequences and compactness of the unitary group. Thus for
sufficiency we prove spatial equidistribution of \(U_N(\theta)\).

Let \(f\) be a matrix coefficient of an irreducible
representation \(\pi\) nontrivial on \(\operatorname{SU}(d)\).
For \(I\subset J\) of length \(r>0\) write
\[
                Y_{N,I}=\frac1r\int_I f(U_N(\theta))\,d\theta .
\]
For any positive integer \(s\), apply Lemma~\ref{lem:joint}
with \(s\) copies each of \(\pi\) and its conjugate. Independence
of steps expresses the integrand of the moment as a matrix
coefficient of \(T^N\), hence
\begin{equation}\label{eq:spatialmoment}
 \E|Y_{N,I}|^{2s}
 \le C_s r^{-2s}\int_{I^{2s}}e^{-c_s N D(\vartheta)^2}
                    \,d\vartheta
 \le C_s(r\sqrt N)^{-s}\qquad (r\sqrt N\ge1).
\end{equation}
Indeed sum over the finitely many partitions without singleton
blocks. For a partition with \(k\le s\) blocks, leave one
anchor coordinate in each block free in \(I\). The squared
distance to the subspace controls the sum of squared differences
from the anchors up to a fixed dimension factor. Integrating
the other coordinates on the whole line costs \(O(N^{-1/2})\)
each, giving \(O(r^k N^{-(2s-k)/2})\) before normalization.

The second moment gives convergence in probability for
\(r\sqrt N\to\infty\). For the almost sure assertion take a grid
of mesh \(1/N\) in \(J\) including its endpoints. There are
\(O(N^2)\) grid intervals. For lengths at least
\(N^{-1/2+\eta}/2\) take \(s\eta>3\) in
\eqref{eq:spatialmoment}, and use Markov's inequality and
Borel--Cantelli. This gives uniform almost sure convergence to
zero on the grid. Moving endpoints to the grid changes these
averages by \(O((Nr)^{-1})\).

The remaining nonconstant irreducible coefficients are
determinant powers, since the quotient by the special unitary
group is the circle. Their averages have modulus
\(O((r|e_N|)^{-1})\) by direct integration, hence vanish in
both regimes. The Peter--Weyl theorem and separability give
the desired Haar convergence, using a countable dense family
for the almost sure assertion. A fixed interval crossing the
origin in angle or containing any exceptional parameters is
handled by deleting neighborhoods of arbitrarily small total
length around the finitely many excluded points and using
conjugation on the negative intervals.

For necessity let \(\pi\) be the adjoint representation on
the real space of traceless skew-Hermitian matrices. Its
complexification is irreducible by simplicity, and its character
is \(f(Q)=|\tr Q|^2-1\). Its Haar average is zero. The second
moment of the spatial average of \(f\) is
\[
 \E Y_{N,I}^2=\frac1{r^2}\int_{I^2}
     \tr\bigl(T(\theta,\phi)^N\bigr)\,d\theta\,d\phi ,
\]
using two copies of this real representation. On the diagonal
\(T(\theta,\theta)\) has a simple eigenvalue one and no other
eigenvalue of modulus one. Indeed every peripheral eigenvector
gives a common invariant line by equality in the norm estimate.
The diagonal special unitary group fixes this vector, and its
invariant space has dimension one by self-duality and Schur's
lemma. Contractivity excludes a nontrivial Jordan block at one.

The matrix \(T\) is twice continuously differentiable. By
compactness of \(J\), near the diagonal its simple real
eigenvalue \(\lambda(\theta,\phi)\) issuing from one satisfies
\[
        1-C(\theta-\phi)^2\le\lambda(\theta,\phi)\le1,
\]
by Taylor's theorem at the maximum. The other eigenvalues are
uniformly inside the unit disk. If \(r\sqrt N\) is bounded
along a subsequence, then \(\lambda^N\) is uniformly bounded
below by a positive constant on \(I^2\) for large \(N\) there.
The contribution of the remaining eigenvalues to the trace
is exponentially small. Thus \(\E Y_{N,I}^2\) stays positive
and bounded away from zero on this subsequence.

This obstruction is visible to the roots themselves. Put
\(P=2\pi d/|\delta|\) and
\(\psi(y)=(1-|y|/P)_+ e^{-\ii\delta y/d}\). The bounded
continuous functional
\[
       \xi\longmapsto
       \min\left\{d^2+1,\left|\int\psi\,d\xi\right|^2\right\}-1
\]
on point measures takes value \(f(Q)\) at \(\mathcal Z(Q)\).
Indeed the triangular weights sum to one along each period
class and the phases recover the eigenvalues. Convergence in
probability to \(\mathcal P\) would therefore imply convergence
of the bounded \(Y_{N,I}\) to zero in probability and in
second moment. This contradicts the lower bound and proves
necessity.
\end{proof}

\section{Compact support and critical tails on three strands}

In the modular quotient the order-three syllables determine
both the degree growth and the first derivative of a harmonic
function at the origin. We use a two-letter form of the classical
three-braid reduction. For a related deterministic calculation
of Alexander polynomials see Morton \cite{Morton}.

\subsection{Laurent orders and changes of letter}

After removing an optional initial \(a\) and an optional terminal
\(y^{\pm1}\), the reduced word of \(W_N\) consists of
\(m=R_N+O(1)\) blocks \(y^{\pm1}a\). In the quotient
\(y^{-1}a=\sigma_1\) and \(ya=\sigma_2^{-1}\).
Write \(x=-t=u^2\) and use \(G_i=B_i/u\). The normalized
central element is \(-I\). Up to a sign and the two end factors,
the normalized product therefore has the form
\(u^{-m}M(x)\), where \(M\) is a product of \(m\) matrices from
\[
 A(x)=uG_1=\begin{pmatrix}x&1\\0&1\end{pmatrix},\qquad
 B(x)=uG_2^{-1}=\begin{pmatrix}x&0\\x&1\end{pmatrix}.
\]
The end factors and their inverses come from fixed finite sets.
Each of \(A(0),B(0)\) has bottom row \((0,1)\), so \(M_{22}(0)=1\).
The two linear coefficient matrices have top row \((1,0)\), so
\(M_{11}\) is monic of degree \(m\). At either valuation extended
by \(|u|_0=e^{-1/2}, |u|_\infty=e^{1/2}\), the normalized
matrix has log norm \(m/2+O(1)\). Restoring the scalar
\(u^{e_N}\) and taking all three exterior orders gives
\begin{equation}\label{eq:drifts}
 \gamma_0=\max\{0,(\rho-\delta)/2,-\delta\},\qquad
 \gamma_\infty=\max\{0,(\rho+\delta)/2,\delta\}.
\end{equation}
In particular \(\kappa=\max\{\rho,|\delta|\}\).

Let \(b_N\) count consecutive pairs \(BA\) in this product.
There is an \(\epsilon>0\) for which almost surely
\begin{equation}\label{eq:changes}
                            b_N\ge\epsilon N
                       \quad\text{eventually}.
\end{equation}
Indeed \(m\le C_0N\). If \(b_N<\epsilon N\) then the binary
word changes letter at most \(2\epsilon N+1\) times. The number
of possible reduced words, including end choices, is at most
\[
    C(1+C_0N)\sum_{j\le 2\epsilon N+1}\binom{\lceil C_0N\rceil}j .
\]
Its upper exponential growth rate tends to zero as
\(\epsilon\downarrow0\), by \(\binom Lj\le(eL/j)^j\).
At the fixed parameter \(t=-2\) each quotient word corresponds
to at most two normalized matrices because \(Z\) maps to \(-I\).
Lemma~\ref{lem:escape} bounds the probability of each by
\(Ce^{-cN}\). For small \(\epsilon\) the union is summable, which
proves \eqref{eq:changes} and in particular \(\rho>0\).

\subsection{A harmonic function at zero}

Let \(\lambda_*(t)=\lambda_1(t)-(\delta/2)\log|t|\) be the
normalized top exponent. On \(0<|x|<1/8\) put
\[
                     h(x)=\lambda_*(-x)+\frac{\rho}{2}\log|x|.
\]

\begin{lemma}\label{lem:harmonic}
The function \(h\) extends harmonically to zero and
\(h(x)=b\Real x+O(|x|^2)\), where
\(b=\lim b_N/N>0\) almost surely.
\end{lemma}

\begin{proof}
In the affine coordinate \((z,1)^{\mathsf T}\), the projective
actions and their lower-coordinate multipliers are
\[
  A:\ z\mapsto 1+xz,\quad c_A=1,\qquad
  B:\ z\mapsto\frac{xz}{1+xz},\quad c_B=1+xz.
\]
For \(|x|\le1/8\) both maps preserve \(|z|\le2\) and have
Lipschitz constant at most \(2/9\). All multipliers have modulus
at least \(3/4\). Starting at \(z=0\) and processing letters
from right to left, their product is \(M_{22}(x)\), hence
nonzero. The principal logarithms of the multipliers sum to a
holomorphic logarithm \(L_M(x)\) of \(M_{22}(x)\), with
\(L_M(0)=0\) and \(|L_M|\le Cm\). Using starting points \(0,1\)
instead, the logarithms of the multipliers at the next step after
\(j\) processed letters differ by at most \((2/9)^j/6\).
Summation shows that the final lower coordinates are comparable
in modulus. Both final projective coordinates have modulus at
most two. Since \((0,1)^{\mathsf T},(1,1)^{\mathsf T}\) form
a fixed basis, this proves
\begin{equation}\label{eq:bottom}
              |M_{22}|\le\|M\|\le C'|M_{22}|.
\end{equation}
At \(x=0\), the coordinate entering a letter \(B\) is one
precisely when its immediate right neighbor is \(A\), and is
zero otherwise. Differentiating the sum of logarithms gives
\(L_M'(0)=b_N\).

The sequence \(L_M/N\) is a bounded normal family. At each fixed
nonzero \(x\) of the disk,
\[
 \frac1N\Real L_M(x)=\frac1N\log\|G_{-x}(W_N)\|
              +\frac m{2N}\log|x|+O_x(N^{-1}),
\]
by \eqref{eq:bottom} and the bounded end factors. Kingman's
theorem gives convergence to \(h(x)\) almost surely. Impose this
on one countable dense subset of the punctured disk. All
subsequential holomorphic limits have the same real part on this
set and vanish at zero, so they coincide. Their common limit is
deterministic, and its real part agrees with \(h\) at each other
fixed \(x\) by the same almost sure limit there. Local uniform
convergence gives convergence of the first derivatives at zero.
These are \(b_N/N\), bounded below eventually by
\eqref{eq:changes}. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tails}]
In the punctured disk,
\begin{equation}\label{eq:critical}
 \chi(-x)=\max\{0,\delta\log|x|,
             h(x)+\tfrac12(\delta-\rho)\log|x|\}.
\end{equation}
For \(|\delta|<\rho\) the third term dominates near zero. For
\(\delta>\rho\) or \(\delta<-\rho\) the first or second term
dominates, respectively. Thus \(\chi\) is harmonic near that end
and the support lies in a compact annulus by reciprocity.

For \(\delta=\rho\) the maximum near zero is \(\max(0,h(x))\).
For \(\delta=-\rho\) one adds the harmonic function
\(\delta\log|x|\) to this maximum. By
Lemma~\ref{lem:harmonic} the zero set of \(h\) is a nonsingular
real-analytic arc through zero, with \(|\nabla h(0)|=b\).
Integration by parts on the two sides gives
\(\Lap\max(0,h)=|\nabla h|\,ds\) on the arc, with \(ds\)
arclength. Its intersection with a disk of radius \(r\) has
length \(2r+O(r^2)\). Hence
\[
                \nu\{0<|t|<r\}=\frac{b}{\pi\kappa}r+O(r^2).
\]
Inversion gives the asserted large-radius tail.
\end{proof}

\subsection{Two explicit families}

Choose \(\sigma_i\) with probability \(p/2\) for each \(i=1,2\)
and \(\sigma_i^{-1}\) with probability \((1-p)/2\) for each
\(i\), where \(0<p<1\). Then \(\delta=2p-1\).
Mairesse and Mathéus \cite[Proposition 4.5]{MM} calculated the
quotient drift
\[
           \rho=\frac{\sqrt{4+\delta^2}-1}{4}.
\]
Their parameter is \(p/2\), and their quotient generating set
\(\Sigma\) consists of the eight \(a^i y^{\pm1}a^j\),
\(i,j\in\{0,1\}\). Its length agrees with \(R_N\) except for
the single syllable \(a\), so their \(\gamma_\Sigma\) equals
\(\rho\). We give the calculation with the additional transition
frequency needed for the tail.

Record the \(y^{-1}\) and \(y\) syllables as \(A\) and \(B\).
The four possible steps are \(y^{\pm1}a,ay^{\pm1}\). The new
letter is \(A\) with probability \(p\), independently of the
position of \(a\). At a positive length a fresh letter appends
with probability \(1/2\). Otherwise it meets the last letter.
Equal letters merge and flip, and unequal ones cancel. At zero
a fresh letter always appends. These rules follow by first
canceling two adjacent \(a\)'s if present.

Let \(s\) be the chance after appending a fresh letter of never
returning to the parent level. It is independent of the previous
word and positive because \(R_N\to\infty\) and there is a last
departure from level zero. On the new level, the substochastic
transition matrix between successive visits, in the two
last-letter states, is
\[
              T=\frac12\begin{pmatrix}1-s&p\\1-p&1-s\end{pmatrix}.
\]
A finite upward excursion returns with the old letter unchanged.
An equal incoming letter at the same level flips the state.
Escape upward forever has probability \(s/2\) at either state.
If \(r\) is the probability of final letter \(A\) at this level
conditional on escaping without hitting the parent, then
\[
       s(r,1-r)=(p,1-p)(I-T)^{-1}\frac{s}{2}.
\]
Summing and subtracting components gives
\(s^2+s-1+p(1-p)=0\) and \(2r-1=\delta/(3+2s)\).
The number of steps before time \(N\) that append a letter and
never return to the old level is \(\min_{m\ge N} R_m\), by
counting permanently crossed levels. Dividing by \(N\) gives
limit \(\rho\). Its expectation has the same limit, while the
conditional probability of such a step is \(s/2\) at positive
levels and \(s\) at zero. Thus \(s=2\rho\), recovering the
displayed drift.

For a fixed finite letter word \(w\), sum over all possible
times of the last departure from \(w\) to the next level with no
return. These events are disjoint and their union means that the
limiting infinite word begins with \(w\). For each such departure
the next permanent letter has conditional probability \(r\)
of being \(A\), by the preceding calculation and the Markov
property. The limiting letters are therefore independent with
that law. All but \(o(N)\) of the first \(R_N\) letters at time
\(N\) agree with the permanent ones, since the first
\(\min_{m\ge N}R_m-1\) have stabilized. The strong law for
successive pairs, applied separately at even and odd positions,
gives
\[
          b=\rho r(1-r),\qquad 2r-1=\frac{\delta}{3+4\rho}.
\]
Thus the two critical signed-generator laws have
\(|\delta|=(\sqrt{61}-4)/15\). Their tail constant is
\(\bigl(1-\delta^2/(3+4\rho)^2\bigr)/(4\pi)\).

For the centrally twisted family in the introduction the
projected word has exactly the law at \(p=1/2\) in this
calculation. Thus \(\rho=1/4,\ r=1/2,\ b=1/16\). The central
factor contributes six times its Bernoulli parameter to the
exponent drift and leaves the projected letters unchanged.
This proves the example from the introduction.

\subsection{The negative real crossing}

\begin{proposition}\label{pr:crossing}
For any three-strand law as in Theorem~\ref{th:tails}, the
support in \((-1,0)\) is empty if \(|\delta|\le\rho\) and
consists of a single point \(-r_*\) if \(|\delta|>\rho\).
In the latter case a smooth real-analytic arc of the support
crosses the real axis there. For the uniform positive walk,
\[
                     0.78138<r_*<0.78139 .
\]
\end{proposition}

\begin{proof}
The function \(h\) in Lemma~\ref{lem:harmonic} extends harmonically
across each point \(x_0\) of \(0<x_0<1\), using the same formula
with \(\lambda_*\) on the punctured parameter plane. At \(x_0\)
the two projective maps preserve the interval
\([0,1/(1-x_0)]\) and have derivative bounded there by \(x_0<1\).
They therefore contract a sufficiently thin closed complex
neighborhood of this interval into its interior. Indeed the
derivatives on such a convex neighborhood have modulus at most
\(q<1\), so points at distance at most \(\eta\) from the
interval map to distance at most \(q\eta\). The strict inclusion
and contraction persist for \(x\) near \(x_0\), and the lower
multipliers have positive real part. The logarithmic comparison
of \eqref{eq:bottom} and the normal family proof apply on this
neighborhood. For the real parts of the subsequential limits,
agreement on a countable dense set suffices.

For real \(x\in(0,1)\), the polynomials \(M_{22}(x)\) have
nonnegative coefficients and constant term one. Thus \(h(x)\)
is nondecreasing, and \(h'(0)=b>0\) gives \(h(x)>0\).
The difference between the middle exterior order \(\lambda_1(-x)\)
and the larger of the endpoint orders is
\[
                     F(x)=h(x)+\frac{|\delta|-\rho}{2}\log x .
\]
When \(|\delta|\le\rho\) it is positive throughout the interval.
Otherwise \(F'(x)>0\), \(F\) is negative near zero and positive
near one. In both cases the two competing functions in the
maximum are harmonic in a neighborhood of each point. A strict
inequality excludes support, and at the unique zero in the
second case the interface is real analytic, with nonzero
normal derivative. This proves the geometric statements.

For the uniform positive walk the last-departure calculation
above applies also at \(p=1\), since the projected drift is
positive by \eqref{eq:changes}. Put
\(\alpha=(\sqrt5-1)/2\). Then \(\rho=\alpha/2,\ \delta=1\)
and the permanent letters are independent with
\(\Proj(A)=\alpha\). Let \(Z_x\) have the stationary distribution
of the projective maps on \([0,1/(1-x)]\) at these probabilities.
Its existence and uniqueness follow by contraction. We have
\[
 h(x)=\rho(1-\alpha)\E\log(1+xZ_x).
\]
To verify this formula, replacing the \(o(N)\) terminal letters
of \(M\) by the permanent ones costs \(o(N)\) in log norm, by
the bounded letter norms and inverse norms at fixed \(x\).
For a permanent word, replace each coordinate entering a letter
by that determined by the entire infinite tail to its right.
The error in the sum of log multipliers is \(O_x(1)\) by
geometric contraction. Apply the ergodic theorem to these
functions of independent letters. A multiplier contributes only
at \(B\), independently of the coordinate from its right.

Both maps are increasing on the interval. Iterating a common
sequence of 16 maps from \(0\) and \(1/(1-x)\) brackets the
stationary expectation in the formula, by averaging over all
\(2^{16}\) choices. For reproducibility the following rational
bounds suffice. Use
\[
   \frac{618033988749894}{10^{15}}<\alpha<
   \frac{618033988749895}{10^{15}} .
\]
For \(w=1+xz\) or \(1/x\) and \(v=(w-1)/(w+1)\), the two
test values give \(0\le v\le 2/3\). Bound \(\log w\) below
by \(2\sum_{j=0}^{23}v^{2j+1}/(2j+1)\), and above by adding
\(18(2/3)^{49}/(5\cdot49)\). The finite sums give
\[
   F(78138/10^5)<-9\cdot10^{-7},\qquad
   F(78139/10^5)>  14\cdot10^{-7}.
\]
The accompanying \texttt{crossing.py} implements these bounds
with outward rounding of each power and term to multiples of
\(10^{-15}\), using integer arithmetic. This proves the stated
interval.
\end{proof}

\section{The discrete faithful locus on three strands}

For \(n=3\) let \(V=\Cstar\setminus\overline{A_3}\), and let
\(\DF\subset V\) be the locus on which the projective Burau
representation of \(\PSL_2(\Z)\) is discrete and faithful.
The central element acts by a scalar, so the representation is
well defined. Use the following subsets and function on \(V\),
with boundary and interior taken relative to \(V\),
\[
       \Bif=V\setminus\Int_V\DF,\qquad
       h_0(t)=\max\{0,\delta\log|t|\},\qquad
       U=\{t\in V:\lambda_1(t)>h_0(t)\}.
\]

\begin{theorem}\label{th:support}
Suppose the projected step support generates \(\PSL_2(\Z)\) as
a semigroup. In \(\Cstar\) one has
\[
    \supp\nu=\overline{A_3}\ \cup\ \partial_V U\
                      \cup\ (U\cap\Bif).
\]
Every point of the open left arc
\(A_L=\{t:|t|=1,\ \Real t<-1/2\}\) other than \(-1\)
is an interior point of the support. The closed right arc is
in the support even when \(\delta=0\), in which case it has
zero mass.
\end{theorem}

\begin{proof}
On \(V\) the projective representations form a holomorphic
family of non-elementary representations, by
\cite[Proposition 2.12]{DT}. Nontriviality follows from the
varying squared trace of the normalized first generator, and
general faithfulness from faithfulness at \(t=-1\), where the
two matrices are the usual elementary generators of the modular
group. Indeed for each nonidentity element the equation that its
image is the identity is a proper analytic condition. The group
is countable. The projected walk generates as a semigroup and
has finite support, so in particular it satisfies the exponential
moment assumption of Deroin and Dujardin \cite{DD}.

By the positivity theorem for non-elementary products and
\cite[Proposition 3.1]{DD}, the normalized exponent
\(\lambda_*=\lambda_1-(\delta/2)\log|t|\) is positive and
continuous on \(V\). Theorem 2.6 of \cite{DD} and the closedness
statement immediately following it identify the bifurcation
locus with \(\Bif\) and give closedness of \(\DF\) in \(V\).
Their Theorem 3.9 says that the support of \(\Lap\lambda_*\)
on \(V\) is precisely \(\Bif\). On the open set \(U\) we have
\(\chi=\lambda_1\), which differs from \(\lambda_*\) by a
harmonic function. This proves the formula there.

Since \(A_L\subset U\), every point of \(V\setminus U\)
is off the unit circle. Thus \(h_0\) is harmonic near each
such point. Outside the relative closure of \(U\), the potential
equals \(h_0\) locally. At any relative boundary point of \(U\),
the nonnegative function \(\chi-h_0\) vanishes and has positive
values arbitrarily nearby. The minimum principle prevents it
from being harmonic on a neighborhood, proving the boundary
claim. On \(A_3\), use Theorem~\ref{th:arc} if \(\delta\ne0\).
If \(\delta=0\), then \(\chi\) vanishes on the arc and is
strictly positive on \(V\). Again the minimum principle puts
the arc in the support. Closedness gives the endpoints.

Finally, on \(A_L\setminus\{-1\}\) the first generator is
elliptic. A finite order image contradicts faithfulness since
the generator has infinite order in the modular group. An
infinite order elliptic precludes discreteness. These points
therefore belong to the open subset \(U\setminus\DF\) of the
support.
\end{proof}

For the two positive generators the projected semigroup is
the full group, since \((\sigma_1\sigma_2)^3\) projects to
the identity and its cyclic permutations supply positive
inverses. Elzenaar, Gong, Martin and Schillewaert
\cite[Remark 6.2]{EGMS} describe a visual resemblance between
Alexander zeros of closed three-braids and parameters with
indiscrete image. Theorem~\ref{th:support} specifies which
part of the bifurcation locus enters the limiting measure and
where the boundary of the maximum contributes separately.

\begin{corollary}\label{cor:real}
For the original uniform positive walk,
\[
           \supp\nu\cap\R=\{-1/r_*,-1,-r_*,1\},
         \qquad 0.78138<r_*<0.78139 .
\]
For any continuous map \(\gamma:[0,1]\to\Cstar\) whose image
\(C\), together with its reciprocal \(C^{-1}\) and the unit
circle, contains the support, we have
\(\overline{A_L}\subset C\cup C^{-1}\). In particular \(C\)
must meet the real axis at \(-1\) and at least one further point.
Moreover \(\nu(U\setminus S^1)>0\).
\end{corollary}

\begin{proof}
Theorem~\ref{th:support}, Proposition~\ref{pr:crossing} and
reciprocity give the negative points and \(1\).
For real \(0<t<1\) the row-stochastic operation replacing
\((x_i,x_{i+1})\) by \(((1-t)x_i+t x_{i+1},x_i)\) induces
\(B_i^{\mathsf T}\) on the successive differences
\(x_j-x_{j+1}\). It is nonexpanding in the diameter norm
\(\max_{j,k}|x_j-x_k|\) on the quotient by constant vectors.
The six-step full twist, of positive probability, acts as
\(t^3 I\), a strict contraction. Thus the expected log norm
of the transposed six-step product in this norm is negative.
It remains negative in a complex neighborhood by continuity.
By subadditivity and equivalence of fixed norms,
\(\lambda_1<0\) there, so \(\chi=0\) locally after shrinking
the neighborhood. Reciprocity excludes \(t>1\) as well.

By Theorem~\ref{th:support} there are support points off the
unit circle in \(U\) arbitrarily close to every point of
\(\overline{A_L}\). The set \(C\cup C^{-1}\) is compact, so
it contains that entire closed arc. In particular \(C\) contains
\(-1\). Since \(-r_*\) is also in the support, \(C\) contains
\(-r_*\) or \(-1/r_*\). This rules out the single real
intersection in the limiting support interpretation of
observation (P1) of \cite{DT}, while locating the crossing
proposed in (C1). Finally \(U\setminus S^1\) is open and meets
the support, so its measure is positive.
\end{proof}

In the discussion preceding Theorem 1.19 in \cite{DT}, the two
curves of (C1) are proposed to form the Lyapunov equality locus
and meet the unit circle only at the two cubic roots different
from one. Corollary~\ref{cor:real} contradicts each of these
additional requirements. In fact a small open disk in
\(U\setminus S^1\) meeting the support has positive limiting
mass and avoids the equality locus. By weak convergence a
positive proportion of the zeros enter that disk almost surely
in the sense of a positive lower limit.

\subsection{A walk with a gap near the left arc}

Generation as a group alone allows different behavior. Set
\(A=\sigma_1,\ B=\sigma_2^{-1}\) and give both \(X=AB\)
and \(Y=AB^2\) positive probability. Since \(X^{-1}Y=B\)
and \(XB^{-1}=A\), the two steps generate \(\mathcal B_3\)
as a group. At \(t=-1\) the matrices are
\[
 B_{-1}(X)=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 B_{-1}(Y)=\begin{pmatrix}3&1\\2&1\end{pmatrix}.
\]
Their projective maps send the disk \(|z-3/2|\le3/5\)
strictly inside itself. Indeed after subtracting \(3/2\) the
two maps are \((z-1)/(2z+2)\) and \(-1/(4z+2)\).
The lower-coordinate multipliers have moduli at least \(1.9\)
and \(2.8\). In a complex neighborhood of \(-1\) the strict
inclusions persist, the multipliers have modulus at least
\(1.7\) and the two determinants have modulus less than \(1.3\).
Every product has a projective fixed point in the disk by the
fixed point theorem for a closed disk. One eigenvalue therefore
has modulus at least \(1.7^N\) and the other at most
\((1.3/1.7)^N\). This whole neighborhood is free of Alexander
zeros for every such product. In particular the conclusion
about interior points of the left arc would fail without the
semigroup hypothesis.

\section{Excess mass on the left arc}\label{sec:excess}

The root condition for a closed positive three-braid on
the left arc is a real trace equation. We will count its
crossings with signs. The net count comes from the two
endpoints. For the excess we will find a positive density
of simple crossings of each sign in every interior interval.

\subsection{A real trace equation}

Throughout this section the original generators have equal
probabilities. Write
\[
       p=\frac{\sqrt5-1}{2},\qquad \rho=\frac p2 .
\]

For \(0\le r\le1\) put
\[
 c=\frac{\sqrt{3+r^2}}2,\quad a=\frac{1+r}2,\quad b=\frac{1-r}2,
 \qquad
 X(r)=\begin{pmatrix}c&a\\-b&c\end{pmatrix},
 \quad Y(r)=\begin{pmatrix}c&-b\\a&c\end{pmatrix}.
\]
These matrices have determinant one and are holomorphic in
a complex neighborhood of \([0,1]\). Let
\(\psi=\arccos c\) and \(t=-\exp(2\ii\psi)\). For \(0<r<1\)
this change of variables is locally conformal and traces one
half of \(A_L\). The pair \((X,Y)\) is simultaneously conjugate
over \(\C\) to \((G_1,G_2^{-1})\) with \(u=e^{\ii\psi}\).
Indeed the two traces are \(2c\) and the trace of the first
matrix times the inverse of the second is one for each pair.
The pair \(X,Y\) has no common complex eigenline. Both are
elliptic and a common line would give its conjugate as well,
forcing their product to have eigenvalues on the unit circle,
whereas \(\tr(XY)=4c^2-1>2\). In an eigenbasis of the first
matrix its two distinct eigenvalues and the three traces fix
the diagonal entries of the second matrix, and its determinant
fixes the product of the off-diagonal entries. This product
is nonzero, so a diagonal change of basis gives the desired
conjugacy. The argument also works in a complex neighborhood
of each interior \(r\).

Represent the two \emph{positive} generators by \(X,Y^{-1}\),
and denote their independent successive matrices by \(M_j\).
Use the transfer order
\[
           T_N=M_N\cdots M_1,\qquad
           F_N=\tr T_N-2\cos(N\psi).
\]
Reversal preserves the trace. Indeed each letter is conjugate
to its transpose by the same matrix interchanging the two
coordinates. By \eqref{eq:burau}, on \(0<r<1\) the Alexander
zeros correspond exactly, with multiplicity, to the zeros of
\(F_N\). The determinant on the left of \eqref{eq:burau}
is \(-e^{\ii N\psi} F_N\) and \(H_3(t)\) is nonzero there.

\subsection{An index for signed crossings}

For a real determinant-one matrix \(T\) set
\[
 R(T)e^{\ii\phi(T)}=\frac{\tr T+\ii(T_{21}-T_{12})}{2},
 \qquad R(T)\ge1 .
\]
This is the rotation angle in the polar decomposition, with
\(R=(s+1/s)/2\) for the top singular value \(s\). Along the
interval take a continuous lift \(\phi=\phi(T_N)\). Define
\[
 \alpha=\arccos\!\left(\frac{\cos(N\psi)}{R(T_N)}\right),
 \qquad
 J=\left\lfloor\frac{\phi-\alpha}{2\pi}\right\rfloor+
   \left\lfloor\frac{\phi+\alpha}{2\pi}\right\rfloor.
\]
Then \(J=\phi/\pi+O(1)\), and it changes only at zeros of
\(F_N\). We use jumps between one-sided limits. We may assume
\(F_N\) is not identically zero, as holds almost surely for
all large \(N\). Its zeros are isolated even at the endpoints,
since \(\cos(N\psi)\) is a polynomial in \(c\). Each jump has
absolute value bounded by the multiplicity. Indeed, at a
simultaneous crossing of both floors we have
\(R=1\), \(T_N=\pm I\), and \(\cos(N\psi)=\pm1\).
Both terms of \(F_N\) then have derivative zero at an interior
point, using the determinant condition for the first term.

At a simple zero in the open interval put
\(b_T=T_{21}-T_{12}\) for \(T=T_N\). We have \(b_T\ne0\),
since otherwise \(T\) is symmetric with determinant one and
\(|\tr T|\le2\), forcing \(T=\pm I\). By differentiating
\(F_N=2R(\cos\phi-\cos\alpha)\), the jump is
\begin{equation}\label{eq:orientation}
               -\operatorname{sgn}(F_N' b_T).
\end{equation}
This rule is invariant under cyclic permutation. The trace
is unchanged, and the sign of \(b_T\) is unchanged under
conjugation by a real determinant-one matrix. Indeed the
group is connected and \(b_T\) never vanishes on the conjugacy
class in question.

We calculate the displacement \(\phi(1)-\phi(0)\) using the
reduced word of Section 6. Up to a constant sign and two
factors from fixed finite sets, the matrix of the original
word is a product of \(X,Y\) with letter counts \(n_X,n_Y\).
The lift for the reversed word has the same displacement
because conjugating the transpose by the coordinate interchange
preserves both terms defining the angle. Removing the two
end factors changes the displacement by \(O(1)\). To see this,
for a continuous matrix path the angle of its action on any
fixed vector differs from its polar angle by less than
\(\pi/2\) after alignment of lifts, since the positive part
has positive quadratic form. Thus displacements of polar angles
add up to bounded error for a product of two paths, by applying
this observation also to the moving vector from the second path.

At \(r=0\) the letters \(X,Y\) are rotations through
\(-\pi/6,\pi/6\). At \(r=1\) they preserve the first quadrant.
For each letter the angular displacement of any vector has a
continuous lift in \((-\pi,\pi)\), because no real vector maps
to a negative multiple of itself. Composing these lifts on a
positive vector therefore gives
\[
     \phi(1)-\phi(0)=\frac{\pi}{6}(n_X-n_Y)+O(1).
\]
The last-departure calculation in Section 6 and the strong law
give \(n_X/N\to\rho p\) and \(n_Y/N\to\rho(1-p)\) almost
surely. In particular, if \(Z_N^-\) counts simple negative
jumps on \((0,1)\), then almost surely
\begin{equation}\label{eq:net}
 \#\{r\in(0,1):F_N(r)=0\}
 \ \ge\ \frac{\rho(2p-1)}6\,N+2 Z_N^-+o(N),
\end{equation}
counting multiplicities. The use of one-sided values of \(J\)
at the endpoints costs only bounded error.

For a concrete negative jump, use the positive word
\(112211221122112221\), with \(i\) standing for \(\sigma_i\).
In the original factor order its normalized matrix is
\(P Y^6P\) for \(P=XY\). Direct multiplication, using
\(v=r^2=4c^2-3\), gives
\[
  F_{18}=-4v-19v^2+6v^3+61v^4+37v^5
                   -21v^6-27v^7-9v^8-v^9 .
\]
Its values at \(0.57,0.58\) lie below \(-0.03\) and above
\(0.27\), respectively. Its derivative in \(v\) is greater
than \(27\) between them, by evaluating the positive terms
at the lower endpoint and the negative ones at the upper.
Since \(P\) is symmetric of determinant one, the skew part
of \(P Y^6P\) is the same as that of \(Y^6\), giving
\(b_T=\sin(6\psi)/\sin\psi>0\). Thus the simple root in
this interval contributes \(-1\) to the index. A single
word gives no density bound. The next argument makes
such reversed crossings survive at a positive density of
locations in long random words.

\subsection{A criterion for crossings of either sign}

Here is the local result that supplies the extra crossings.
We state it for real-analytic families of real determinant-one
matrices. A word acts on column vectors with its first letter
on the right. Angles of real lines are taken modulo \(\pi\),
with the counterclockwise orientation.

\begin{proposition}\label{prop:local}
Take independent letters of a common law on a finite alphabet,
each with positive probability. Let the letter matrices and a
real phase \(\psi\) be real analytic near \(r_0\). Suppose that
at \(r_0\) the generated group preserves no nonempty finite set
of real lines. Let \(P,C\) be finite words such that \(P(r_0)\)
is hyperbolic. Denote the attracting and repelling lines of
\(P(r)\) by \(u(r),s(r)\). Assume that
\[
 C(r_0)u(r_0)=s(r_0),\qquad
    \left.\frac{d}{dr}\big(\arg(Cu)-\arg s\big)\right|_{r_0}
                        \ne0 ,
\]
and write \(\epsilon\) for the sign of this derivative.
In every open interval about \(r_0\) there is a constant
\(c_*>0\) such that almost surely, for all sufficiently large
\(N\), the equation
\[
            \tr T_N(r)=2\cos(\ell\psi(r)+\beta)
\]
has at least \(c_*N\) distinct simple solutions in the interval
with sign \(\epsilon\) in \eqref{eq:orientation}, using the
difference of the two sides as \(F_N\). The result holds
simultaneously for all \(\beta\in\R\) and
\(|\ell|\le B N\), for any fixed \(B>0\).
\end{proposition}

The alignment of the attracting and repelling lines is a
heteroclinic tangency in the terminology of Bezerra and Duarte
\cite[Section 7.5]{BD}. They use matchings and tangencies to
study regularity of the Lyapunov exponent. Here the family
is given and we need signed crossings of a closed product.
We begin with \(P^j\) on each side of \(C\). A crossing between
the two propagated directions will persist as we extend both
sides in independent blocks. The last block connects the two
ends. It converts the crossing into an actual solution of the
trace equation. Throughout we track the size of a vector
along the word, to distinguish the solutions produced by
different occurrences of \(C\).

\begin{proof}
\emph{Estimates for a random block.}
Let \(\lambda\) be the top exponent at \(r_0\). It is positive
by Furstenberg's theorem \cite{Furstenberg} since \(P\) is
hyperbolic and there is no finite invariant set of lines.
Let \(\gamma>0\) be the logarithm of the spectral radius of
\(P(r_0)\) divided by its word length. Choose \(K\ge1\) such
that the letters and their inverses have norm at most \(e^K\)
on a fixed complex disk of analyticity about \(r_0\). Put
\[
    a_*=\min(\lambda,\gamma),\qquad
    0<\eta,\tau<a_*/(10^5 K).
\]
Shrink to a closed disk \(D\) about \(r_0\) inside this disk,
with real diameter contained in the prescribed interval.

For a product \(H\) of \(m\) independent letters, and also
for its inverse, we have, on choosing \(D\) small enough,
\begin{equation}\label{eq:block}
 \sup_D\|H\|\le e^{(\lambda+\eta)m},\qquad
 \|H(r)v\|\ge e^{(\lambda-\eta)m},\qquad
 \|H(r)^{\mathsf T}w\|\ge e^{(\lambda-\eta)m}
\end{equation}
with failure probability at most \(C_0e^{-c_0m}\).
Here \(r\) is any one prescribed real point of \(D\) and
\(v,w\) are any prescribed real unit vectors. The constants
are uniform in these choices. Transposition, inversion and
reversal of the independent letters give the same exponent
at \(r_0\), since a two-dimensional determinant-one matrix
and its inverse have the same norm.

For the upper estimate, choose a fixed block length for
which the expected log norm per letter at \(r_0\) is below
\(\lambda+\eta/4\). After shrinking \(D\) the expected log
supremum norm per letter is below \(\lambda+\eta/2\).
Split into independent blocks and use the exponential bound
for deviations of bounded sums, absorbing a bounded remainder.

For the lower estimates, for each of the laws in question
the expected log growth per letter on any starting line is
at least \(\lambda-\eta/4\) at \(r_0\) for all sufficiently
large block lengths. Indeed, otherwise a weak limit of
Cesàro averages of the successive line distributions, with
possibly varying initial lines, would be stationary with
mean one-step log growth at most \(\lambda-\eta/4\).
Every stationary law is atomless, since the atoms of largest
mass would give a finite invariant set. To see directly
that its mean log growth is \(\lambda\), average a product
of \(m\) steps over an independent stationary initial line.
Outside a projective ball of radius \(h\) about the most
contracted line, log growth is at least log norm plus
\(\log\sin h\). On that ball the loss is at most \(2Km\).
Divide by \(m\), let \(m\) tend to infinity, then let \(h\)
decrease to zero. The largest mass of such a ball tends to
zero by compactness and absence of atoms. This proves the
claim, as stationarity makes the mean growth additive.
Choose one fixed sufficiently large block, then shrink \(D\)
so its expected log growth per letter is at least
\(\lambda-\eta/2\) uniformly for real \(r\in D\) and all
initial lines. Iterating, the log increments minus their
conditional expectations are bounded martingale differences.
The exponential deviation bound gives \eqref{eq:block}.

One consequence needed for the last block is
\begin{equation}\label{eq:entry}
          |w^{\mathsf T}H(r)v|\ge
                         \tfrac12 e^{(\lambda-3\eta)m}
\end{equation}
on the same event for large \(m\). Take oriented orthonormal
bases with first vectors \(v,w\). The first column and first
row have lengths at least \(L=e^{(\lambda-\eta)m}\), while
all entries are at most \(U=e^{(\lambda+\eta)m}\) in modulus.
If the first entry were smaller than \(L^2/(2U)\) in modulus,
the product of the off-diagonal entries would have modulus
at least \(3L^2/4\), contradicting determinant one for \(L>2\).

\emph{The two directions at the central word.}
Fix a large integer \(j\) and \(n_0=j|P|\), where \(|P|\)
is the word length. Start with \(P^j,C,P^j\) in that order.
At a later stage the word on each side of \(C\) has length
\(n\). Let \(L_1\) be the transfer from the initial end to
just before \(C\), and \(L_2\) the \emph{inverse} transfer
from the final end to just after \(C\). The full transfer
between the ends is \(L_2^{-1} C L_1\). At each stage we
choose fixed real unit vectors \(v_1,v_2\) and a real root
\(r_*\) of the matching condition
\[
       f(r)=\arg(C L_1v_1)-\arg(L_2v_2)=0\pmod\pi .
\]
Initially use unit representatives of \(u(r_0),s(r_0)\).
The root is \(r_0\). The two directions of
\(P^j v_1,P^{-j}v_2\) converge in \(C^1\) near \(r_0\)
to \(u,s\), by analytic diagonalization and the strict
eigenvalue gap. Thus the initial slope \(f'(r_0)\) has
sign \(\epsilon\) and modulus bounded away from zero for
large \(j\).

Write \(G=G(n)=\gamma n_0+\lambda(n-n_0)\ge a_*n\).
We maintain for \(i=1,2\)
\begin{equation}\label{eq:arms}
   \sup_D\|L_i\|\le e^{G+\eta n},\qquad
          \|L_i(r_*)v_i\|\ge e^{G-2\eta n}.
\end{equation}
For the initial powers this follows by the same diagonalization,
shrinking \(D\) and taking \(j\) large. In fact any partial
segment of the initial repeated word of length \(l\), or
its inverse, has norm at most \(C_1 e^{(\gamma+\eta)l}\)
on \(D\), since only a bounded number of letters at the ends
need be removed.

Extend both sides to \(n'=\lceil(1+\tau)n\rceil\), so the new
blocks have length \(m=n'-n\) between \(\tau n\) and \(2\tau n\).
This replaces \(L_i\) by \(L_i H_i\), where, conditional on
the current word, the two new products are independent, with
the second taken in inverse order and inverted. Require the
upper bounds in \eqref{eq:block} and the transpose bounds at
\(r_*\) against a top right singular vector of \(L_i(r_*)\).
It follows by testing the transpose of \(L_i H_i\) that
\[
     \|(L_i H_i)(r_*)\|\ge
             \|L_i(r_*)\|e^{(\lambda-\eta)m}.
\]
Choose \(v_i'\) maximizing this new norm at \(r_*\).
All choices can be fixed for each finite word separately.
The upper bound in \eqref{eq:arms} is immediate at length
\(n'\). At \(r_*\) the new lower bound has an extra factor
\(e^{\eta m}\) available to allow for a change of root.

\emph{Persistence of the matching condition.}
We give the estimates on a shrinking complex disk to control
the sign as well as the location of the root. Assume \(r_*\)
is in the concentric half of \(D\), as will follow by
summation. Put \(p_i=L_i v_i,\ p_i'=L_i H_i v_i'\) in this
paragraph, where the prime denotes a new vector. Normalize
each by its own length at \(r_*\). By \eqref{eq:arms} and the
preceding bounds the normalized vectors have supremum on \(D\)
at most \(e^{6\eta n}\), also if both vectors on the first
side are multiplied by \(C\) before normalization. Fixed
factors are absorbed by taking \(n_0\) large. Cauchy's estimate
on \(D\) shows that on
\[
                    |z-r_*|\le e^{-40\eta n}
\]
each normalized vector differs from its value at \(r_*\)
by \(O(e^{-34\eta n})\). On the other hand,
\[
           \det(p_i,p_i')=\det(v_i,H_i v_i')
\]
also after the common left multiplication by \(C\). Dividing
by the two lengths at \(r_*\) gives a determinant of modulus
at most \(e^{-2G+15\eta n}\) on this disk, by \eqref{eq:block}
and \eqref{eq:arms}. At the center we can choose the signs
to align the unit vectors. In the real orthonormal frame
starting with the old unit direction, the first coordinates
then stay near one. The difference of the two slopes is
the determinant divided by the product of these coordinates.
Taking the analytic arctangent near zero gives angle lifts
on the disk, with the new matching function \(\widetilde f\)
satisfying
\[
 |\widetilde f-f|\le e^{-2G+20\eta n},\qquad
 |\widetilde f'-f'|\le e^{-2G+65\eta n},\qquad
 |f''|\le e^{90\eta n}.
\]
The derivative estimates hold on the half disk by Cauchy's
inequality and boundedness of the angle lifts there.

As long as the slope at the old root stays bounded away
from zero, the intermediate value theorem and these estimates
give a unique real matching root \(r_*'\) within
\(e^{-2G+30\eta n}\) of \(r_*\). Indeed the old function
has opposite signs at the two ends of that interval and
dominates its perturbation there, and the new derivative
keeps one sign. The change of slope between the two roots
is at most \(e^{-2G+130\eta n}\). The new lengths retain
at least half of their values at \(r_*\), which proves
\eqref{eq:arms} using \(e^{\eta m}\ge2\). The bounds for
the displacements and changes of slope are summable along
the geometric sequence of lengths, with sums arbitrarily
small as \(n_0\) increases. This proves the induction,
including the bound on the slope and the restriction on
the location of \(r_*\).

\emph{Localization along the word.}
At each matching root take the real vector trajectory along
the word with length one just before \(C\), there pointing
along \(L_1v_1\). A site is a position between successive
letters, including the two endpoints. The endpoint lengths
are at most \(C_2 e^{-G+2\eta n}\), by \eqref{eq:arms}
and the matching condition on the second side. At the next
stage all newly added sites thus have lengths bounded by
\[
       C_2 e^{Km-G(n')+2\eta n'}\le e^{-a_*n/2},
\]
using the crude transfer bound from the new endpoints.

We also control changes at every old site. The central unit
vectors just before \(C\) can be signed to differ by at most
\(e^{-2G+60\eta n}\), by the determinant estimate without
\(C\) and the change of root applied to the normalized
vectors above. The transfer from the center to any old site
and its derivative have norms on the half of \(D\) at most
\begin{equation}\label{eq:partial}
                    e^{G+(3\eta+3\tau K)n}.
\end{equation}
Indeed the transfer consists of complete blocks and at most
one partial block, possibly with \(C\). Use \eqref{eq:block}
on the complete random blocks, the partial-power estimate
on the original repeated word, and the crude bound
\(e^{2K\tau n}\) for a partial random block. The same
bounds hold in the inverse direction, as the norms of a
determinant-one matrix and its inverse agree. Cauchy's
estimate gives the derivative bound with a fixed factor
absorbed in the exponent. By \eqref{eq:partial} the change
of vector at each old site has norm at most \(e^{-a_*n/2}\).
Choose \(n_0\) large so that the sum of these errors over
all stages is less than \(1/4\). Every site outside the
initial \(P^j,C,P^j\) then has length less than \(1/4\).

\emph{Closing the product.}
Suppose a final independent word \(H\) of length
\(\tau n\le q\le5\tau n\) connects the two ends, so
\(N=2n+|C|+q\). Starting just before \(C\), the cyclically
reordered matrix is
\[
                       M=L_1 H L_2^{-1} C.
\]
We give the calculation that makes the trace equation a
small perturbation of the matching condition.

For each \(i\) take \(R_i\in\mathrm{SO}(2)\) with first
column \(v_i\), and write
\[
  L_i R_i=Q_i
   \begin{pmatrix} d_i&d_i u_i\\0&d_i^{-1}\end{pmatrix}
     =Q_i U_i,\qquad
  Q_i\in\mathrm{SO}(2),\quad d_i>0
\]
on the real interval. These factors extend analytically to
\(|z-r_*|\le e^{-40\eta n}\). Indeed \(d_i^2=p_i^{\mathsf T}p_i\)
for \(p_i=L_i v_i\). Relative to its value at \(r_*\) this is
\(1+O(e^{-34\eta n})\) by the same normalized vector estimate.
Use its local square root and the column \(p_i/d_i\) followed
by its quarter-turn to form \(Q_i\). Then
\(\|Q_i\|\le2\), \(|d_i/d_i(r_*)-1|=O(e^{-34\eta n})\) and
\(|u_i|\le4e^{3\eta n}\) by the upper bound on \(L_i\).
Put
\[
   h=R_1^{\mathsf T} H R_2,\qquad
   A=U_1 h U_2^{-1},\qquad D_0=Q_2^{\mathsf T} C Q_1 ,
   \qquad Q_1^{\mathsf T} M Q_1=A D_0 .
\]
In particular
\[
     A_{12}=d_1d_2 W,\qquad
     W=(1,u_1)h(-u_2,1)^{\mathsf T}.
\]
Use \eqref{eq:block} and \eqref{eq:entry} on the final word
at \(r_*\), with the two directions in \(W\) normalized
and rotated by the \(R_i\). They are determined by the
interior. Thus except with probability \(C_0e^{-c_0q}\)
we have
\[
         |W(r_*)|\ge\tfrac12 e^{(\lambda-3\eta)q},\qquad
         \sup_{|z-r_*|\le e^{-40\eta n}}|W(z)|
                         \le e^{\lambda q+9\eta n}.
\]
On \(|z-r_*|\le e^{-60\eta n}\), Cauchy's estimate preserves
at least half the lower bound. On this smaller disk,
\[
 |A_{12}|\ge e^{2G+\lambda q-6\eta n},\qquad
 \max\{|A_{11}|,|A_{21}|,|A_{22}|\}\le e^{\lambda q+8\eta n}.
\]
For example \(A_{11}=(d_1/d_2)(1,u_1)h(1,0)^{\mathsf T}\),
and \(A_{22}=(d_2/d_1)(0,1)h(-u_2,1)^{\mathsf T}\).
The ratios of the \(d_i\) are at most \(4e^{3\eta n}\)
in modulus. Also \(\cos(\ell\psi+\beta)\) is bounded there
uniformly in both phase parameters, since \(N=O(n)\) and \(\psi\)
is real on the real interval. We obtain
\begin{equation}\label{eq:close}
 \frac{\tr M-2\cos(\ell\psi+\beta)}{A_{12}}
         =(D_0)_{21}+E,\qquad
 |E|\le e^{-2G+20\eta n},\qquad
 |E'|\le e^{-2G+81\eta n},
\end{equation}
with the derivative bound on the half disk.

At \(r_*\), \((D_0)_{21}=0\), \(b=(D_0)_{11}\) is bounded
away from zero, and \((D_0)_{21}'=b f'(r_*)\) by the definition
of the matching angle. The second derivative of \((D_0)_{21}\)
is bounded by \(e^{82\eta n}\) on the smaller disk by Cauchy's
estimate from the disk of radius \(e^{-40\eta n}\).
The same perturbation argument as before now gives a simple
real root \(\widehat r\) of the trace equation within
\(e^{-2G+25\eta n}\) of \(r_*\). At this root we have
\[
 \frac{F_N'}{A_{12}}=b f'(r_*)+o(1),\qquad
 \frac{(AD_0)_{12}}{A_{12}}=1/b+o(1),\qquad
 \frac{|(AD_0)_{11}|+|(AD_0)_{21}|}{|A_{12}|}
                             \le e^{-2G+21\eta n},
\]
where \(F_N\) includes the phase \(\beta\).
Indeed \((D_0)_{21}=-E\) at the new root, and the lower
right entry of \(D_0\) at the old root is \(1/b\).
By \eqref{eq:orientation} the new crossing has sign
\(\epsilon\).

\emph{Localization after closing.}
For the eigenvalue \(\exp(\ii(\ell\psi(\widehat r)+\beta))\),
the matrix \(AD_0\) has an eigenvector \((1,z)^{\mathsf T}\)
with \(|z|\le e^{-2G+23\eta n}\) by its first row.
This eigenline is unique even for a repeated eigenvalue,
since the upper right entry is nonzero. Transport
\(Q_1(\widehat r)(1,z)^{\mathsf T}\) from the central site.
After one circuit the trajectory is multiplied by a scalar
of modulus one, so lengths are well defined on the cyclic
word. The new central vector differs from the previous one,
with sign chosen appropriately, by at most
\(e^{-2G+68\eta n}\) by Cauchy's estimate on \(Q_1\) and the
root displacement. Use \eqref{eq:partial} to compare all old
sites, propagating backward to the left and forward to the
right. Their vectors differ by at most
\(e^{-G+(72\eta+3\tau K)n}\). Thus both old endpoints still
have exponentially small lengths. Even after multiplication
by \(e^{Kq}\) these lengths are less than \(e^{-a_*n/2}\).
Every site of the connecting word therefore has small length.
The maximum of the final trajectory lies in the original
\(P^j,C,P^j\), since outside it the lengths are less than
\(1/2\), whereas the central length is at least one.

\emph{A positive density of distinct roots.}
Embed the sample in a two-sided independent sequence.
At each site ask for the prescribed initial word centered
there, with the site directly before \(C\), and for successful
extension at every stage \(n\mapsto\lceil(1+\tau)n\rceil\),
without a connecting word. This event has probability
\(p_*>0\). The initial word has fixed positive probability,
and conditional on it the failure probabilities at successive
stages before the first failure sum to at most
\(\sum_n 2 C_0 e^{-c_0\tau n}<1/2\), where \(n\) ranges over
the prescribed lengths starting at sufficiently large \(n_0\).
By the ergodic theorem the sites with this property have
asymptotic frequency \(p_*\).

For a word of length \(N\), take the largest prescribed \(n\)
with \(2n+|C|+\tau n\le N\). Then
\(\tau n\le q=N-2n-|C|\le5\tau n\) for large \(N\), and
\(n\) is comparable to \(N\). Consider all sites
\(n\le i\le N-|C|-n\), indexing the first site by zero.
By subtracting two prefix counts, \(p_*q+o(N)\) of these
sites have the infinite extension property almost surely.
For each site the remaining \(q\) letters in cyclic order are
independent of the interior of length \(2n+|C|\). The event
of success \emph{up to length \(n\)} followed by failure of
the connecting estimates has probability at most
\(C_0e^{-c_0q}\). This step uses conditioning only on the
finite interior. Summing over sites and \(N\), almost surely
no such failure occurs for large \(N\). The estimates apply
simultaneously to all the allowed phase parameters.

For fixed \(\ell,\beta\), the same root coming from different
sites specifies the same eigenvalue and hence the same
cyclic trajectory up to scalar. Choose one site of maximal
length along it. Every construction of this root must have
that site within the initial \(P^j,C,P^j\). At most
\(2n_0+|C|+1\) centers are possible. Thus a positive
multiple of \(N\) distinct roots have the required sign,
proving the proposition.
\end{proof}

\subsection{Opposite crossings in every interval}

\begin{proof}[Proof of Theorem~\ref{th:excess}]
For \(0<r<1\) the product \(P=XY=XX^{\mathsf T}\) is
positive definite and hyperbolic. It is realized up to sign
by a positive word in the available letters \(X,Y^{-1}\).
Indeed \(\tr(XY^{-1})=1\) gives
\((XY^{-1})^3=-I\), so \((XY^{-1})^2 X=-Y\).
This also realizes all powers of \(Y\) up to sign. A finite
invariant set of real lines would be contained in the two
eigenlines of \(P\). The elliptic \(X\) fixes neither of them
and cannot exchange them, since \(X^2\) is still elliptic.

Write the attracting and repelling directions of \(P\) as
\[
       u=(\cos\xi,\sin\xi)^{\mathsf T},\quad
       s=(-\sin\xi,\cos\xi)^{\mathsf T},\qquad
       0<\xi<\pi/4,\qquad \tan(2\xi)=2c.
\]
The formula follows from \(P_{11}-P_{22}=r\) and
\(P_{12}=cr\). In any open subinterval of \(0<r<1\), choose
\(m\) large enough and an integer \(k\) so that the corresponding
range of \(\psi\) contains
\([ (k+1/2)\pi/m,(k+1)\pi/m ]\).
By the power formula for a matrix of trace \(2\cos\psi\),
\begin{align*}
  u^{\mathsf T}Y^m u
    &=\sin(m\psi)\left(\cot(m\psi)+
                        \frac{r\sin(2\xi)}{2\sin\psi}\right),\\
  s^{\mathsf T}Y^m u
    &=(a\cos^2\xi+b\sin^2\xi)\frac{\sin(m\psi)}{\sin\psi}.
\end{align*}
On the interior of this half-period the parenthesis has
strictly positive derivative in \(r\), since \(\psi\) decreases
and \(\xi\) increases. It goes from \(-\infty\) to a positive
value. At its zero the derivative of the angle from \(s\)
to \(Y^m u\) is
\[
        -\frac{(u^{\mathsf T}Y^m u)'}{s^{\mathsf T}Y^m u}<0.
\]
For \(X^m=(Y^m)^{\mathsf T}\) the first expression is the
same, and the second has coefficient
\(-(b\cos^2\xi+a\sin^2\xi)\) in place of the positive one.
This gives the positive crossing at the same parameter.
Signs multiplying whole words do not affect the directions.

Apply Proposition~\ref{prop:local} with \(\ell=N,\ \beta=0\) for
both choices of \(C\), on a countable base of intervals.
Almost surely each nondegenerate subinterval of \((0,1)\)
therefore contains linearly many distinct simple roots
of each sign. By conjugation this gives the subarc conclusion.
In particular \(\liminf Z_N^-/N>0\). Doubling \eqref{eq:net}
to include the conjugate half and using \(r_N/N\to1\) gives
\[
     \liminf_N\nu_N(A_L)>
     \frac{\rho(2p-1)}{3}=\frac{7-3\sqrt5}{12}.
\]
Add the right-arc limit \(2/3\) from Theorem~\ref{th:arc}
for the circle. Finally apply the closed-set upper bound of
weak convergence to the closed arc and circle. The arc
endpoints have zero limiting mass by Theorem~\ref{th:main}.
\end{proof}

\section{The first zero near the midpoint of the left arc}\label{sec:midpoint}
\label{sec:nearest}

We prove Theorem~\ref{th:nearest}. Use the local complex
coordinate \(z\) given by \(t=-e^{2\ii z}\), with \(z=0\)
at \(t=-1\). The matrices \(X,Y\) of Section~\ref{sec:excess}
are now holomorphic in \(z\), with
\[
    c=\cos z,\quad r=\sqrt{4\cos^2 z-3},\quad
    a=(1+r)/2,\quad b=(1-r)/2 .
\]
Use the branch \(r(0)=1\). At zero they are the two positive
shears, with \(X(0)\) upper triangular. The traces of all
normalized words agree with those in the Burau representation
also at zero by continuation. We write \(p=(\sqrt5-1)/2\)
as in the theorem.

\subsection{Products with short runs}

A run is a maximal string of identical letters in a word
in \(X,Y\). Let \(J_0\) interchange the two coordinates.
As \(Y=J_0 X J_0\), a product with successive run lengths
\(m_1,\ldots,m_l\) is the product of the following matrices,
up to coordinate interchanges at its ends:
\begin{equation}\label{eq:run}
 H_m=X^m J_0=
 \begin{pmatrix}
    a\sin(mz)/\sin z&\cos(mz)\\
    \cos(mz)&-(\sin z/a)\sin(mz)
 \end{pmatrix}.
\end{equation}
If the first and last letters differ, there is an even number of
runs and the product is conjugate to \(H_{m_1}\cdots H_{m_l}\).
Call the lengths \(1\le m\le M\) short. Work on
\(|z|\le R=\pi/(M+C_0)\), for a sufficiently large
absolute constant \(C_0\).

For \(R\) sufficiently small, all short-run matrices send
the closed projective disk
\[
                \mathcal D=\{w:|w-5/8|\le7/8\},
                \qquad w=v_2/v_1 ,
\]
into one fixed compact subset of its interior. For bounded
\(m\) this follows by continuity from the maps
\(w\mapsto1/(m+w)\) at zero. They send the disk of real
diameter \([-1/4,3/2]\) to the disk of diameter
\([1/(m+3/2),1/(m-1/4)]\). For large \(m\), use
\[
    \left|\frac{\sin(mz)}{\sin z}\right|
                        \ge c_0\min(m,M+C_0-m).
\]
Indeed \(|\sin w|/|w|\) on \(|w|\le\pi\) is bounded below
by a positive constant times \(\pi-|w|\), by the simple
zeros at \(\pm\pi\). The other entries in \eqref{eq:run}
are bounded, so the images are uniformly close to zero for
\(m\) and \(C_0\) sufficiently large.

Two consequences will be useful. First, the projective maps
are strict contractions by a common factor \(0<\theta<1\)
in the hyperbolic metric of the open disk, by Schwarz--Pick
and the compact inclusion. A product \(G\) of \(l\) such
matrices has a fixed line in this disk, with derivative at
most \(\theta^l\) in modulus. Since \(|\det G|=1\), the
eigenvalue along this line has modulus at least
\(\theta^{-l/2}\). Hence
\begin{equation}\label{eq:tracerun}
                 |\tr G|\ge\theta^{-l/2}-\theta^{l/2}.
\end{equation}
Second, for a vector whose slope is real and in
\([4/5,5/4]\), the first coordinate after any sequence of
short runs is nonzero, with the final slope in \(\mathcal D\).
The same is true from the other end for row vectors, by
symmetry of \(H_m\). The scalar pairing of a product with
two such boundary vectors is nonzero, since a zero would
require a final slope in \([-5/4,-4/5]\). Coordinate
interchanges at the outer ends do not affect the assertion.

\subsection{The reduced walk and a finite-product estimate}

Let \(\Lambda(z)\) be the top exponent of independent
\(X,Y\) with respective probabilities \(p,1-p\).
On a fixed neighborhood of zero,
\begin{equation}\label{eq:potentialnear}
             \chi(-e^{2\ii z})=\rho\Lambda(z)
                                +\tfrac12\log|e^{2\ii z}|.
\end{equation}
Indeed, the reduced blocks in Section 6 agree, apart from
\(o(N)\) terminal blocks, with the start of one independent
sequence of these letters. Their number divided by \(N\)
tends to \(\rho=p/2\). At each fixed parameter the end
factors and changes in the terminal blocks cost \(o(N)\)
in log norm. Apply the almost sure limit for the independent
sequence along the random lengths. This gives
\(\lambda_*=\rho\Lambda\), using the simultaneous conjugacy
of Section~\ref{sec:excess} off zero and the shear matrices
themselves at zero. The normalized exponent is continuous
and positive at \(t=-1\) by Section 7. Thus it gives the
active term in the maximum near that point, proving
\eqref{eq:potentialnear}.

Consider also the walk on \(\sigma_1,\sigma_2^{-1}\) with
these two probabilities, called the reduced walk in this
section. It generates the braid group. Its quotient word
has one order-three syllable per step, hence its own span
rate is one by Theorem~\ref{th:tails}. Denote its limiting
zero law by \(\nu^{\rm red}\). In the local coordinate \(z\)
let
\[
               \omega=(2\pi)^{-1}\Lap\Lambda .
\]
On a fixed neighborhood of zero the pullbacks of \(\nu\)
and \(\nu^{\rm red}\) are \(\rho\omega\) and \(\omega\),
respectively. For the latter statement the normalized
exponent is \(\Lambda\), positive near zero by
\eqref{eq:potentialnear} and the positivity for the original
walk, so the endpoint exponents again do not intervene.

For this two-letter law let \(T_j\) be a product of length
\(j\), and let \(v,w\) be independent real unit vectors,
independent of the letters, with uniform slopes in
\([4/5,5/4]\) and positive first coordinates. Set
\[
          A_j(z)=\E\log|w^{\mathsf T}T_j(z)v|.
\]
On a fixed small complex disk we claim that
\begin{equation}\label{eq:rapid}
        A_{2j}(z)-A_j(z)=j\Lambda(z)+O(e^{-c_1 j}).
\end{equation}
We give details because an error merely bounded in \(j\)
would overwhelm the small masses considered here.

At zero the two positive shears generate a group with no
finite invariant set of lines and with a hyperbolic element.
The fixed-block proof of \eqref{eq:block} gives, uniformly
for prescribed complex unit vectors \(v_0\) and complex \(z\)
near zero,
\[
          \Pr\{\|T_j(z)v_0\|< e^{c_2j}\}\le C e^{-c_2j}
\]
for some \(c_2>0\). Indeed at zero either the real or the
imaginary part of \(v_0\) has norm at least \(1/\sqrt2\),
giving the required lower bound for the expected log growth
on one fixed block. Extend by continuity and iterate.
For the distance \(d([x],[y])=|\det(x,y)|/(\|x\|\|y\|)\)
on complex lines this implies, for small fixed \(\alpha>0\),
\[
      \E d(T_j x,T_j y)^\alpha
                     \le C e^{-c_3j} d(x,y)^\alpha .
\]
Indeed outside the two exceptional events the distance ratio
is at most \(e^{-2c_2j}\), and always at most \(e^{Cj}\).
Averaging against a stationary law, which exists by compactness,
shows that the expectation of any uniformly \(\alpha\)-Hölder
test on the image line approaches its stationary mean
exponentially fast, uniformly in the starting line and \(z\).

The two tests we need, for unit \(x\), are the mean one-step
log growth and the function \(\E_w\log|w^{\mathsf T}x|\).
The former is uniformly Lipschitz. For the latter,
\(\Pr_w\{|w^{\mathsf T}x|<h\}\le C h\), by using the larger
real or imaginary part and the bounded angular density.
Truncating the logarithm at \(\log h\) costs \(O(h)\),
and the truncated test is \(O(1/h)\)-Lipschitz in projective
distance, by aligning unit representatives. This gives
exponent \(1/2\). Summing the expected log increments gives
\(A_j=j\Lambda+D(z)+O(e^{-c_4 j})\). To identify the linear
coefficient, the expected log length of \(T_j v\) differs
from the expected log norm by \(O(1)\), by projecting onto
a top left singular vector and applying the same small-value
bound to \(v\). This proves \eqref{eq:rapid}.

The measure \(\omega_j=(2\pi)^{-1}\Lap A_j\) counts the
expected zeros of the scalar pairing, with multiplicity.
Indeed its log modulus has a locally bounded positive part
for each fixed \(j\) and an integrable negative part by the
estimates just given, so Fubini applies. On a fixed smaller
disk every sample has at most \(Cj\) zeros by Jensen's formula.
The modulus is at most \(e^{Cj}\) on the larger disk and is
bounded below by a positive constant at zero by positivity
of both boundary vectors and the shears.

\subsection{The contribution of a long run}

Define a random variable
\[
  V=\cfrac1{L_1+\cfrac1{L_2+\cfrac1{L_3+\cdots}}}
\]
with independent positive integer run lengths. Odd \(L_i\)
have probabilities \(\Pr(L_i=l)=p(1-p)^{l-1}\), and even
\(L_i\) have probabilities \((1-p)p^{l-1}\). Let \(S=V+V'\)
for an independent copy \(V'\). These laws have no atoms.
Indeed the infinite continued fraction determines its digits,
and any prescribed digit sequence has probability zero.
Put
\begin{equation}\label{eq:profile}
 \mathcal P(x)=2\rho(1-p)^2 p^{-x}
               \sum_{k\in\Z}p^k\,\Pr\{k+S>x\}.
\end{equation}
The sum is locally uniformly convergent since \(0<S<2\).
Thus \(\mathcal P\) is continuous, positive and of period one.

Fix a bounded real \(x\), let \(M\) tend to infinity through
integers, and put \(D_x=\{|z|<\pi/(M+x)\}\). We claim
\begin{equation}\label{eq:disk}
        \lim_{M\to\infty}p^{-M}\omega(D_x)
           =2(1-p)^2\sum_{k\in\Z}p^k\Pr\{k+S>x\}.
\end{equation}
Choose \(j=\lceil C_5 M\rceil\) with \(C_5>2\) sufficiently
large. For \(l=j,2j\) consider \(\omega_l(D_x)\).
By the short-run disk criterion, there are no such zeros
unless a run has length at least \(M-C_6\) for a fixed
integer \(C_6\), taken larger than \(|x|+C_0+4\).
Apart from an event of probability \(o(p^M)\), any such
word has exactly one long run \(X^m\), where
\[
        M-C_6\le m\le M+\sqrt M,
\]
and all other runs have length at most \(\sqrt M\).
Indeed a long \(Y\)-run, an even longer \(X\)-run, and two
disjoint runs of lengths at least \(M-C_6,\sqrt M\) have
total probability at most
\[
  C l(1-p)^{M-C_6}+C l p^{M+\sqrt M}
                              +C l^2 p^{M-C_6+\lfloor\sqrt M\rfloor}.
\]
The \(O(l)\) bound on the number of zeros makes their
total contribution \(o(l p^M)\).

For the remaining words write the matrix coefficient with
the single long factor \(H_m\) in the middle. Divide out
the nonvanishing first coordinates of the two surrounding
vectors. The resulting function is
\begin{equation}\label{eq:single}
 a\frac{\sin(mz)}{\sin z}
       +(\alpha(z)+\beta(z))\cos(mz)
       -\alpha(z)\beta(z)\frac{\sin z}{a}\sin(mz),
\end{equation}
where the incoming column and outgoing row have slopes
\(\beta(z),\alpha(z)\). They are bounded and holomorphic
on a disk of radius at least \(c/\sqrt M\) by the short-run
criterion. On \(|mz|\le3\pi/2\) their values differ from
those at zero by \(O(M^{-1/2})\). In the variable \(w=mz\),
\eqref{eq:single} divided by \(m\) is
\(\sin(w)/w+O(1/m)\) there. Rouché's theorem gives exactly
two zeros, one near each of \(\pm\pi\). Both are real by
conjugation symmetry, opposite by evenness, and simple.
Substituting \(z=\pi/(m+\zeta)\) for bounded \(\zeta\)
in \eqref{eq:single} gives
\[
                 \zeta-\alpha(0)-\beta(0)+o(1),
\]
locally uniformly also for complex \(\zeta\), so the positive
zero is \(\pi/(m+\alpha(0)+\beta(0)+o(1))\).

For \(m=M+k\) with \(k\) fixed, a specified interior run
has probability \((1-p)^2p^m\), since its neighbors are
both \(Y\). Conditional on this event the two surrounding
words are independent. At zero the successive projective
maps from \eqref{eq:run} are \(w\mapsto1/(l+w)\).
Reading outwards from the long run on each side gives
alternating \(Y,X\) runs, with the geometric laws in the
definition of \(V\). Hence whenever both surrounding
lengths tend to infinity, \(\alpha(0),\beta(0)\) tend
jointly in law to independent copies of \(V\). For example,
couple each side to an infinite word. The innermost complete
digits stabilize and the effect of the outer boundary
condition tends to zero by continued fraction convergence.
The probability of another run longer than \(\sqrt M\)
tends to zero under this conditioning.

For each fixed \(k\) there are \(l-m-1\) possible interior
locations, apart from which the two end locations contribute
\(O(p^m)\) on the good event. Locations within \(\sqrt M\)
of the ends cost \(O(\sqrt M\, p^m)\). At all remaining
locations the conditional probability of the two zeros lying
in \(D_x\) tends uniformly to \(\Pr\{k+S>x\}\), by the
joint limit and absence of atoms. Thus the contribution for
this \(k\) equals
\[
       2(l-m-1)(1-p)^2 p^m \Pr\{k+S>x\}+o(l p^M).
\]
The sum for \(k>K\) is \(O(l p^{M+K})\) on the good event
because there are at most two zeros. Subtract the formulas
for \(2j\) and \(j\) and divide by \(j p^M\). The difference
of the location counts is exactly \(j\). This gives the
right side of \eqref{eq:disk} for
\((\omega_{2j}(D_x)-\omega_j(D_x))/(j p^M)\).

For clarity, the passage to \(\omega\) uses smooth tests.
For fixed \(h>0\) choose a radial function between zero and
one equal to one on \(D_{x+h}\) and zero outside \(D_x\).
Its Laplacian has \(L^1\) norm \(O_h(M^2)\) by rescaling
a fixed cutoff across the annulus of width comparable to
\(M^{-2}\). Thus \eqref{eq:rapid} gives error \(o(p^M)\)
on this test for \(\omega-(\omega_{2j}-\omega_j)/j\),
on taking \(C_5\) large enough. Bound the two positive
measures \(\omega_{2j},\omega_j\) separately between the
two disks, using opposite endpoints for subtraction.
The resulting error after scaling is bounded by a constant
times the difference of the series at \(x+h,x\), up to
\(o(1)\). The same argument with \(x,x-h\) bounds the
other side. Letting \(h\) tend to zero proves \eqref{eq:disk}.
Monotonicity and continuity give uniform convergence for
\(x\) in a compact interval.

The profile is nonconstant. Write \(b_0=-\log p\).
Periodizing \(e^{b_0 y}\Pr\{S>y\}\) gives \(\mathcal P\)
up to the positive prefactor. Its Fourier coefficient at
integer \(n\) is, up to that factor,
\[
       \frac{\E e^{(b_0-2\pi\ii n)S}}{b_0-2\pi\ii n}
       =\frac{(\E e^{(b_0-2\pi\ii n)V})^2}{b_0-2\pi\ii n}.
\]
If all nonconstant coefficients vanished, the law of \(V\)
weighted by \(e^{b_0 V}\) would be a constant multiple of
Lebesgue measure on \([0,1]\). This contradicts
\(\Pr\{V<1/m\}=(1-p)^{m-1}\). Finally
\(|t+1|=2|\sin z|=2|z|(1+O(|z|^2))\), which changes the
argument \(M+x\) by \(o(1)\). Equation~\eqref{eq:disk}
gives the full disk formula of the theorem.

\subsection{The mass lying exactly on the arc}

We next realize the same leading term by actual roots on
the circle for the reduced walk. This step matters since
the plane support also approaches the arc from both sides.
Fix a finite list of offsets \(k\), put \(m=M+k\), and
mark a maximal cyclic run \(X^m\) in the reduced walk of
length \(N\). At each specified location this event has
probability \((1-p)^2p^m\) for large \(N\). Work conditionally
on this event, so the two neighboring letters are \(Y\).
Take \(n_0=\lceil\sqrt m\rceil\) letters on each side and
use the matching construction of Proposition~\ref{prop:local},
now with these random initial words in place of \(P^j\).

We justify this change. Denote the forward transfers on
the two sides by \(U,V_0\) in chronological order, so the
two arms are \(L_1=U,\ L_2=V_0^{-1}\), and put
\(v=(1,1)^{\mathsf T}/\sqrt2\). Take \(v_1=v\) and \(v_2\)
its counterclockwise quarter-turn. Then \(L_2v_2\) is the
quarter-turn of \(V_0^{\mathsf T}v\). Thus the matching
equation is exactly
\[
                      v^{\mathsf T}V_0 X^m U v=0.
\]
Use the coordinate \(\zeta=\pi/z-m\) on a bounded disk in
the \(\zeta\)-plane, say \(|\zeta|\le10\). Since the adjacent
letters are \(Y\), write \(Uv\) in the direction
\((\beta,1)^{\mathsf T}\) and \(v^{\mathsf T}V_0\) in the
direction \((1,\alpha)\). The normalized equation is
\eqref{eq:single}, hence equals
\(\zeta-\alpha(0)-\beta(0)+o(1)=0\), where the arguments
zero in the slopes refer to \(z=0\). The convergence is
uniform with one derivative on \(|\zeta|\le5\), by Cauchy's
estimate. The core matrix and its inverse are uniformly
bounded in this coordinate. Consequently the real matching
root has angular slope bounded away from zero. This follows
also by dividing the scalar pairing by the two vector
lengths to obtain the sine of the matching angle, up to
sign. The additional normalization factors at the root
are bounded above and away from zero.

For the growth bounds take \(\lambda\) at \(z=0\) for the
reduced walk and \(G(n)=\lambda n\). With conditional
probability \(1-o(1)\) both initial arms satisfy
\eqref{eq:arms} and the needed bounds for partial products.
Here are details ensuring uniformity in \(m\). The full arms
at zero satisfy \eqref{eq:block}, with prescribed directions,
and the upper bound on a fixed disk about zero, with the
tolerance there reduced to \(\eta/2\). Conditioning on the
two specified adjacent letters costs a bounded factor in
failure probability. At \(|z|=O(1/m)\), each letter differs
entrywise from its value at zero by \(O(m^{-2})\).
At zero the two positive coordinates along any product of
at most \(n_0\) shears starting at \(v\) have ratio and
reciprocal at most \(n_0+1\). Positivity therefore bounds
the relative error in each coordinate throughout by
\[
                (1+C(n_0+1)/m^2)^{n_0}-1=O(1/m).
\]
Indeed the old relative error does not increase under a
positive shear, and the entrywise perturbation adds at most
\(C(n_0+1)/m^2\) times one plus that error. This applies
also to transposes and hence to the second direction.
Similarly the absolute values of the entries of each
partial product are at most a constant times the norm of
the full product at zero, by replacing the letters by their entrywise absolute values
before testing on \(v\). The resulting nonnegative product
obeys the same perturbation bound and dominates the
absolute values of the original entries. At zero the full
product dominates any partial one entrywise. Inversion
preserves the norm. These estimates give the initial lower
bound at the matching root and the partial-product estimate
on the fixed \(\zeta\)-disk.

All subsequent steps of Proposition~\ref{prop:local} apply
with the same constants. The upper block estimates hold on
this disk by inclusion in a fixed \(z\)-disk. The phase
\(\ell\pi/(m+\zeta)\), with \(\ell\) the exponent sum of the
reduced walk, has derivative \(O(N)\) there. The closing
calculation therefore applies uniformly. The construction
succeeds with conditional probability \(1-o(1)\) as \(m\)
increases, uniformly for sufficiently large \(N\) depending
on \(m\), by summing the exponential failure probabilities
from \(n_0\) on. Its change in \(\zeta\) is \(o(1)\).
For each cyclic location we use two equal arms and put the
connecting word opposite that location. Only the expected
number of successes is needed, so we can use all \(N\)
locations.

Discard marks within cyclic distance \(3M\) of any other
mark in the fixed list. The conditional probability of this
loss is \(O(Mp^{M-O(1)})\), by maximality of the marked
runs and independence of their disjoint interiors. All
surviving windows of length \(m+2n_0\) are disjoint. Thus
the eigenvector maximum argument gives distinct roots.
For any fixed \(h>0\), keep the marks satisfying
\(k+\alpha(0)+\beta(0)>x+h\). Each successful such mark
gives a root in \(D_x\) on the positive real \(z\)-axis
and a conjugate partner on the negative side.
The conditional limiting law of the sum of slopes is \(S\),
as before.

Take expectations and then let \(N\to\infty\) for each \(M\).
The expected number of roots in a fixed closed arc divided
by \(N\) has limit superior at most its \(\nu^{\rm red}\)-mass,
by weak convergence, the span rate one and bounded convergence
for the upper bound. Indeed the spans divided by \(N\) are
uniformly bounded. No endpoint has positive limiting mass.
Since the local pullback of \(\nu^{\rm red}\) is \(\omega\),
we obtain
\[
 \liminf_{M\to\infty}p^{-M}\omega(D_x\cap\R)
          \ge 2(1-p)^2\sum_{k\ {\rm in\ the\ list}}
                              p^k\Pr\{k+S>x+h\}.
\]
Enlarge the list and let \(h\downarrow0\). The full disk
upper bound \eqref{eq:disk} agrees with this expression
in the limit. As before the convergence is uniform for
bounded \(x\) by monotonicity. Returning to \(t\) proves
the asserted arc formula.

\subsection{The longest run before and after cyclic reduction}

For the original positive walk put \(b_0=|\log p|\).
Write the order-three syllables of its reduced word as \(X\)
for \(y^{-1}\) and \(Y\) for \(y\). Let \(L_N\) be the
length of a longest run of such signs before cyclic reduction.
Almost surely
\begin{equation}\label{eq:long}
             L_N\le(\log N)/b_0+O(\log\log N).
\end{equation}
To see this, at the first time a specified run length \(m\)
is reached before time \(J\), the chance that all current
signs survive forever is bounded below by a fixed positive
number. Indeed the next step may append a sign and the walk
then never return to the old level, as in Section 6. In that
event the run occurs among the first \(J\) signs of the
permanent independent word. A union bound gives
\[
             \Pr\{\max_{N\le J}L_N\ge m\}\le C Jp^m .
\]
Take dyadic \(J\), \(m=\lceil(\log J+3\log\log J)/b_0\rceil\)
and apply Borel--Cantelli. The same union bound for the
permanent word shows that its first \(O(\log N)\) signs have
longest run \(O(\log\log N)\) almost surely.

Cyclic reduction cancels only \(O(\log N)\) pairs of syllables
almost surely. Indeed if \(l\) pairs of order-three syllables
cancel, the first \(l\) signs must match, in reverse and
with opposite signs, the last \(l\). The same positive
conditional probability of preserving all current signs
bounds the probability of this event by
\(CN[2p(1-p)]^l\), after summing over the at most \(N\)
possible lengths. The matched sets of indices are disjoint.
Take \(l=\lceil C'\log N\rceil\) with \(C'\) large. There
can then be at most one additional fusion of like syllables.
The exposed initial signs belong to the permanent prefix
for large \(N\), since \(\min_{j\ge N}R_j\sim\rho N\).
In a run straddling the join, the contribution from this
initial side is \(O(\log\log N)\), by the permanent word
bound, allowing a further run of length \(O(\log N)\) in
the prefix under consideration by \eqref{eq:long}. The final
side contributes at most \(L_N\). Hence \eqref{eq:long}
also holds for the cyclic longest run.

By \eqref{eq:changes} there are at least \(cN\) changes of
letter for some \(c>0\) eventually, even after these deletions.
Rotate the cyclically reduced word to start at a change,
so it consists of blocks \(y^{\pm1}a\) and its first and
last signs differ. The normalized matrix is conjugate up
to sign to a product as in \eqref{eq:run}. For large \(N\) choose an integer
\(M=(\log N)/b_0+O(\log\log N)\) bounding all cyclic run
lengths from above. On \(|z|\le\pi/(M+C_0)\) the modulus
of the trace grows at least exponentially in \(N\) by
\eqref{eq:tracerun}, while
\(2|\cos(Nz)|\le2e^{N|z|}=e^{o(N)}\). Thus there is no
Alexander zero in this disk of parameters. Since
\(|t+1|=2|z|(1+O(|z|^2))\), this proves
\begin{equation}\label{eq:lowerdistance}
            \frac{2\pi}{d_N}\le\frac{\log N}{b_0}
                                +O(\log\log N)
               \qquad\text{almost surely}.
\end{equation}

\subsection{Creating a zero by one long run}

We now construct a core of length \(O(m)\) with probability
\(p^m e^{-o(m)}\) or greater, giving a zero at a real parameter
\(z=(\pi+o(1))/m\). We need uniformity as \(m\) grows with the sample size.

\emph{A positive word realizing \(X^m\).}
There are constants \(c_2,C_2>0\) and lengths \(h_m\le C_2 m\)
such that a random positive word of length \(h_m\) projects to
\(\sigma_1^m\) in the modular group with probability at least
\(c_2 p^m/m\). In fact the permanent word begins with \(m\)
letters \(X\) with probability \(p^m\). Just before the last
departure from level \(m\) all these signs are present.
By the exponential point bound used in \eqref{eq:changes},
\[
        \Pr\{\exists k\ge C_3m:R_k\le m\}
                   \le C_4\,2^m e^{-c_3 C_3m}.
\]
Here there are \(O(2^m)\) reduced projections under consideration.
Choose \(C_3\) so that this is \(o(p^m)\). For some fixed
time at most \(C_3m\) and some choice of the two end factors
the required word thus occurs with probability at least a
constant times \(p^m/m\). Prepend and append bounded positive
words to remove those factors. This costs a fixed probability,
as the end factors are powers of the order-two element.
This proves the assertion. The same probability holds in
transfer order, by reversing independent letters. The matrix
of every such core is \(\pm X^m\).

\emph{A uniformly transverse crossing.}
Use \(P=XY\) as in the proof of Theorem~\ref{th:excess},
represented up to sign by a fixed positive word. For small
positive \(z\) put
\(h(z)=r\sin(2\xi)/(2\sin z)\). It is asymptotic to
\(c_5/z\) with \(c_5>0\). The function
\[
          u^{\mathsf T}X^m u=\cos(mz)+h(z)\sin(mz)
\]
has a zero \(z_m\) with \(\pi/2<mz_m<\pi\) and
\(\pi-mz_m\asymp1/m\), by the cotangent equation.
At this zero its derivative is
\[
          -m/\sin(mz_m)+h'(z_m)\sin(mz_m),
\]
negative and of order \(m^2\) in magnitude. Moreover
\(s^{\mathsf T}X^m u\to-\tan\xi(0)\ne0\) by the formulas
in Section~\ref{sec:excess}. Thus the crossing is simple
with angular slope of magnitude comparable to \(m^2\).

Use \(\zeta=\pi/z-m\) once more. At \(z_m\) this variable
is bounded, and \(dz/d\zeta\) has magnitude comparable to
\(m^{-2}\). On a disk of fixed radius centered at this
value of \(\zeta\), both \(X^m\) and its inverse have uniformly
bounded norm, by \eqref{eq:run}. The angular crossing slope
in \(\zeta\) is uniformly bounded away from zero. We may
therefore take an initial buffer length \(n_0\) large and
\emph{fixed independently of \(m\)}. Indeed choose the
block estimates \eqref{eq:block} at \(z=0\) for the original
walk, where its generators are unipotents with distinct
fixed lines and the buffer is hyperbolic. The disks in
\(\zeta\) map into this fixed neighborhood for all large
\(m\). The powers of the buffer have uniform spectral gap
and log spectral radius per letter tending to the value
at zero. Their directions converge with one derivative
uniformly on the chosen disks. Use the attracting and
repelling lines at \(z_m\) as initial boundary conditions.
All estimates of Proposition~\ref{prop:local} then hold
with uniform constants. As before, the positions inside
the core need not be controlled, since they are already
allowed locations of the maximum. All transfers to sites
outside it use either the entire core or none of it.
The phase \(N\pi/(m+\zeta)\) has derivative \(O(N)\), and
at closure we take \(n\) comparable to \(N\). We only
need the resulting zero location
\[
                         z=\frac{\pi}{m+O(1)} .
\]

\emph{Upper bound for the nearest distance.}
Take \(m=\lfloor(\log N-5\log\log N)/b_0\rfloor\).
Use the final arm length \(n\) prescribed in the proof of
Proposition~\ref{prop:local}, with \(|C|=h_m\).
First test centers only up to the first prescribed length
\(n'\ge C_7\log N\), with \(C_7\) fixed and large.
In the interval \(n\le i\le N-h_m-n\) we can choose at
least \(c_7 N/\log N\) centers whose tested interiors are
disjoint, by spacing them more than \(2n'+h_m\) apart.
Each test succeeds independently with probability at least
\(c_8 p^m/m\), using the fixed buffer probability and the
summable extension failure bounds. The probability that
all fail is at most \(\exp(-c_9(\log N)^3)\), summable
in \(N\). For any of these centers, the probability of a
first extension failure after success through \(n'\) is at
most \(C_8 e^{-c_{10}\tau n'}\), by summing the conditional
block bounds. The connecting estimate fails after a successful
interior with exponentially small probability in \(N\).
Taking \(C_7\) large, these bounds remain summable after
a union bound over the centers. Thus almost surely for all
large \(N\) there is a unit-circle zero at distance
\(2\pi/(m+O(1))\) from \(-1\). Combining this with
\eqref{eq:lowerdistance} completes the proof of
Theorem~\ref{th:nearest}.

\subsection{The extreme point process}

The same function \(\mathcal P\) describes the fluctuations
of the first zero. Put \(M=\lfloor(\log N)/b_0\rfloor\).
For every zero \(t\) near \(-1\), use the coordinate
\[
                  x_N(t)=2\pi/|t+1|-M .
\]
Take any convention in the exceptional cases where
\(\Delta_N\) vanishes identically or at \(-1\), almost
surely absent eventually by the preceding proof.

\begin{theorem}\label{th:poisson}
Along any subsequence with \(N p^M\to A\), the points
\(x_N(t)\) from the lower half of the unit circle converge
in distribution to a Poisson process on \(\R\) of intensity
\[
          A\rho(1-p)^2\sum_{k\in\Z}p^k\,\operatorname{Law}(k+S).
\]
For every fixed \(x\), with probability tending to one
all roots with \(x_N(t)>x\) are simple and on the circle.
Those on the upper half are the reflected copies. In particular
\[
  \Pr\{2\pi/d_N-M\le x\}
      \ \longrightarrow\
             \exp\!\left(-\tfrac12 A p^x\mathcal P(x)\right).
\]
\end{theorem}

\begin{proof}
\emph{Rare runs in the permanent word.}
Fix a large integer \(J\) and mark runs \(X^{M+k}\) with
\(k\ge-J\). First work in a deterministic prefix of length
\(\lfloor\rho N\rfloor\) of the permanent independent word.
For bounded \(k\) the counts of maximal marked runs converge
jointly to independent Poisson variables of means
\(A\rho(1-p)^2p^k\). The same holds after subdividing
each type by a fixed number of neighboring letters, with
the means multiplied by the respective conditional
probabilities. Indeed consider any joint factorial moment
of fixed order \(h\). Disjoint pattern windows give the
product of the limiting means by independence. At most
\(O_h(N^{h-1}M)\) tuples have overlapping windows. In a
compatible tuple distinct maximal runs use disjoint sets
of \(X\) positions, so its probability is at most
\(p^{h(M-J)}\). Thus overlapping windows contribute \(o(1)\),
which proves the claims by factorial moments. End runs have
vanishing probability. A similar pair bound, replacing \(M\)
by \(N^{1/3}\) in the count of close pairs, gives separation
of marked runs by more than \(N^{1/3}\) letters with
probability tending to one. Runs \(X^{M+k}\) with \(k>B\)
occur with probability \(O(p^B)\), and runs of \(Y\) of
length at least \(M-J\) with probability \(o(1)\).

Attach to each marked run the two continued fractions from
its neighboring runs. They give independent limiting marks
with the law of \(V\) on each side. Indeed first retain a
fixed number of adjacent runs with a fixed upper cutoff on
their lengths. These are finite-letter types as above.
The cutoff may then be removed by the geometric tails and
the bounded expected number of marks. Increasing the number
of digits gives the claimed law by uniform contraction
of the continued fractions.

\emph{Changing to the cyclic word.}
For any fixed small \(\varepsilon>0\), with probability
tending to one both \(R_N\) and \(\min_{j\ge N}R_j\)
lie in \(\rho N\pm\varepsilon N\).
The first \(\lfloor(\rho-2\varepsilon)N\rfloor\) signs
thus agree with the permanent word. A marked run in the
remaining band up to \((\rho+\varepsilon)N\) has probability
\(O_J(\varepsilon)+o(1)\) for either word. For the actual
word use the positive conditional probability of keeping
all present signs, then sum over possible starting positions
in the deterministic band enlarged by \(O(M)\).
This argument covers fixed neighboring letters as well.

Cyclic reduction discards only \(O(\log N)\) inverse pairs
with high probability. Reversal of the positive generator
word preserves its law and reverses the sign list, since
the reversal anti-automorphism fixes \(a\) and sends \(y\)
to \(aya\) in the quotient. Hence the two end regions of
length \(C\log N\) have longest runs below \((M-J)/3\)
with probability tending to one, by the permanent word
comparison and \(O((\log N)p^{(M-J)/3})=o(1)\). Take \(C\)
large enough to cover the deletions and an additional
\(2M\) signs on either side. No new marked run can be made
at the join, including the possible one fusion. A marked
run within \(N^{1/3}\) letters of the first end has vanishing
probability. At the final end use the band estimate and
let \(\varepsilon\) decrease to zero. This transfers the
marked limits and separation to the cyclic sign list.

\emph{From marks to roots.}
Choose \(J\) with \(J>C_0+3+|x|\).
The unmarked runs satisfy the disk criterion on
\(|z|\le\pi/(M-J+C_0)\). First restrict to a bounded number
of marked runs with \(k\le B\), at arbitrarily small
probability cost by the preceding bounds. In their absence
there are no zeros in the disk by \eqref{eq:tracerun} and
the linear number of runs. Otherwise the cyclic product
is, up to conjugacy and sign,
\[
              H_{m_1}G_1\cdots H_{m_h}G_h,
        \qquad m_i=M+k_i ,
\]
where each gap \(G_i\) contains \(l_i\ge c N^{1/3}/M\)
short runs and \(\sum l_i\ge c'N\) with probability tending
to one. For a gap \(G\), write \(u=G_{21}/G_{11}\),
\(v=G_{12}/G_{11}\). The projective contraction at input
zero and boundedness of its image in \(\mathcal D\) give
\[
 \frac{G}{G_{11}}
  =\binom1u(1,v)+\frac{\det G}{G_{11}^2}E_{22},
              \qquad |G_{11}|^{-2}\le C\theta^{l}.
\]
Here \(E_{22}\) has only its lower right entry nonzero,
equal to one. Both \(u,v\) are bounded, using transposition
for \(v\).

Divide the trace equation by the product of the \(G_{i,11}\).
Its left side minus its right side, up to a sign, becomes
\[
              \prod_{i=1}^h (1,v_{i-1})H_{m_i}
                                      \binom1{u_i}+o(1)
\]
with cyclic indices, uniformly on the stated disk.
Indeed the marked factors have norms \(O_B(M)\), each
rank-one error is exponentially small in \(N^{1/3}/M\),
and the divided cosine is \(O(\exp(CN/M-c''N))\).

In the slightly smaller region
\(|z|\le\pi/(M+x+o(1))\), every factor has modulus at
least one outside fixed multiples of \(M^{-2}\) around
\(\pm\pi/M\). This follows from \eqref{eq:run}, since
\(|\sin w|\ge c\operatorname{dist}(w,\{0,\pi,-\pi\})\)
for \(|w|\le3\pi/2\) and the two ratios are bounded.
Near \(+\pi/M\) use \(\zeta=\pi/z-M\). Uniformly on
bounded sets with \(\Real\zeta\ge x-1\) each scalar factor
is
\[
                \zeta-k_i-v_{i-1}(0)-u_i(0)+o_{\Pr}(1).
\]
Here \(o_{\Pr}(1)\) tends to zero in probability.
Indeed keep finitely many neighboring runs of bounded
length on each side, use continuity at zero there and
bound the effect of the rest by the uniform contraction.
Then remove these cutoffs as in the marking argument.
The two values at zero are precisely the neighboring
continued fractions. Evenness gives the negative
neighborhood.

The limiting marks are atomless and independent. With
arbitrarily high probability the finitely many marked
values are separated from each other and from \(x\) by
a small fixed tolerance. Rouché's theorem on disjoint
disks about the real marked values gives one simple root
per mark above threshold and no others there, using the
uniform product estimate on the complement of the disks.
The roots are real in \(z\) by conjugation symmetry.
In these neighborhoods \(x_N(t)=\Real\zeta+o(1)\) on
the positive side, and similarly on the negative side.
Let the tolerance decrease to zero and remove the bounds
on the number and sizes of the marked runs. This proves
the convergence above every fixed threshold and the
absence of extra roots there. The last formula is the
probability of no point above \(x\), by \eqref{eq:profile}.
\end{proof}

\section{Walks with finite first moment}\label{sec:moment}

Let \(|g|\) be the shortest word length in the signed standard
generators. The degree, limit, arc and critical-tail theorems
require only integrability of this length.

\begin{corollary}\label{cor:integrable}
Theorems~\ref{th:main}, \ref{th:arc}, \ref{th:tails} and
\ref{th:micro} hold if finite support is replaced by
\(\E|X_1|<\infty\) and the support still generates the braid
group, apart from the exponential failure bound in
Theorem~\ref{th:arc}. The sufficiency and almost sure results
of Theorem~\ref{th:spatial} hold under this first moment
assumption. Its necessity result holds if \(\E|X_1|^2<\infty\).
\end{corollary}

\begin{proof}
Choose a finite subset of the support generating the group by
expressing the standard generators in terms of support elements
and their inverses. The proof of Lemma~\ref{lem:escape} uses
this subset and its minimum positive probability. The algebraic
estimate \cite[Theorem 1.3]{BB} allows infinitely supported
laws. In Theorem~\ref{th:det} intersect each exceptional event
with
\[
              \sum_{i=1}^k|X_i|\le Lk,\qquad L>\E|X_1|.
\]
There are only finitely many possible prefix braids satisfying
this bound. All coefficient and exponent estimates hold for
these rows with constants depending on \(L\). Apply the
algebraic bound without conditioning on the length event.
The same exponential estimate holds for the intersection.
With \(k=\lceil C_0\log N\rceil\) the length bound holds
eventually almost surely by the strong law. Thus
Corollary~\ref{cor:det} still holds, including at the valuations.

For the full product replace a deterministic coefficient bound
\(e^{CN}\) by \(\exp(C\sum_{i\le N}|X_i|)\), which suffices
both in expectation and pathwise for Jensen's formula.
The logarithms of the step norms and inverse norms on every
compact subset of \(\Cstar\) are bounded by \(C|X_i|\). This
also gives the integrability in the subadditive and positivity
theorems. For positive braids choose positive representatives,
which have length \(e(X_i)=|X_i|\). The fixed block vanishing
at zero still has positive probability, and the positive part
of the log norm near zero has an integrable majorant.

In Lemma~\ref{lem:deriv} we have \(\|C_g\|\le C(1+|g|)\).
Truncate the centered step matrix at a fixed norm and subtract
its new mean. The bounded part gives \(O(\sqrt m)\) in
\(L^2\) for each fixed truncation, and the remaining terms
after division by \(m\) have \(L^1\)-norm at most twice the
expected norm above the cutoff. This tends to zero. In the arc
argument the single-letter bounds give an integrable majorant
\(C\sum_{i\le m}|X_i|\) for each fixed block after division by
\(s\), justifying the limits and shrinking rectangles by
dominated convergence. A final block of bounded step count costs
\(o(N)\) almost surely by the strong law for word lengths. The
same bounds give the microscopic conclusions.

The joint spectral estimate only uses continuity of the averaged
unitaries and a finite generating subset of positive-mass steps.
For the necessity argument in Theorem~\ref{th:spatial}, the first
and second derivatives of a unitary step product of length \(l\)
are \(O(l)\) and \(O(l^2)\) on the compact interval by the
product rule. A finite second moment thus justifies twice
continuous differentiability of the averaged tensor product.
In the three-strand proof
\(R_N\le C\sum_{i\le N}|X_i|\), so \(m\le C_0N\) eventually
almost surely for a deterministic \(C_0\). Impose this bound
in the word count for \eqref{eq:changes} and in the normal
family argument. These are all the changes required.
\end{proof}

\subsection{Signed walks on the left arc}

For a word \(g\in\mathcal B_3\) write \(d_0(g)\) for the
number of syllables \(y^{-1}\) minus the number of syllables
\(y\) in its reduced modular projection. In multiplying two
words, cancellation of inverse pairs does not change the sum,
and at most one fusion of equal syllables changes it by three.
Thus \(|d_0(gh)-d_0(g)-d_0(h)|\le3\). By subadditivity of
\(d_0+3\) there is a deterministic almost sure limit
\(d_*=\lim_N d_0(W_N)/N\) under the first moment assumption.

\begin{corollary}\label{cor:signedleft}
Suppose the steps generate \(\mathcal B_3\) as a group,
their projections generate \(\PSL_2(\Z)\) as a semigroup,
and \(\E|X_1|<\infty\). Almost surely
\[
  \nu(A_L)\ge\liminf_N\nu_N(A_L)>
               \frac{|d_*|}{3\kappa}.
\]
Every nondegenerate subarc of \(A_L\) contains at least a
positive multiple of \(N\) distinct simple Alexander zeros for
all large \(N\). In particular the conclusion holds for the
symmetric walk on the four signed generators, for which \(d_*=0\).
\end{corollary}

\begin{proof}
Use the reversed order of letters inside each step, equivalently
the transpose conjugated by coordinate interchange. The resulting
step matrices are independent, and their transfer product
has the same trace and polar angle as the original product.
Reversal is a bijective anti-automorphism preserving the
center, so the new projected semigroup is still the whole
modular group. Thus the words \(P\) and \(C\) used in
Section~\ref{sec:excess} for either sign can be realized
up to sign by finite products of steps. The eigenline and
irreducibility conditions of Proposition~\ref{prop:local}
are unchanged. The phase uses \(\ell=e_N\) and \(\beta=0\),
which satisfy the uniform bounds eventually by the strong
law. The displacement calculation gives
\(\pi d_0(W_N)/6+O(1)\), since deleting end syllables costs
a bounded error. Count against the sign of \(d_*\), taking
either sign when it vanishes. Doubling the half-arc count
as before gives the strict inequality after division by
\(r_N\sim\kappa N\). For the symmetric law inversion negates
\(d_0\) and preserves the law of \(W_N\), so \(d_*=0\).

We justify the use of the local proposition for unbounded
steps. On an initial fixed disk, both the matrix and its
inverse have log norm bounded by \(K_1 |g|\) on a step \(g\).
In the proof of the proposition choose
\(K\ge1+K_1(\E|X_1|+1)\), enlarged to bound \(\gamma\),
before choosing \(\eta,\tau\). For a block of \(m\) steps
write \(L_i=|X_i|\) in this paragraph. Impose
\begin{equation}\label{eq:budget}
 \sum_{i=1}^m L_i\le m(\E L_1+1),\qquad
 \sum_{i=1}^m L_i{\bf1}_{L_i>H}\le \zeta m
\end{equation}
for a sufficiently small fixed \(\zeta>0\) and then a
sufficiently large \(H\). The first estimate supplies the
crude bound \(e^{Km}\) even on a partial block. With the
second estimate imposed, the probability of failure of
\eqref{eq:block} \emph{and} satisfaction of
\eqref{eq:budget} is exponentially small, uniformly for
each prescribed point and vectors.

Here are the details. The fixed block lengths for the expected
upper and lower bounds in the proof of \eqref{eq:block}
still exist. For the stationary law argument replace \(Km\)
in the bound on the loss by \(K_1\sum_{i\le m}L_i\) and take
expectations. Continuity of all fixed-block expectations
follows by domination by this integrable sum. Let \(B_0\)
bound the chosen block lengths. Set a fixed-block log
increment to zero whenever the block contains \(L_i>H\).
The discarded absolute increment is at most
\(K_1 B_0\sum L_i{\bf1}_{L_i>H}\) over that block.
Choose \(\zeta\) so that \(K_1(B_0+1)\zeta<\eta/10\),
then \(H\) so that \(\E[L_1{\bf1}_{L_1>H}]<\zeta/2\).
This controls both the change of conditional means per
letter and the total discarded increments on
\eqref{eq:budget}. A final partial block costs at most
\(K_1 B_0H+K_1\zeta m\). The retained increments are bounded,
so the same exponential deviation estimates apply without
conditioning on \eqref{eq:budget}.

Finally, conditional on the fixed initial word, the two
infinite sequences outside it are independent copies of the
step law. With probability tending to one as \(n_0\) grows,
every subsequent geometric extension block on both sides
satisfies \eqref{eq:budget}. Indeed the block length is at
least \(\tau n\) and its endpoints, measured from the outer
edge of the initial word, are at most \(2n\). Subtract
prefix sums and use the strong law, whose maximum centered
prefix discrepancy through \(2n\) is \(o(n)\). This proves
the positive probability of a successful infinite extension.
For the final connecting words the same prefix estimate on
the original sample holds almost surely, uniformly over the
sites, since the connecting word has length comparable to
\(N\) and consists of two subintervals. We need sum only
the exponential failure bounds intersected with
\eqref{eq:budget}. This proves the asserted extension.
\end{proof}

\subsection{The two-strand exception}

For \(n=2\) the determinant is \(1-(-t)^{e_N}\). If
\(\delta\ne0\), the span is eventually \(|e_N|-1\), and the
zeros converge in distribution to uniform arclength probability
on the unit circle, since the equally spaced determinant roots
lose just the single root \(-1\). The same conclusion holds
along any subsequence with \(|e_N|\to\infty\).

For \(\delta=0\) and finite first moment, almost surely \(e_N=0\)
infinitely often, giving identically zero Alexander polynomials.
Indeed the strong law gives
\(\max_{j\le N}|e_j|/N\to0\) almost surely and in mean.
For the latter, this ratio is bounded by the sample mean of
\(|e(X_i)|\), whose uniform integrability follows by truncation.
The expected number of distinct sites through time \(N\) is thus
\(o(N)\), since the sites are integers. If the probability of
never returning to the origin were \(p>0\), then each time
\(0\le j\le N\) would be the last visit ever to its current
site with probability \(p\). The expected number of distinct
sites would be at least \((N+1)p\). Recurrence and the strong
Markov property give the assertion. On one strand the closure
is always the unknot and there are no zeros to count.

\section{The Lyapunov equality curves at the cubic roots}\label{sec:cubic}

We return to the two positive generators on three strands with equal
probabilities. Two different mechanisms meet at a primitive cube root. In the
undisplaced product the matrices coalesce to a rotation. Perturbing the
parameter moves their invariant lines, and the normalization of the
determinant competes with the resulting growth. We compute these two effects
at the same scale.

The remaining sections concern this walk only. We use \(\delta\) locally for
a slope in the parameter plane, since the exponent drift is now fixed at one.
Put \(s=\log|t|\), let \(\lambda_*\) denote the top Lyapunov exponent per
original step of the determinant-one normalization, and set
\(h=\lambda_*-|s|/2\). Off the closed right arc the equality set of
\cite[Section 1.17]{DT} \(F\) is \(h=0\). We write \(U_+=\{h>0\}\) and have
\[
  \nu=(2\pi)^{-1}\Delta\chi,\qquad \chi=\max(0,s)+h^+ .
\]
Indeed the span rate is one in this case. The left open arc on the unit circle lies in \(U_+\).

Use
\[
 t=-e^{2i\psi},\qquad \psi(0)=\pi/6,\qquad
 r^2=-(1+t+t^{-1}),\qquad r=u+iv,\quad u>0.
\]
These are local coordinates about \(t_0=e^{-2\pi i/3}\), with \(r^2\) a
conformal coordinate, and the cut \(u=0\) corresponding to the right arc. The
other endpoint is obtained by conjugation. Put \(\delta=|v|/u\) and define
\[
 L(\delta)=\frac18\left(1-\delta^2+
 \frac{2\delta}{\sqrt3}\coth\left(\frac2{\sqrt3}\arctan\frac1\delta\right)\right),
 \qquad D(\delta)=L(\delta)-\delta/\sqrt3 .
\]

\begin{theorem}\label{th:cubic} The function \(D\) has one simple positive zero \(\delta_*\). In a neighborhood of either primitive cubic root the off-circle equality locus consists of exactly two \(C^{1+\alpha}\) arcs up to the endpoint, one inside and one outside the circle. They are of the form
\[
     v=\pm u(\delta_*+O(u^2)),\qquad u>0.
\]
Each carries the measure \(|\nabla_t h|\,d\mathcal H^1/(2\pi)\), with positive
continuous density tending to \(\sqrt3\,|D'(\delta_*)|/(4\pi)\) at the
endpoint, with error \(O(|t-t_0|)\). Here \(\mathcal H^1\) is ordinary
arclength. Every prescribed \(0<\alpha<1\) works after a suitable reduction of
the neighborhood.

On every fixed closed subsector \(0<\delta_1\le\delta\le\delta_2<\delta_*\) of
a sufficiently small neighborhood, \(\nu\) assigns zero mass to every set of
\(\sigma\)-finite \(\mathcal H^1\)-measure. In fact its support contains the
entire sector and locally \(\nu(B(t,a))=O_t(a^{1+\alpha})\), where any fixed
\(0<\alpha<1\) is allowed upon shrinking the neighborhood. \end{theorem}

In particular there is positive mass off the circle which vanishes on every
countable union of rectifiable curves. Interior of the support alone leaves
this possibility open, since a countable union of curves can be dense. Even if
an image has infinite length, every finite measure on it of the form
\(f\,d\mathcal H^1\) is carried by the countable union of the finite-length
sets \(\{f\ge1/k\}\). Thus densities with respect to arclength on arbitrary
countably many curve images cannot account for all the mass. A null-set
implication for a non-\(\sigma\)-finite reference measure would be a different
assertion.

Perturbation theory at real rotation anomalies uses a finite
block and a limiting differential operator on the real projective
line \cite[Sections 2--4]{SB}. Dorsch and Schulz-Baldes
\cite[Theorem 1]{DSB} study perturbations preserving a disk
and the resulting radial distribution. The present off-circle
calculation uses both hemispheres of the complex projective line.
We need control of the derivative in the perturbation parameters,
since the density on a level curve comes from the normal
derivative of the potential.

\subsection{A six-step expansion}

In the real form of Section~\ref{sec:excess} the two positive letters are
\[
  A_\sigma=cI-\tfrac12J+\sigma\tfrac r2 K,\quad
  c=\sqrt{3+r^2}/2,\quad
  J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
  \quad K=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Their determinants are one. For \(r\ne0\) near zero, their simultaneous
conjugacy to the normalized Burau matrices follows by the three traces as in
Section~\ref{sec:excess}. These matrices depend holomorphically on \(r\). We
work with \(v=\delta u>0\); replacing \(r\) by \(\bar r\) conjugates both
matrices and leaves the exponent unchanged.

Write \(R=(\sqrt3 I-J)/2\), \(H=R^{\mathsf T}K\). Thus \(H\) is real symmetric
with \(H^2=I\), \(JH=-HJ\), and
\[
  A_\sigma=R\left(I+\sigma\frac r2 H+\frac{r^2}{4\sqrt3}R^{\mathsf T}
      +O(|r|^4)\right).
\]
For a unit representative \(w\in\mathbb C^2\) of a projective point \(x\) put
\[
  z=w^* iJw,\quad a=w^*Hw,\quad b=w^*(-JH)w.
\]
These are real coordinates with \(z^2+a^2+b^2=1\). The matrix \(R\) fixes
\(z\) and rotates the horizontal pair by an angle of magnitude \(\pi/3\). Thus
along the six unperturbed iterates, the averages of \(a^2,b^2\) are
\((1-z^2)/2\) and that of \(ab\) is zero.

Put \(c_\delta=\delta/(2\sqrt3)\). Direct multiplication gives, uniformly for
\(\delta\) in a compact subinterval of \((0,\infty)\),
\[
 \begin{split}
 Q_\sigma=\|A_\sigma w\|^2
  &=1+\sigma u a+u^2(1/2+c_\delta z)+O(u^3),\\
 Q_\sigma z(A_\sigma x)
  &=z+\sigma u\delta b+u^2(-\delta^2 z/2+c_\delta)+O(u^3).
 \end{split}
\]
For example the two cross terms in the second line use \(HJ=-JH\). The
spherical derivative of the projective map is \(Q_\sigma^{-1}\) since the
determinant is one.

Let \(P\) be the Markov operator for six independent steps. Let \(T\) denote
the same operator weighted by the spherical derivative of the six-step map,
and let \(G(x)\) denote mean log norm growth on the vector over six steps,
divided by six. For any smooth test \(f=f(z)\), writing
\[
 A(z)=(1-z^2)(\delta^2+z^2)/4,\quad B(z)=c_\delta(1-z^2),
\]
we get
\begin{equation}\label{eq:end1}
 \begin{split}
 Pf &=f+6u^2\,\mathcal L f+O(u^4),\quad
 \mathcal L f=A f''+\left(B-\tfrac12 z(\delta^2+z^2)\right) f',\\
 Tf &=f+6u^2\,\mathcal T f+O(u^4),\quad
 \mathcal T f=(A f')'+B f'+(B'/2-z^2/2)f,\\
 G &=u^2 g(z)+O(u^4),\quad g(z)=(1+z^2)/8+c_\delta z/2 .
 \end{split}
\end{equation}
Here the unperturbed rotation acts trivially on \(f(z)\). Independence and
centering remove all mixed first variations between steps. To check the two
generators, the first variation of height is \(\sigma u(\delta b-za)\), and
the mean second variation divided by \(u^2\), before averaging over rotations,
is \(B-z(1+\delta^2)/2+za^2-\delta ab\). Weighting by \(Q_\sigma^{-1}\) adds
\(za^2-\delta ab\) to the drift and \(a^2-1/2-c_\delta z\) to the zero-order
term. For \(G\) expand \(\tfrac12\log Q_\sigma\). The remainders are
\(O(u^4)\) in every fixed smooth norm for smooth tests, by invariance in law
under \(u\mapsto -u\) at fixed \(\delta\).

\subsection{The weighted contraction}

Take
\[
 f_\delta(z)=\exp[-\arctan(z/\delta)/\sqrt3].
\]
Since \(f_\delta'/f_\delta=-B/(2A)\), the derivative terms simplify to
\[
   \mathcal T f_\delta
       =-\left(\frac{z^2}2+\frac{\delta^2(1-z^2)}
                   {12(\delta^2+z^2)}\right)f_\delta .
\]
The coefficient has a positive minimum on compact positive \(\delta\)-ranges,
uniformly in \(z\in[-1,1]\). The identity extends to \(z=\pm1\) by continuity.
Write \(T_p\) for the operator weighted by the \(p\)-th power of the spherical
derivative, so \(T_1=T\). For \(p=2\) this is the adjoint of the Markov
operator of the inverse products for spherical area, by the change of
variables formula. The inverse letters are \(cI+J/2-\sigma rK/2\). Their
expansion on height tests replaces \(B\) by \(-B\) in \(\mathcal L\). Also the
order-two coefficient of \(T_2\) on height tests depends only on height, by
the same six-rotation averaging as in \eqref{eq:end1}. Thus that coefficient
is six times the formal adjoint of the modified generator for \(dz\), since
spherical area projects to normalized Lebesgue measure in height. Its
zero-flux stationary density is proportional to
\[
        f_2(z)=\frac{\exp[-2\arctan(z/\delta)/\sqrt3]}{\delta^2+z^2}.
\]
Consequently \(T_2 f_2=(1+O(u^4))f_2\) uniformly. Put \(f_1=f_\delta\), and
for \(1\le p<2\) write \(f_p=f_1^{2-p}f_2^{p-1}\). Hölder's inequality gives
\begin{equation}\label{eq:end2}
   T_p f_p\le(T_1 f_1)^{2-p}(T_2 f_2)^{p-1}
      \le (1-c_0u^2) f_p .
\end{equation}
Here \(p<2\) is fixed, \(c_0>0\) depends on \(p\) and the compact range, and
\(u\) is sufficiently small. This is where the proof uses \(\delta>0\).

\subsection{Linear response and a corrector}

We include a short justification of the regularity required here. The metric
with length element \(f_\delta\,d\ell_{\rm sph}\) is uniformly equivalent to
the spherical one. By \eqref{eq:end2} with \(p=1\), the expected length of the
image of every smooth path under a six-step product is at most \(1-c_0u^2\)
times the original length. Consequently \(P\) contracts Lipschitz seminorms in
this metric by the same factor. It has a unique stationary probability
\(\pi\), also stationary for the one-step law, since the one-step operator
commutes with \(P\). The exponent is \(\pi(G)\). For instance average the
initial unit vector over the complex sphere, where its expected log growth
along any fixed product is within a constant of the log norm by projection on
a top singular direction. Add the increments and use contraction.

For a smooth parameter-dependent test \(F\) and either parameter \(y=u,\delta\), one has
\begin{equation}\label{eq:end3}
 \partial_y \pi(F)=\pi(\partial_y F)
       +\sum_{j\ge0}\pi\big((\partial_y P)P^j F\big).
\end{equation}
Indeed the resolvent series \(\sum_{j\ge0}P^j(F-\pi(F))\) converges in \(C^1\)
by contraction. Integrating its equation against the stationary measure at the
perturbed parameter gives \eqref{eq:end3} by difference quotients. Continuity
of the stationary laws follows from uniqueness and compactness. In particular
the response terms in \eqref{eq:end3} are bounded in sum by \(C
u^{-2}\operatorname{Lip}(F)\) for \(y=u\), and \(C
u^{-1}\operatorname{Lip}(F)\) for \(y=\delta\), since each map has respective
parameter derivatives \(O(1)\) and \(O(u)\).

The invariant density of the limiting height diffusion is
\[
 \varrho_\delta(z)=\frac{1}{Z_\delta}
       \frac{\phi_\delta(z)}{\delta^2+z^2},\qquad
 \phi_\delta(z)=\exp\left(\frac2{\sqrt3}\arctan(z/\delta)\right).
\]
Indeed \((A\varrho_\delta)'=(B-z(\delta^2+z^2)/2)\varrho_\delta\) with zero
boundary flux, and \(Z_\delta\) normalizes the integral over \([-1,1]\). Since
\[
    8g(z)\frac{\phi_\delta(z)}{\delta^2+z^2}
       =(1-\delta^2)\frac{\phi_\delta(z)}{\delta^2+z^2}
         +(z\phi_\delta(z))',
\]
we have \(\int g\varrho_\delta=L(\delta)\).

Choose a solution \(W\) of \(\mathcal L W=g-L(\delta)\) by integrating
\[
 W'(z)=\frac{\int_{-1}^z (g(x)-L(\delta))\varrho_\delta(x)\,dx}
                     {A(z)\varrho_\delta(z)} .
\]
The numerator vanishes at both endpoints, so \(W\) extends smoothly there and
depends smoothly on \(\delta\) on compact positive ranges. Using
\eqref{eq:end1}, the corrected test satisfies
\[
       G-\tfrac16(P-I)W=u^2 L(\delta)+u^4 E(u,\delta,x)
\]
with \(E\) smooth and bounded together with each fixed number of derivatives.
We next prove the following uniform form of the expansion. Fix any
\(0<\alpha<1\) and a compact positive interval of slopes. On \(u=u_0 y,\
1/2\le y\le 2\), for all sufficiently small \(u_0\) we have
\begin{equation}\label{eq:end4}
 \left\|\lambda_*(u_0 y,\delta)-u_0^2 y^2 L(\delta)\right\|_{C^{1,\alpha}(y,\delta)}
                   \le C u_0^4 .
\end{equation}

\subsection{Uniform response on rescaled annuli}

Take \(j_0=\lceil K_0/u_0^2\rceil\) six-letter products as a block and let
\(Q=P^{j_0}\). For a sufficiently large fixed \(K_0\), iterating
\eqref{eq:end2} gives
\[
      \sup_x\E\|Dg(x)\|^p\le 1/8,\qquad p=1,1+\alpha ,
\]
for the resulting random projective map \(g\), uniformly in the parameters.
Every fixed moment of any fixed number of derivatives of \(g\) in the state
and in the rescaled parameters is bounded uniformly. Indeed, write \(r=u_0 Z\)
on a bounded complex disk. At each step the two first variations about the
unitary matrix \(R\) cancel in expectation. For every \(m\ge2\), the
conditional \(m\)-th moment of the length of a column is at most \(1+C_m
u_0^2\) times the \(m\)-th power of the initial length. Iterate through the
block and use Cauchy's formula on a slightly larger disk to get the bounds for
the matrix and its derivatives. The inverse has the same norm by the
determinant condition, so all projective derivatives are bounded by
polynomials in these quantities.

We give the details of the uniform response estimate, as a pointwise
differentiability statement would leave the endpoint tangent uncontrolled.
Regard the sphere as embedded in Euclidean space. Extend differentials to
ambient vectors by tangent projection. For points at geodesic distance \(d\)
the distance ratio of their images under \(g\) is at most
\(\|Dg(x)\|+C_g d\) by integration along the geodesic, where \(C_g\) has
bounded moments of every fixed order. Thus the coefficient of \([Df]_\alpha\)
in the two-point estimate for \(D Q f\) is at most
\[
  \E\left[\|Dg(x)\|(\|Dg(x)\|+C_g d)^\alpha\right]\le 1/8+C d^\alpha.
\]
Changes of the differential and tangent projections cost at most
\(Cd\|Df\|_\infty\) in expectation. For pairs a fixed distance apart only the
supremum norm is needed. This gives
\[
 [D Q f]_\alpha\le\tfrac12 [Df]_\alpha+C\|Df\|_\infty .
\]
Together with contraction on Lipschitz functions, it implies
\[
 \|Q^j f\|_{C^{1,\alpha}/\R}\le C q^j\|f\|_{C^{1,\alpha}/\R},
                    \qquad 0<q<1 ,
\]
where we quotient out constants. The same estimate holds in \(C^1/\R\).

For two rescaled parameter vectors \(a,b\), the chain rule and the moment bounds give
\[
 \|(Q_a-Q_b)f\|_{C^1}
       \le C|a-b|^\alpha\|f\|_{C^{1,\alpha}/\R}.
\]
Telescoping \(Q_a^j-Q_b^j\) gives the same estimate modulo constants with the
extra factor \(j q^{j-1}\). For a smooth test of bounded derivatives, the
summands inside the stationary integral in \eqref{eq:end3}, with \(Q\)
replacing \(P\), have \(C^\alpha\) norm \(O(q^j)\) in the state and parameter
Hölder constants \(O((j+1)q^{j-1})\), by the same chain rule. The stationary
laws vary Lipschitz continuously on Lipschitz tests by the resolvent identity
for \(Q\). They therefore vary with exponent \(\alpha\) on \(C^\alpha\) tests,
for example by approximating such a test at scale \(|a-b|\) by smooth
functions. This proves the uniform \(C^{1,\alpha}\) bound for the stationary
average of \(E(u_0y,\delta,\cdot)\). Since \(P\) and \(Q\) have the same
stationary law, integrating the corrected test proves \eqref{eq:end4}.

\subsection{The two branches and their density}

We have \(\log(t/t_0)=-ir^2/\sqrt3+O(r^4)\), with pure imaginary coefficients
as a function of \(r^2\). Thus \(s=(2uv/\sqrt3)(1+O(|r|^2))\), also for
\(v/u\) very large or very small. On a compact positive \(\delta\)-range,
\eqref{eq:end4} holds for \(h\) with \(D\) in place of \(L\).

There are no missing branches in the remaining directions. For
\(0\le\delta\ll1\) the last line of \eqref{eq:end1} gives \(G\ge u^2/16\) for
small \(u\), uniformly in the initial line, hence \(h>0\). For \(\delta\)
large use Jensen's inequality for one step. Its mean squared norm for a unit
vector is
\[
  \tfrac14\big(|3+r^2|+1+|r|^2\big)+(\Im c) z .
\]
The first term is \(1+O(u^2)\) uniformly near the origin, by evenness in \(u\)
and its value at \(u=0\). The second is bounded by
\(|uv|(1+O(|r|^2))/(2\sqrt3)\). The resulting upper bound for \(\lambda_*\) is
\(C u^2+|uv|(1+O(|r|^2))/(4\sqrt3)\), smaller than \(|s|/2\) for \(\delta\)
sufficiently large.

The ratio \(L(\delta)/\delta\) is strictly decreasing from infinity to zero. Its derivative is
\[
 -\tfrac18(1+\delta^{-2})+
 \frac{1}{6(1+\delta^2)\sinh^2((2/\sqrt3)\arctan(1/\delta))}<0,
\]
by \(\arctan(1/\delta)>\delta/(1+\delta^2)\) and \(\sinh x>x\). The limits
follow by expansion or from the diffusion average. Thus \(D\) has the single
simple zero claimed. By \eqref{eq:end4}, \(h=0\) on one graph
\(\delta=\delta(u)=\delta_*+O(u^2)\) near this direction, with
\(\delta'(u)=O(u)\), and on its reflected graph. More precisely
\(\|\delta(u_0y)-\delta_*\|_{C^{1,\alpha}(y)}=O(u_0^2)\) by the implicit
equation, since the derivative of \(D\) is bounded away from zero near its
simple root. In the conformal coordinate \(w=r^2\), parameterize by
\(s_0=u^2\). The derivative of \(w=s_0(1\pm i\delta(\sqrt{s_0}))^2\) differs
from its limiting value by \(O(s_0)\). On a dyadic interval \(s_0\asymp
u_0^2\) the Hölder seminorm of that derivative is \(O(u_0^{2-2\alpha})\) by
the rescaled estimate. Adjacent dyadic intervals obey the same bound on their
union, and for noncomparable points the \(O(s_0)\) bound suffices. This proves
the asserted regularity through the endpoint.

Near any interior point of these branches \(h\) is \(C^1\), subharmonic, and
has nonzero gradient. The restriction of \(\Delta h^+\) to the branch is
precisely \(|\nabla h|\mathcal H^1\). To see this, smooth the positive part by
smooth convex functions vanishing on the negative half-line with derivative
one above \(\varepsilon\). The chain rule follows by first mollifying \(h\) in
\(C^1\) with weak convergence of its Laplacians. The term with the first
derivative tends to \({\bf1}_{h>0}\Delta h\) by dominated convergence. The
term with the second derivative tends by coarea in \(C^1\) level charts to
\(|\nabla h|\mathcal H^1\) on the zero level.

In the \((u,v)\)-plane at a point of these graphs,
\[
            |\nabla_r h|=u\sqrt{1+\delta_*^2}|D'(\delta_*)|+O(u^3).
\]
Since \(|dt/dr|=2u\sqrt{1+\delta_*^2}/\sqrt3+O(u^3)\), the limiting density is
the one asserted. The right-arc endpoints themselves have no atom since the
potential is continuous.

\subsection{Off-circle mass and arclength}

On any fixed compact positive range below \(\delta_*\), equation
\eqref{eq:end4} puts us on the positive side for small \(u\). A
\(C^{1+\alpha}\) subharmonic function has local Laplacian mass
\(O(a^{1+\alpha})\) on radius-\(a\) disks. Test against a smooth cutoff at
scale \(a\) after subtracting the affine Taylor polynomial. Thus each compact
subset of the sector charges no sets of finite \(\mathcal H^1\) measure.
Exhaustion by such compact sets suffices even if the Hölder exponent varies
with the point.

For positivity of the mass on every open subset of the sector we use
Theorem~\ref{th:support}, in particular Deroin and Dujardin's support theorem.
Here the projective representation is indiscrete. In fact put \(P=XY\), where
\(X=A_+\), \(Y=A_-^{-1}\), and \(Q=XPX^{-1}\). Both tend to \(I\). In the
basis diagonalizing \(P\), one can arrange a uniformly bounded change of
coordinates, since \((P-I)/r\) tends to a real symmetric matrix with
eigenvalues \(1,-1\). Both off-diagonal entries of \(Q\) are nonzero for small
nonzero \(r\), by conjugation of that limiting matrix by \(R\), a rotation
through \(-\pi/6\). Starting from \(Q\), repeatedly take commutators with
\(P\). Their distances to \(I\) decrease geometrically by \(\|[P,M]-I\|\le
C\|P-I\|\|M-I\|\) near \(I\). They are never the identity. Indeed, if
\(P=\operatorname{diag}(d,d^{-1})\), then the upper right entry of
\(PMP^{-1}M^{-1}\) is \((d^2-1)M_{11}M_{12}\), with \(M_{11}\) near one. This
proves indiscreteness and hence full support in the sector.

\section{A planar local law at algebraically small scales}\label{sec:planar}

The leading expansion \eqref{eq:end4} suffices at a fixed angular resolution.
To reach disks whose radius is an arbitrary power of the distance to a cubic
endpoint, we calculate successive terms by solving Poisson equations on the
sphere. The limiting operator degenerates along the real equator. Rotational
symmetry reduces the calculation at each order to finitely many elliptic
problems.

Fix a compact interval of slopes \(\delta\) in \((0,\infty)\) and write
\(r=u(1+i\delta)\), with \(w=r^2\). The opposite sector follows by
conjugation. Use the notation of Section~\ref{sec:cubic} and write \(d\omega\)
for normalized spherical area.

\begin{theorem}\label{th:planar}
For every \(m\ge1\) there are smooth functions \(L_j(\delta)\), with \(L_1=L\)
as in Section~\ref{sec:cubic}, such that
\begin{equation}\label{eq:extraA}
 \lambda_*(u,\delta)=\sum_{j=1}^m u^{2j}L_j(\delta)+O_m(u^{2m+2}).
\end{equation}
The constants are uniform for \(\delta\) in the fixed compact interval. For
\(0<u\le u_0\) sufficiently small, \(\lambda_*\) is locally \(C^{1,\alpha}\)
for \(\alpha=1-C_m u_0^{2m}\). The neighborhood and the constants can depend
on \(m\).

Let \(\nu^\sharp\) denote the pushforward to the chart \(w=-(1+t+t^{-1})\) of
the limiting measure restricted to a neighborhood of a single endpoint. For
every fixed \(B>1\), uniformly on compact angular subsectors of
\(0<\delta<\delta_*\), as \(R=|w_0|\to0,\ R^B\le a=o(R)\),
\begin{equation}\label{eq:extraB}
 \nu^\sharp(B(w_0,a))\sim
 \frac{a^2}{R}\,
 \frac{L(\delta)}{3(1+\delta^2)}
 \operatorname{csch}^2\!\left(\frac2{\sqrt3}\arctan(1/\delta)\right),
 \qquad \delta=\frac{|\Im\sqrt{w_0}|}{\Re\sqrt{w_0}} .
\end{equation}
\end{theorem}

This asymptotic concerns disks with algebraically small radii as their centers
approach the endpoint. At a fixed center the question of planar absolute
continuity remains open.

\subsection{The full diffusion and a finite Fourier argument}

Let \(P_-\) average the inverse six-step maps. It satisfies
\(T_2=P_-^\dagger\), the adjoint relative to \(d\omega\), by change of
variables. Multiplying the six-step product by \(-I\) leaves projective action
and norms invariant and makes its value at zero the identity. Its local matrix
logarithm is a smooth traceless matrix. At any fixed finite order, the
expansions of \(P,P_-,T_2\) in \(u\) are differential operators on smooth
tests, with remainders bounded in any prescribed smooth norm by bounds on
finitely many test derivatives. Odd coefficients vanish by symmetry exchanging
the two signs.

For a traceless matrix \(A\), let \(V_A\) act on functions by differentiation
along \([v]\mapsto[e^{tA}v]\) with real \(t\). Set \(\zeta=1+i\delta,\
H_1=\operatorname{diag}(1,-1),\ H_2=K\). In the notation of
Section~\ref{sec:cubic} the one-step matrix is
\[
 A_\sigma=R_0\exp\!\left(\sigma r H/2+r^2 J/(8\sqrt3)+O(r^3)\right),
 \qquad R_0=(\sqrt3 I-J)/2 .
\]
The six conjugates of \(H\) by powers of \(R_0\) are equally spaced in the
plane spanned by \(H_1,H_2\). Their signed first variation has covariance
\(3I/4\) in that plane before multiplication by \(\zeta\). Mixed quadratic
terms have mean zero. Inversion reverses the sign of the logarithm. Thus
\(P_\pm=I+6u^2\mathscr L_\pm+O(u^4)\), where \(P_+=P\) and
\begin{equation}\label{eq:extraC}
 \mathscr L_\pm=\frac1{16}(V_{\zeta H_1}^2+V_{\zeta H_2}^2)
                  \ \pm\ \frac1{8\sqrt3}V_{\zeta^2 J}.
\end{equation}

Let \(\Omega\) generate the rotation induced by \(\exp(\theta J/2)\), of
period \(2\pi\). The operators \eqref{eq:extraC} commute with \(\Omega\). On
functions of height \(z=\langle iJ\rangle\) their diffusion coefficient is
\(A=(1-z^2)(\delta^2+z^2)/4\) and their respective drifts are \(\pm
\delta(1-z^2)/(2\sqrt3)-z(\delta^2+z^2)/2\). The positive smooth invariant
densities with respect to \(d\omega\) are
\[
 \rho_\pm(z)=c_\pm\,
 \frac{\exp(\pm(2/\sqrt3)\arctan(z/\delta))}{\delta^2+z^2},
 \quad \int\rho_\pm\,d\omega=1 .
\]
Indeed this follows first for height tests by the zero-flux identity, then for
all tests by rotation averaging.

Each Taylor coefficient sends smooth tests with finitely many angular Fourier
modes to tests of the same kind, allowing the number of modes to increase. The
local matrix logarithm expresses the coefficient as a finite sum of products
of vector fields \(V_A\). Under rotations these fields span a
finite-dimensional representation by conjugation, hence have a finite
decomposition into weights after complexification. Applying a field of weight
\(j\) to a mode of weight \(k\) gives a mode of weight \(j+k\). Adjoints have
the same finiteness property by rotation invariance of area. The Taylor
coefficients of \(G\) also have finite angular spectra, since the norm squared
is a scalar plus a linear function of sphere coordinates, equal to one at
\(u=0\).

We solve the Poisson equation on finite angular sums by ordinary elliptic
theory. Put \(\mathscr L=\mathscr L_\pm\). The operator \(E=\mathscr
L+\Omega^2\) is elliptic on the entire sphere. At \(|z|<1\) the positive
height coefficient \(A\) supplies a transverse direction to \(\Omega\). At
either pole the two noise fields are independent. More generally they have
rank two whenever \(z\ne0\). Indeed \(V_{H_1},V_{H_2}\) are proportional to
the spherical gradients of the two horizontal coordinate functions, whose
projections span the tangent plane when \(z\ne0\). Multiplying both matrices
by \(\zeta\) applies the invertible real-linear map \(1+\delta\mathcal J\) on
that plane, where \(\mathcal J\) is its complex structure.

The map \(I-E:H^{s+2}\to H^s\) is invertible for \(s\ge0\), by ellipticity,
index zero by deformation to the spherical Laplacian, and the maximum
principle. Its inverse is compact on \(H^s\) and commutes with rotations.
Restricted to mode \(k\) this gives
\[
 \mathscr L(I-E)^{-1}=(1+k^2)(I-E)^{-1}-I ,
\]
so \(\mathscr L\) has index zero on each mode. All solutions with smooth right
side are smooth by elliptic regularity on that mode. For \(\mathscr L f=0\),
integrating \(\mathscr L|f|^2\) against \(\rho_\pm\) shows \(V_{\zeta
H_i}f=0\) for both \(i\). Rank two on the dense open set \(z\ne0\) forces
\(f\) to be constant. Hence within finite mode sums the following solvability
conditions hold.

\begin{itemize}
\item \(\mathscr L_\pm f=F\) has a solution precisely when \(\int F\rho_\pm\,d\omega=0\).
\item \(\mathscr L_\pm^\dagger f=F\) has a solution precisely when \(\int F\,d\omega=0\).

\end{itemize}

After imposing the corresponding zero-mean normalization these solutions
depend smoothly on \(\delta\). On any fixed finite set of modes, add a
rank-one operator sending the kernel isomorphically to the one-dimensional
cokernel if mode zero is present. The resulting inverses depend smoothly in
the Sobolev operator topology by local inversion. Compactness of the
\(\delta\)-interval and Sobolev embedding give all required uniform estimates.

\subsection{Recursive corrections}

To obtain \eqref{eq:extraA}, start from \(G\). Suppose corrections through
order \(2j-2\) have made every coefficient independent of the state up to that
order, and the coefficient of order \(2j\) is \(h_j(\delta,\cdot)\). Set
\[
 L_j(\delta)=\int h_j\rho_+\,d\omega,\qquad
 \mathscr L_+ W_j=h_j-L_j.
\]
Subtract \(u^{2j-2}(P-I)W_j/6\). This changes the coefficient of order \(2j\)
to \(L_j\), preserving lower orders and the integral against the actual
stationary law at \((u,\delta)\). The finite Fourier argument applies at each
fixed order, and all remainders are uniform. The first step gives \(L_1\) as
in Section~\ref{sec:cubic}. Iterating through order \(2m\) and integrating
proves \eqref{eq:extraA}. The residual divided by \(u^{2m+2}\) is smooth with
every fixed number of derivatives bounded on a compact parameter range.

For the exponent bound start with \(f_0=\rho_-\), satisfying \(T_2
f_0=f_0+O(u^4)\). Suppose \(F_u=f_0+\sum_{i=1}^{j-1}u^{2i}f_i\), with defect
\((T_2-I)F_u=u^{2j+2}K_j+O(u^{2j+4})\). By change of variables every such
defect integrates to zero against \(\omega\), so \(\int K_j\,d\omega=0\).
Solve \(6\mathscr L_-^\dagger f_j=-K_j\). Adding \(u^{2j}f_j\) makes the
defect \(O(u^{2j+4})\). The correction through \(j=m-1\) thus gives a function
\(F_u\) bounded above and below by positive constants, with \(T_2F_u\le(1+C'_m
u^{2m+2})F_u\) for small \(u\).

Let \(f=\exp(-\arctan(z/\delta)/\sqrt3)\), for which \(T_1 f\le (1-cu^2)f\).
At \(1<p<2\) use the weight \(f^{2-p}F_u^{p-1}\). Hölder on the six-step law
gives a contraction factor at most
\[
 (1-cu^2)^{2-p}(1+C'_m u^{2m+2})^{p-1}.
\]
With \(2-p=C_m u_0^{2m}\), \(C_m>C'_m/c\), this is strictly below one on
\(0<u\le u_0\). The uniform local Hölder argument in Section~\ref{sec:cubic}
now gives \(\alpha=p-1\). This last assertion is local at each fixed \(u>0\). Strict contraction persists on a neighborhood even at \(u=u_0\), and the local constants may depend on the point.

\subsection{Disk asymptotics}

On a compact interior subsector, \(\chi-s/2=\lambda_*\) and the chart is
conformal. In \eqref{eq:extraA}, \(u^{2j} L_j(\delta)\) is smooth away from
the vertex and homogeneous of degree \(j\) in \(w\). Its Laplacian is
\(O(R^{j-2})\) near \(w_0\). For \(j=1\),
\[
 \begin{aligned}
 \frac1{2\pi}\Delta_w(u^2L(\delta))&
 =\frac{2L-2\delta L'+(1+\delta^2)L''}{8\pi |w|}
 \\ & =\frac{L(\delta)}{3\pi |w|(1+\delta^2)}
   \operatorname{csch}^2\!\left(\frac2{\sqrt3}\arctan(1/\delta)\right)>0 .
\end{aligned}
\]
For the second equality differentiate \(c(\delta)=\coth((2/\sqrt3)\arctan(1/\delta))\) using
\(c'=2(c^2-1)/(\sqrt3(1+\delta^2))\). Thus its density throughout the disk is
\(1+o(1)\) times its value at the center. All other explicit terms have
combined density \(O_m(1)\).

Choose \(m>2B-2\). Place smooth test functions below and above the indicator
of the disk by changing the radius relatively by \(\gamma\), with \(L^1\)
norms of their Laplacians bounded by \(C\gamma^{-2}\). The remainder in
\eqref{eq:extraA} contributes \(O_m(\gamma^{-2}R^{m+1})\). As \(a\ge R^B\),
this is \(o(a^2/R)\) by taking \(\gamma\to0\) sufficiently slowly. Positivity
of \(\nu^\sharp\) then gives the two-sided asymptotic \eqref{eq:extraB}.

\section{Actual roots at the two cubic endpoints}\label{sec:actual}

We work with the original independent equiprobable positive three-braid
generators. Let \(t_0=\exp(-2\pi i/3)\), \(w=-(1+t+t^{-1})=r^2\), the local
coordinate of Section~\ref{sec:cubic}. Positive real \(w\) is the open left
arc. Denote by \(I_\ell\) the initial subarc of that arc starting from \(t_0\)
with arclength \(\ell\), and by \(n_N(I)\) the number of Alexander roots
exactly on \(I\), with multiplicity.

\begin{theorem}\label{th:trueline} Almost surely,
\begin{equation}\label{eq:real1}
 \begin{aligned}
 \lim_{\ell\downarrow0}\frac{\nu(I_\ell)}{\ell}
 &=\lim_{\ell\downarrow0}\frac1\ell
                       \liminf_{N\to\infty}\frac{n_N(I_\ell)}N\\
 &=\lim_{\ell\downarrow0}\frac1\ell
                       \limsup_{N\to\infty}\frac{n_N(I_\ell)}N
   =\frac{\coth(\pi/\sqrt3)}{8\pi}.
 \end{aligned}
\end{equation}
The formula holds also at the conjugate endpoint. For \(w=\varepsilon^2 x^2\),
\(0<a<x<b<\infty\), the same limits after division by \(\varepsilon^2\) are
\begin{equation}\label{eq:real2}
             (b^2-a^2)\,\frac{\coth(\pi/\sqrt3)}{8\sqrt3\,\pi}.
\end{equation}
Endpoints of arcs can be included or excluded. Let \(n_N^\pm(I)\) count the
simple crossings with jump \(\pm1\) defined in Section~\ref{sec:excess},
oriented from the cubic endpoint toward \(-1\) on either half. For these
sample counts the two iterated limits in \eqref{eq:real1} are respectively
\[
     \frac{\coth(\pi/\sqrt3)\pm 1}{16\pi}.
\]
In particular the remaining roots have zero contribution on this scale.
\end{theorem}

\subsection{The upper bound from the planar tangent measure}

Write \(W=w/\varepsilon^2=(U+iV)^2\), \(U\ge0\), \(\delta=|V|/U\), and
\[
           \Phi(W)=\max\{U^2 L(\delta), U|V|/\sqrt3\},
\]
using the continuous limiting values on the cut and at \(V=0\). By
\eqref{eq:end4}, \(\varepsilon^{-2}(\chi-s/2)\), evaluated at the local
inverse image of \(\varepsilon^2 W\), tends to \(\Phi\) almost everywhere. The
one-step Jensen bound there gives a locally uniform upper bound \(C|W|\), and
the expression is nonnegative. Dominated convergence followed by
distributional Laplacians yields the following unique limit in the stated
normalization
\[
         \varepsilon^{-2}(w/\varepsilon^2)_*\nu
                     \ \longrightarrow\ (2\pi)^{-1}\Delta_W\Phi
\]
vaguely on finite \(W\)-disks, where only the chart near \(t_0\) is used.

Along the positive real axis the line density is
\(L'(0+)/(2\pi)=\coth(\pi/\sqrt3)/(8\sqrt3\pi)\). Indeed at \(W>0\) the normal
derivative from above is \(L'(0+)/2\). Along the negative axis it is
\(1/(2\sqrt3\pi)\). On each ray \(\delta=\delta_*\) it is
\(|D'(\delta_*)|/(4\pi)\), by the derivative jump. There is no point mass at
the origin. The formula off these rays is zero in the passive region and
\[
  (2\pi)^{-1}\Delta_W\Phi
   =\frac{2L-2\delta L'+(1+\delta^2)L''}{8\pi |W|}\,dA(W)
                  \quad(0<\delta<\delta_*).
\]
These formulas follow by the conformal change from \(U+iV\). In particular the
weak closed-set upper bound gives the upper estimate in \eqref{eq:real2},
first for finite samples by the original global weak convergence and then for
\(\nu\) by this tangent measure. The point of the remaining proof is to
recover the line density from true roots. Weak convergence alone allows
off-axis roots to approach the axis.

\subsection{Fixed-time matrix limits}

Transfer matrix diffusions also arise for critical random
Schrödinger operators \cite[Theorem 2]{KVV}. In the present
family the parameter multiplies the driving noise. To count
both orientations we will differentiate in this parameter
before rotating the Brownian motions into the moving frame.

Put \(\Delta=\varepsilon^2\) from now on, using this symbol for a time step in
the rest of this section. We use the real determinant-one matrices
\(A_\sigma(\varepsilon x)\) of Section~\ref{sec:cubic}, so the actual
Alexander root equation is
\[
      \operatorname{tr}(A_{\sigma_N}\cdots A_{\sigma_1})
                         =2\cos(N\psi(\varepsilon x)).
\]
This is the same trace in either word order, including multiplicity, as proved
in Section~\ref{sec:excess}. We will use real \(x\in[a,b]\), with holomorphic
extensions to a small fixed complex neighborhood.

Start a matrix product at \(I\). Removing the deterministic rotations at each
step gives an interaction representation. Equivalently replace the product of
each six letters by its negative, since \(R^6=-I\). With linear interpolation
at times \(6j\Delta\), the process on \(0\le t\le T\) converges in law to the
holomorphic matrix process satisfying the Itô equation
\begin{equation}\label{eq:real3}
 dG=x b_0(H_1\,dB_1+H_2\,dB_2)G
                    + x^2(b_0^2 I+qJ)G\,dt,\qquad
 b_0=1/\sqrt8,\quad q=1/(8\sqrt3),
\end{equation}
where \(H_1=\operatorname{diag}(1,-1)\), \(H_2=K\), and \(B_1,B_2\) are
independent real Brownian motions. For the inverse product grown from the
right endpoint use independent Brownian motions and \(-q\) instead.
Convergence is uniform on compact parameter disks and on bounded time
intervals, in distribution, also for parameter derivatives on smaller disks.
Intermediate positions within a six-letter block, after removing deterministic
rotations, differ by \(O(\varepsilon)\) times the starting norm. At real
parameters the rotations preserve length.

Here are details of the approximation. For one six-step block the linear part
in \(\varepsilon\) is \(x/2\) times the sum of the six independently signed
rotated copies of \(H\). Their directions in the plane of symmetric traceless
matrices are equally spaced by \(\pi/3\). Thus its two real coefficients
before the factor \(x\) have covariance \(3I/4\). The mean quadratic increment
is \(6x^2(I/8+J/(8\sqrt3))\Delta\) by the expansion in Section~\ref{sec:cubic}
and centering. Inverting a block replaces the mean quadratic term by the mean
square of the linear term minus this quadratic term, changing \(q\) to \(-q\).
Higher remainders are uniformly \(O(\varepsilon^3)\) on a bounded parameter
disk. These increment identities apply jointly to any finite list of real or
complex parameters, with the same two driving noises.

For clarity, for each \(p\ge2\) the conditional \(p\)-th moment of the norm of
any propagated column is at most \(1+C_p\Delta\) times its current \(p\)-th
power, by centering. The same estimate holds for inverse or transposed
letters. Stopping the resulting nonnegative supermartingale at a first passage
and using a higher moment gives bounded moments of the maximum over a fixed
time interval, uniformly in \(\varepsilon\). On any smaller parameter disk the
suprema and each fixed number of derivatives satisfy the same bounds by
Cauchy's formula on a larger circle. For finitely many parameters the centered
increments form a martingale and have conditional second and fourth moments
\(O(\Delta)\), \(O(\Delta^2)\) times the corresponding powers of the current
norm. On bounded time intervals the fourth moment of the sum over \(k\) steps
is \(O_T((k\Delta)^2)\) by the martingale moment inequality, with the drift
satisfying the same bound. These estimates and interpolation give tightness in
time, and the analytic estimates give tightness on compact parameter disks.
Taylor expansion against smooth compactly supported tests gives in every limit
the martingale problem of \eqref{eq:real3} by the computed first two moments.
Its linear coefficients have a unique solution in law. This proves the
convergence and gives a version holomorphic in the parameter. The determinant
is one, by continuity or the Itô equation.

\subsection{Uniform estimates over longer times}

For \(x_0>0\) put \(\lambda=x_0^2/8\) and fix \(\eta>0\) sufficiently small
relative to \(\lambda\). On a sufficiently small closed complex disk \(D\)
about \(x_0\), an independent block \(H\) of length \(m\), time \(t=m\Delta\),
satisfies the following estimates for all sufficiently large \(t\) and
sufficiently small \(\varepsilon\), with failure probability at most \(C
e^{-ct}\):
\begin{equation}\label{eq:real4}
 \sup_{x\in D}\max_{H'\ {\rm contiguous\ subblock}}\|H'(x)\|
    \le e^{(\lambda+\eta)t},\quad
 \|H(x)v\|,\ \|H(x)^{\mathsf T}v'\|\ge e^{(\lambda-\eta)t}.
\end{equation}
The last bounds are for each prescribed real \(x\in D\) and prescribed real
unit vectors. All statements include the inverse law. Products formed from
blocks of six suffice for the extension, and bounded remainders are harmless.

For the lower bound, at a real unit vector the mean log norm increment of a
six-step block is \(6x^2\Delta/8+O(\Delta^2)\), uniformly in the initial line,
by \(z=0\) in \eqref{eq:end1}. For transposes and inverses the linear
coefficients may change signs and rotate but have the same covariance, and the
skew part of the quadratic drift does not enter the log norm. The centered
increments are bounded by \(C\varepsilon\), so Azuma's inequality proves the
claim. The same argument bounds the expected log norm at \(x_0\) in time \(B\)
by \((\lambda+O(\Delta))B+O(\sqrt B+1)\), by using the two real basis vectors.

Choose a fixed large time \(B\) and a block duration \(B_\varepsilon\)
differing from \(B\) by at most \(6\Delta\), using whole six-letter blocks.
Shrink \(D\) so the expected log supremum norm on \(D\) of this block is below
\((\lambda+\eta/4)B_\varepsilon\), using the fixed-time derivative moment
bound and \(\|H\|\ge1\). These log suprema have uniformly bounded exponential
moments for fixed \(B\). Split into independent blocks of this duration. The
sum over all complete blocks is at most \((\lambda+\eta/2)t\) with
exponentially high probability by the exponential moment bound. Since the
terms are nonnegative this controls any consecutive subsum. The partial blocks
at the ends of any subinterval are controlled by the fixed-time moment bound
on the maximum of all partial products and their inverses. A union bound over
\(O(1+t)\) such blocks makes the probability of a cost exceeding \(\eta t/2\)
exponentially small. This proves \eqref{eq:real4}. The same bounds are valid
with arbitrarily small fixed slack in the exponent for the limiting processes,
by convergence or the same estimates.

We require a variant of the extension in Proposition~\ref{prop:local}. We give
details to specify its uniformity as \(\varepsilon\) decreases.

\subsection{Extension with a normalized center weight}

Take a compact real interval \(J_0\) in the concentric quarter of \(D\). At a
site of a long word, take \(n\) letters on each side with \(n\) a multiple of
six and \(T_\varepsilon=n\Delta\to T\) for a large fixed \(T\). Independently
at every site choose two independent uniform real boundary lines. Let
\(L_1,L_2\) denote the transfer toward the center from the left and inverse
transfer toward it from the right, and \(v_1,v_2\) the corresponding unit
vectors. At any equality of central lines the matching function
\[
       f=\arg(L_1 v_1)-\arg(L_2 v_2)\pmod\pi
\]
vanishes. Normalize the corresponding trajectory \(y_j\) to length one at the
central site. Define
\[
              I_{\varepsilon,T}=\Delta\sum_{j=-n}^n \|y_j\|^2.
\]
Fix \(0<\kappa<1\). A good match \(x_*\) lies in the interior of \(J_0\), has
\(|f'(x_*)|>\kappa\), \(I_{\varepsilon,T}>\kappa\), and satisfies
\begin{equation}\label{eq:real5}
 \sup_D\max_{\text{contiguous subproducts of arm }i}\|H\|
                  < e^{(\lambda+\eta)T_\varepsilon},\qquad
       \|L_i(x_*)v_i\|>e^{(\lambda-2\eta)T_\varepsilon}
\end{equation}
for \(i=1,2\). Let \(Y_{\varepsilon,T,\kappa}\) be the sum of
\(1/I_{\varepsilon,T}\) over the good matches. For an open interval \(J_1\)
compactly contained in \(D\cap\mathbb R\) and containing \(J_0\), write
\(I(\varepsilon,J_1)\) for the arc corresponding to \(w=\varepsilon^2 x^2,\
x\in J_1\). We claim
\begin{equation}\label{eq:real6}
 \liminf_N\frac{n_N(I(\varepsilon,J_1))}{N\Delta}
        \ge (1-C_\kappa e^{-cT})\, \mathbb E Y_{\varepsilon,T,\kappa}
                   \quad \text{almost surely}.
\end{equation}
Here \(T\) is sufficiently large depending on \(\kappa,J_0,J_1\).

\begin{proof}[Proof of \eqref{eq:real6}] Use Proposition~\ref{prop:local} with identity central word, a good match in place of the initial buffer configuration, and all lengths measured in time units \(\Delta\). We record precisely why its deterministic estimates apply. Set \(\eta<\lambda/10^5\), \(\tau<10^{-4}\). The arm lengths grow by a factor \(1+\tau\) rounded up to a multiple of six. At each stage write \(t\) for arm time, \(G=\lambda t\). The new blocks \(H_i\) on the outside have time \(q\) between \(\tau t\) and \(2\tau t\). Apply \eqref{eq:real4} at the old match, with the transpose tested on a top right singular vector of \(L_i\). Thus
\[
            \|L_i H_i\|\ge\|L_i\|e^{(\lambda-\eta)q}
\]
at that parameter, except with probability \(Ce^{-cq}\). Choose new real unit
boundary vectors maximizing the new norm there. Each root has its own
deterministic choice given the interior and the new blocks. The full upper arm
bound in \eqref{eq:real5} persists by multiplication. Every transfer from the
center to an old site and its first derivative on the half disk have norm at
most \(e^{G+4\eta t}\), by \eqref{eq:real4}, \eqref{eq:real5} and Cauchy's
estimate, charging each partial block its full time. In particular no estimate
of order \(\exp(C\varepsilon n)\) is needed.

On either side take the old and proposed vectors \(p=L_i v_i\) and
\(\widetilde p=L_i H_i\widetilde v_i\) and divide each by its own length at
the old root. They have supremum on \(D\) at most \(e^{6\eta t}\). Their
determinant after these divisions has modulus at most \(e^{-2G+15\eta t}\),
since the undivided determinant is \(\det(v_i,H_i\widetilde v_i)\). On the
disk of radius \(e^{-40\eta t}\) around the old root these normalized vectors
vary by \(O(e^{-34\eta t})\). After aligning signs, in orthonormal frames
starting with the old directions, the analytic slopes differ by the
determinant divided by the product of the first coordinates, which stay away
from zero. Taking local arctangents and using Cauchy's estimate gives on the
half of this shrinking disk
\[
 |\widetilde f-f|\le e^{-2G+20\eta t},\quad
 |\widetilde f'-f'|\le e^{-2G+65\eta t},\quad
 |f''|\le e^{90\eta t}.
\]
Thus there is a real match within \(e^{-2G+30\eta t}\) with slope change at
most \(e^{-2G+130\eta t}\). The initial slope stays bounded away from zero by
summation. These estimates show also that two good initial matches are
separated by at least \(e^{-100\eta T_\varepsilon}\) for large \(T\). Within
that interval the initial derivative has fixed nonzero sign in a single lifted
chart. Consequently the number of good matches at each site is bounded for
fixed \(T,\kappa\), and different matches at the same center give different
final roots. The new lengths at the new root retain half their values,
absorbed by the slack \(e^{\eta q}\) in the lower bound.

The central unit vector changes by at most \(e^{-2G+60\eta t}\) with signs
aligned. Thus every old vector changes by at most \(e^{-\lambda t/2}\) by the
partial transfer bound. The new sites have lengths at most \(e^{-\lambda
t/2}\), since their new endpoint has length at most
\(e^{-(\lambda-2\eta)(t+q)}\) and the partial transfer back costs
\(e^{(\lambda+\eta)q}\). In the scaled norm \((\Delta\sum\|y_j\|^2)^{1/2}\),
extending the old vector by zeros outside its old interval, the change is
\(O(\sqrt t\,e^{-\lambda t/2})\).

For the final \(N\) take the largest arm length leaving a bridge of time
\(Q\ge\tau t\), so \(Q\le5\tau t\) eventually. Starting at the center the
cyclic matrix is \(L_1 H L_2^{-1}\). The closing argument of
Proposition~\ref{prop:local} applies verbatim with \(C=I\). More explicitly,
at the match use real orthonormal frames \(R_i\) starting with \(v_i\), and
write
\[
       L_i R_i=Q_i\begin{pmatrix}d_i&d_i u_i\\0&d_i^{-1}\end{pmatrix}
          =Q_i U_i,\quad Q_i\in{\rm SO}(2),\ d_i>0 .
\]
The factors extend holomorphically to radius \(e^{-40\eta t}\) by normalizing
\(L_i v_i\) with the square root of its complex bilinear square. The \(d_i\)
vary by a factor \(1+O(e^{-34\eta t})\), the \(Q_i\) have norm at most two,
and \(|u_i|\le4e^{3\eta t}\). Set
\[
    A=U_1 R_1^{\mathsf T} H R_2 U_2^{-1},\qquad D_0=Q_2^{\mathsf T}Q_1.
\]
The cyclic matrix in the \(Q_1\) frame is \(AD_0\). The large entry is
\[
 A_{12}=d_1d_2 (1,u_1)R_1^{\mathsf T}H R_2(-u_2,1)^{\mathsf T}.
\]
On the two prescribed unit directions at the old root the scalar entry of
\(H\) is at least \(\tfrac12 e^{(\lambda-3\eta)Q}\) in modulus except with
probability \(Ce^{-cQ}\). Indeed \eqref{eq:real4} makes its first row and
column at least \(L=e^{(\lambda-\eta)Q}\) in norm in those bases, and the full
norm at most \(U=e^{(\lambda+\eta)Q}\). An entry smaller than \(L^2/(2U)\)
would give an off-diagonal product of modulus at least \(3L^2/4\),
contradicting determinant one. By Cauchy on the smaller disk of radius
\(e^{-60\eta t}\),
\[
  |A_{12}|\ge e^{2G+\lambda Q-6\eta t},\qquad
  \max_{(i,j)\ne(1,2)}|A_{ij}|\le e^{\lambda Q+8\eta t}.
\]
Here the scalar factor after \(d_1 d_2\) has supremum at most \(e^{\lambda
Q+9\eta t}\) on the original disk. The phase \(N\psi(\varepsilon x)\) has
derivative \(O(N\Delta)=O(t)\), since \(\psi\) is analytic in \(\varepsilon^2
x^2\) near the interval. Thus the cosine is bounded on the shrinking disk.
Dividing the trace equation by \(A_{12}\) yields \((D_0)_{21}+O(e^{-2G+20\eta
t})=0\). Here \((D_0)_{21}\) is the sine of the old matching angle up to sign.
Cauchy's derivative bounds on the half disk give a unique nearby simple real
root within \(e^{-2G+25\eta t}\).

At this root the upper right entry of \(AD_0\), divided by \(A_{12}\), is
bounded away from zero, and the first column divided by \(A_{12}\) is
\(O(e^{-2G+21\eta t})\). The eigenvector for \(e^{iN\psi(\varepsilon x)}\) in
this frame is \((1,\zeta)^{\mathsf T}\) with \(|\zeta|\le e^{-2G+23\eta t}\).
Its complex line is unique, even at a repeated eigenvalue. The jump at the
resulting root has sign \(\operatorname{sgn} f'(x_*)\). Indeed write
\(b=(D_0)_{11}=\pm1\) at the last match. At closure \(b_T/A_{12}=-b+o(1)\),
and the derivative in \(x\) of the trace difference divided by \(A_{12}\) is
\(b f'_{\rm last}+o(1)\) by the same estimates. The slopes keep their signs,
\(x\) increases with \(r\), and \eqref{eq:orientation} applies. The central
vector, normalized to length one, changes by at most \(e^{-2G+68\eta t}\). All
old sites change in norm by at most \(e^{-G+73\eta t}\), by the partial
transfer bound. Starting from either endpoint and using \eqref{eq:real4} on
the bridge makes every new length at most \(e^{-\lambda t/2}\). The eigenvalue
has modulus one, so site norms are consistent around the circle.

The geometric sum of the scaled norm errors is \(O(e^{-cT})\). For any
resulting root, define its weight at the given center by the ratio of the
squared norm at that site to the sum of squared norms around the whole cyclic
word. Removing one duplicate endpoint if necessary, this weight is at least
\[
        (1-C_\kappa e^{-cT})\,\frac{\Delta}{I_{\varepsilon,T}} .
\]
The weights for the same root over all centers sum to one. This observation
permits all centers to be used, without dividing by the length of a window.

Extend the sample and the independent pairs of flags to a two-sided stationary
sequence. At each site retain every good initial root that succeeds at every
stage of indefinite extension, without closure. Given the initial window, each
such root is retained with probability at least \(1-Ce^{-cT}\). Its initial
weight depends only on the initial data. Take the stationary sum of the
retained weights \(1/I_{\varepsilon,T}\) at each site. By the ergodic theorem
its mean is attained along almost every sample. For fixed \(0<\beta<1/4\),
sites \(\beta N\le i\le(1-\beta)N\) agree with their infinite extensions up to
arm lengths at least \(\beta N/2\). After this, extend around the cyclic word.
Each new block is independent of the finite interior. The union over sites,
the bounded number of good roots per site for fixed \(T,\varepsilon,\kappa\),
and all subsequent stages including the bridge, of the events of finite
success followed by failure is summable in \(N\) by \eqref{eq:real4}, since
all remaining times tested are at least \(c_\beta N\Delta\). Thus eventually
every retained root in this range closes successfully. We condition only on
the finite interior, never on future infinite success. Sum the lower bounds on
weights, let \(N\) tend to infinity and then \(\beta\downarrow0\). This gives
\eqref{eq:real6}. The auxiliary flags can be removed by Fubini since the left
side is independent of them.
\end{proof}

\subsection{A coarea calculation for the two Brownian arms}

Let \(Y^{\rm B}_{T,\kappa}\) be the analogous sum for the two independent
limiting processes of \eqref{eq:real3} with signs \(+q,-q\), with \(I_T\) the
integral of the squared normalized lengths over the two arms. Use a slightly
larger disk in the fixed-time convergence. Every good match is simple, and the
strict conditions in \eqref{eq:real5}, the slope, and the integrals persist
under uniform path convergence on this larger disk. Contiguous products are
recovered as ratios of the process at two times, with the harmless end
rotations removed. The discrete sums converge by Riemann approximation. Taking
any finite collection of good matches and applying Fatou's lemma via the
Skorokhod representation on the separable space of continuous paths gives
\[
       \liminf_{\varepsilon\downarrow0}\mathbb E Y_{\varepsilon,T,\kappa}
                                  \ \ge\ \mathbb E Y^{\rm B}_{T,\kappa}.
\]

For fixed real \(x>0\) write \(\ell_\pm(t),\theta_\pm(t)\) for the log length
and argument in the two forward-to-center transfers, starting with independent
uniform unit directions. Put \(D_\pm(t)=\partial_x\theta_\pm(t)\), with the
initial directions fixed. Then
\begin{equation}\label{eq:real7}
 \mathbb E Y^{\rm B}_{T,\kappa}
    =\frac1\pi\int_{J_0}
       \mathbb E_{\rm eq}\left[
          \frac{|D_+(T)-D_-(T)|}{I_T}\,{\bf1}_{\rm good}
                          \right]dx .
\end{equation}
Here the subscript denotes matching central directions modulo \(\pi\). To
justify the formula, fix the matrix paths and the first input angle. The
required second input angle is smooth in \(x\) by the projective
diffeomorphism property. Its absolute derivative is \(|D_+(T)-D_-(T)|\)
divided by the angular derivative of the second arm in its input angle. Apply
the one-dimensional area formula with weights and integrate over the first
input angle. Changing variables to the common output angle gives the product
of the two conditional angular densities given the matrices. Each
unconditional angle is uniform, and the integral of the product of their two
unconditional densities is \(1/\pi\). This defines the conditioning used in
\eqref{eq:real7}.

The conditioning leaves the joint law of the separately rotation-invariant
data of the arms unchanged. In either arm rotate the input by \(S\in{\rm
SO}(2)\) and conjugate the entire matrix field by \(S\). The law is unchanged
by \eqref{eq:real3} and orthogonal invariance of the driving noises. This
shifts the terminal angle and fixes the growth tests, normalized lengths and
angular derivatives. In particular these invariants are independent of the
terminal angle. Equivalently integrate out the separate rotation variables in
the area formula. The probability of failure of the growth tests in
\eqref{eq:real5} under the matching law is therefore \(O(e^{-cT})\), by
\eqref{eq:real4} with a little slack.

In each arm use
\[
 dW_1=(\cos2\theta,\sin2\theta)\cdot dB,\qquad
 dW_2=(-\sin2\theta,\cos2\theta)\cdot dB.
\]
These are independent Brownian motions in the filtration including the initial
direction. Itô's formula gives
\[
 d\ell=xb_0\,dW_1+b_0^2 x^2\,dt,\qquad
 d\theta=xb_0\,dW_2\pm qx^2\,dt.
\]
When differentiating the angle, hold the original \(B\) fixed. The derivative
of the second moving row is minus twice the first, so
\[
 dD=b_0\,dW_2\pm 2qx\,dt-2xb_0D\,dW_1,\qquad D(0)=0.
\]
This differentiation is legitimate by analytic dependence and localization of
the linear Itô system and its derivatives on bounded times. The homogeneous
exponential is \(e^{-2\ell}\). Put
\[
 R_\pm(s)=\exp[-2(\ell_\pm(T)-\ell_\pm(T-s))],\qquad
 I_T=\int_0^T(R_++R_-)\,ds,\quad J_T=\int_0^T(R_+^2+R_-^2)\,ds .
\]
Variation of constants and independence of \(W_2\) from \(W_1\) show that,
conditionally on the two radial paths, the difference of derivatives has the
law
\[
       D_+(T)-D_-(T)= 2qx I_T+b_0\sqrt{J_T}\,Z
\]
with \(Z\) standard normal independent of the radial paths.

By reversing the Brownian increments at time \(T\), the joint laws of the
profiles on \([0,T]\) are realized for all \(T\) by restricting two
independent processes \(X_i(b_0^2 x^2 s)\) with \(X_i(t)=\exp(2W_i^*(t)-2t)\),
\(W_i^*\) independent standard Brownian motions. Both integrals tend to
strictly positive finite limits almost surely. In \eqref{eq:real7} first cap
the ratio by an arbitrary positive constant. The growth tests cost \(o(1)\) as
\(T\to\infty\). Apply Fatou's lemma on this realization with the strict slope
and integral tests and then let the cap increase and \(\kappa\downarrow0\). It
follows that
\begin{equation}\label{eq:real8}
 \liminf_{\kappa\downarrow0}\liminf_{T\to\infty}
           \mathbb E Y^{\rm B}_{T,\kappa}
 \ \ge\ \frac{b_0^2}{\pi}\int_{J_0} x\,\mathbb E|a_0+Z_*|\,dx,
\end{equation}
where
\[
  a_0=2q/b_0^2=2/\sqrt3,\quad
  Z_*=\frac{\sqrt{J_1+J_2}}{I_1+I_2}Z,\qquad
  I_i=\int_0^\infty X_i(t)\,dt,\quad J_i=\int_0^\infty X_i(t)^2\,dt .
\]
In this last display the subscripts \(1,2\) refer to the two copies, not to
the time horizon. A zero derivative contributes zero to the expectation.

\subsection{Two independent exponential functionals}

For one copy omit the subscript and use \(t=\int_0^\tau X\) as a clock. The
process \(Y_t=X(\tau)\) solves \(dY=2\sqrt{Y}\,dB\), starts at one and is
absorbed at zero at \(t=I\), with \(J=\int_0^I Y_t\,dt\). Indeed
\(dX=2X\,dW^*\), and the time change gives quadratic variation \(4Y_t\,dt\).
For \(\nu>0\), Itô's formula with \(v'=\nu^2/2-2v^2\) and \(v(0)=M>0\) yields
\[
 \mathbb E\exp[-M Y_t-(\nu^2/2)\int_0^tY_s\,ds]=\exp[-v(t)].
\]
The martingale stopped at any earlier time \(s\) has coefficient \(v(t-s)\) on
\(Y_s\) and is bounded by one. Letting \(M\to\infty\) gives
\[
  \mathbb E[e^{-\nu^2J/2}\,{\bf1}_{I\le t}]
             =\exp[-\nu\coth(\nu t)/2].
\]
Its density in \(t\) is \(f_\nu(t)=\tfrac12\nu^2\operatorname{csch}^2(\nu
t)\exp[-\nu\coth(\nu t)/2]\).
Disintegrating at \(I\) first for rational \(\nu\) and then using continuity
yields, for \(\xi\ne0\),
\[
 \mathbb E e^{i\xi Z_*}
     =\int_{(0,\infty)^2} f_\nu(t_1)f_\nu(t_2)\,dt_1dt_2,\qquad
                    \nu=\frac{|\xi|}{t_1+t_2}.
\]
Set \(r=t_1+t_2,\ y=t_1/r,\ A=|\xi|[\coth(|\xi|y)+\coth(|\xi|(1-y))]/2\).
Integration in \(r\) uses \(\int_0^\infty r^{-3}e^{-A/r}\,dr=A^{-2}\). The
identity
\(\coth u+\coth v=\sinh(u+v)/(\sinh u\,\sinh v)\)
cancels all \(y\)-dependence. Consequently
\[
                 \mathbb E e^{i\xi Z_*}=(\xi/\sinh\xi)^2 .
\]

For \(a>0\), the Fourier integral for the absolute value and Tonelli's theorem give
\[
 \begin{aligned}
 \mathbb E|a+Z_*|
 &=\frac2\pi\int_0^\infty
         \left(\xi^{-2}-\cos(a\xi)\operatorname{csch}^2\xi\right)d\xi\\
 &=\frac2\pi\left(1+2\sum_{m\ge1}\frac{a^2}{4m^2+a^2}\right)
   = a\coth(\pi a/2).
 \end{aligned}
\]
The integral of \(\xi^{-2}-\operatorname{csch}^2\xi\) is one by its primitive
\(\coth\xi-1/\xi\). In the remaining nonnegative term expand
\(\operatorname{csch}^2\xi=4\sum_{m\ge1}m e^{-2m\xi}\). The last equality is
the elementary partial fraction identity for \(\coth\), also obtained by
evaluating the cosine series of \(\cosh(ax/2)\) on \([0,\pi]\) at \(x=\pi\).

Combining \eqref{eq:real6}--\eqref{eq:real8} and the computed expectation
gives the lower density \(\frac{x}{4\sqrt3\pi}\coth(\pi/\sqrt3)\) in
\(x\). Cover \([a,b]\) by finitely many disks as in \eqref{eq:real4},
partition the real interval into small intervals \(J_1\) with disjoint
interiors in their concentric quarters, and let the closed \(J_0\)'s exhaust
the open interiors. The integral equals \eqref{eq:real2}. All almost sure
statements here can be taken on a single event by using rational \(a,b\),
integer \(T\), reciprocal integer \(\kappa\), a countable exhaustion, and
\(\varepsilon=1/j\). For arbitrary \(\varepsilon\) bracket between adjacent
reciprocal integers, using rationally enlarged and contracted intervals in
\(x\). Their scale ratios tend to one. The same closed-set upper estimate
holds starting at \(a=0\), as the tangent measure has no atom there. The lower
estimate follows by sending \(a\downarrow0\). Finally
\(w=\sqrt3\,\ell+O(\ell^2)\) along the initial arc, which proves
\eqref{eq:real1}. The conjugate arc follows by real coefficients.

For the signed statement retain only one sign in \eqref{eq:real6} and in
\eqref{eq:real7}. In \eqref{eq:real8} the absolute value is then replaced by
the positive or negative part, with expectations
\[
 \frac{a_0}{2}\bigl(\coth(\pi a_0/2)\pm1\bigr)
\]
by symmetry and integrability. These two lower bounds sum to the full upper
bound, so both are equalities and the normalized upper contribution of all
other roots tends to zero. This proves Theorem~\ref{th:trueline}.

\section{Large concentration near rational angles}\label{sec:pressure}

The small mass near \(-1\) in Theorem~\ref{th:nearest} hides substantial
variation on shorter intervals. For rational \(\psi/\pi\) we can align a word
and its transpose at the center of a longer word. The two long parts cancel in
the derivative of the matching condition. Their norms determine the size of
the interval in which this match survives. Summing over the possible words
gives an obstruction to regularity in the absolute continuity question (C2).

Let \(\mu_L=\nu|_{A_L}\) and use the matrices \(X,Y\) of
Section~\ref{sec:excess}. Write \(p=(\sqrt5-1)/2\), \(q=1-p\) and set
\[
 \mathcal R_s(r)=\lim_{k\to\infty}
 \left(\sum_{W\in\{X,Y\}^k}\|W(r)\|^{2s}\right)^{1/k},
        \qquad s\ge0 .
\]
Words are counted with their labels even when their values agree at an
individual parameter. The limit exists by submultiplicativity. For a point on
either open half of \(A_L\) put \(t_*=-e^{\pm2\ii\psi_*}\), \(0<\psi_*<\pi/6\)
and \(r_*=\sqrt{1-4\sin^2\psi_*}\). Denote by \(I_h(t_*)\) the open subarc of
angular radius \(h\) about \(t_*\).

\begin{theorem}\label{th:pressure}
Suppose \(\psi_*/\pi\) is rational and \(p q\,\mathcal R_s(r_*)>1\). There
exist \(s'<s\) and \(h_*>0\) such that almost surely, for all \(0<h<h_*\),
\begin{equation}\label{eq:concentrate}
  \mu_L(I_h(t_*))\ \ge\ \liminf_{N\to\infty}
  \frac{n_N^\pm(I_h(t_*))}{N}\ \ge\ h^{s'} .
\end{equation}
The estimate holds for each sign of simple crossings separately. In particular
the upper local dimension
\(\limsup_{h\downarrow0}\log\mu_L(I_h(t_*))/\log h\)
is strictly below \(s\).

Write
\[
 K(r)=\operatorname{arsinh}(r/2),\qquad
 R(r)=\frac{3+2r^2+\sqrt{1+12r^2+4r^4}}2 .
\]
For every such rational angle with \(r_*^2>(3\sqrt5-5)/2\), the upper local
dimension is at most
\begin{equation}\label{eq:cusp}
                 1-\frac{\log(pq R(r_*))}{2K(r_*)}<1 .
\end{equation}
For \(r_*\ge 999/1000\), it is strictly below \(11/12\). Consequently on every
nondegenerate subarc of
\[
  \left\{t\in A_L:0<|1+t|<\sqrt{1-(999/1000)^2}\right\}
\]
the measure admits no \(L^{12}\) density with respect to arclength.
\end{theorem}

The points used in the proof are dense in the indicated subarcs and countable.
An integrable unbounded density is consistent with these conclusions.

\subsection{Transverse matches for all words}

Write \(\psi_*=\pi j/m\) and let \(Z=X\) or \(Y\). In transfer order use the
central word with matrix
\[
       C(r)=(-J)Z(r)^m,\qquad
       -J=XY^{-1}X=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
This is realized up to sign by a fixed positive word, since \(-Y=(XY^{-1})^2
X\). As the trace of \(Z\) is \(2\cos\psi\),
\[
 Z^m=\cos(m\psi)I+\frac{\sin(m\psi)}{\sin\psi}(Z-cI).
\]
In particular \(C(r_*)=\pm J\). The logarithmic derivative is
\[
 (C^{-1}C')(r_*)=
       \frac{m\psi'(r_*)}{\sin\psi_*}(Z(r_*)-c(r_*)I),
   \qquad \psi'(r_*)=-\frac{r_*}{4c(r_*)\sin\psi_*}.
\]

For every real unit vector \(v=(v_1,v_2)^{\mathsf T}\) the determinant
\(\det(v,(X-cI)v)\) is \(-b v_1^2-a v_2^2<0\), where \(a=(1+r_*)/2,\
b=(1-r_*)/2\). For \(Y\) it is \(a v_1^2+b v_2^2>0\).

Choose any word \(W\) in \(X,Y\). Use \(W\) as the incoming transfer and
\(W^{\mathsf T}\) as the outgoing transfer. For a real unit vector \(v\)
maximizing \(\|W(r_*)v\|\), take the boundary lines \(v,Jv\) fixed in the
parameter. Since \(W^{-\mathsf T}J=JW\), the matching angle is
\[
         f(r)=\arg(C(r)W(r)v)-\arg(JW(r)v).
\]
At \(r_*\) it vanishes modulo \(\pi\). In the derivative all terms involving
\(W'\) cancel, leaving
\[
 f'(r_*)=\det(u,C^{-1}C' u),\qquad
 u=W(r_*)v/\|W(r_*)v\|.
\]
Its modulus is bounded below independently of \(W,v\), and its sign is
positive for \(X\) and negative for \(Y\).

\subsection{Selecting many words at each scale}

Let \(K=K(r_*)\). The Euclidean operator norms of \(X,Y\) at \(r_*\) are both
\(e^K\), so \(\log\mathcal R_s(r_*)\) is \(2K\)-Lipschitz in \(s\). Given the
strict inequality in Theorem~\ref{th:pressure}, decrease \(s\) slightly while
retaining it. In the following argument use \(s\) for this smaller number.
Since \(2pq<1\), we have \(s>0\). Put
\[
       Z_n(s)=\sum_{|W|=n}\|W(r_*)\|^{2s},\qquad
       R=\mathcal R_s(r_*)=\inf_{n\ge1} Z_n(s)^{1/n}>2 .
\]

For every \(\zeta>0\) a fixed near-minimizing block in the definition of
\(R\), followed by shrinking a complex disk \(D\) around \(r_*\), gives
\[
 \sum_{|W|=n}\sup_D\|W\|^{2s}\le C_\zeta R^n e^{\zeta n}.
\]
Use submultiplicativity and absorb a bounded remainder. Fix \(L>2s/\log(R/2)\)
and \(N=\lceil LT\rceil\). Among length \(N\) words stop at the first prefix
\(W\) with \(\|W(r_*)\|\ge e^T\). Necessarily \(T/K\le n=|W|\le N\) and
\(\|W(r_*)\|\le e^{T+K}\). The contribution of words with no such prefix to
\(Z_N(s)\) is at most \(2^N e^{2sT}=o(R^N)\). Summing the contribution of each
stopped prefix over its suffixes and using \(Z_N(s)\ge R^N\) gives
\[
 \sum_{W\ {\rm stopped}}R^{-n}\ge c_\zeta e^{-2sT-\zeta N}.
\]
For any fixed \(\eta>0\) discard all stops with \(\sup_D\|W\|>e^{(1+\eta)T}\).
Their total weight is at most \(C_\zeta N e^{-2s(1+\eta)T+\zeta N}\),
negligible if \(2\zeta L<2s\eta\). On the remaining words,
\[
 \sum_W(pq)^n\ \ge\ c_\zeta e^{-2sT-\zeta N}(pqR)^{T/K}.
\]
Choose \(\zeta\) sufficiently small in terms of \(s,\eta,L\) and the strict
pressure gap. Even after any fixed power of \(T\) is lost, the right side is
at least \(e^{-2sT}\) for large \(T\). One may thus select a common word
length by pigeonholing.

\subsection{Returning to the original positive walk}

The argument in Section~\ref{sec:midpoint} for realizing \(X^n\) by a positive
word extends to each prescribed length-\(n\) sequence \(W\) of \(X,Y\), with
\(P_\infty(W)=p^{n_X}q^{n_Y}\). The first \(n\) permanent signs agree with
\(W\) with this probability. Just before the last departure from level \(n\)
all these signs are present. The probability that any time \(j\ge Cn\) has
level at most \(n\) is at most \(C'2^n e^{-c Cn}\), which is \(o(q^n)\) for
large fixed \(C\). Choosing a time and a pair of end factors, then removing
these bounded end factors by bounded positive words, gives, also in transfer
order by reversal of the independent input, a deterministic length
\(h_W=O(n)\) and probability at least \(cP_\infty(W)/n\) for the positive-word
transfer to equal \(\pm W\) identically in the parameter. The same argument
applies to \(W^{\mathsf T}\). The product of the two permanent probabilities
is exactly \((pq)^n\), since transposition reverses the order and interchanges
the letters. Among the selected pairs choose a common pair of original lengths
maximizing the total probability, at a cost of at most \(O(T^2)\) in the lower
bound. Distinct prescribed \(W\) of that fixed reduced length are disjoint
events in the modular group, by the free-product normal form. This whole
construction costs only a fixed power of \(T\) relative to the paired
reduced-word probabilities. Both choices of central positive word have
probabilities bounded below by a positive constant depending on the fixed
resonance.

Use the extension of Proposition~\ref{prop:local} with artificial initial
length \(t_0=T\), increasing to \(t_{j+1}=t_j+\lceil\tau t_j\rceil\), always
adding the same number of letters to the outside of each arm. The actual
original-word lengths can differ. Up to additive constants depending only on
the initial word, both actual lengths and the artificial length increase
identically. Write \(G(t)=T+\lambda(t-T)\), with \(\lambda>0\) the exponent of
the extending law at the fixed resonance. The bounds in the two-arm induction
of Section~\ref{sec:excess} begin with upper bound \(e^{T+\eta T}\), lower
bound \(e^T\) at the match, and the fixed uniform nonzero slope proved above.
Choose \(\eta,\tau\) as small as necessary and shrink the complex disk before
selecting the words. The extensions and final bridge are independent letters
in the original law. Choose the largest prescribed \(t\) leaving at least
\(\tau t\) letters for the closing word, as in the original proof. The
available length is \(N-h_W-h_{W^{\mathsf T}}-|C|-2(t-T)\). For fixed \(T\)
this leaves between \(\tau t\) and \(5\tau t\) letters for all sufficiently
large \(N\). All displacement, derivative and closing bounds of
Section~\ref{sec:excess} apply because \(G(t)\ge\min(1,\lambda)t\). In
particular the total displacement is at most \(e^{-2T+C\eta T}\), and
conditional success probability tends to one.

For the multiplicity bound track only sites outside the original initial word.
Each new site is estimated from the nearest endpoint and later changes are
bounded using a full original arm and subsequent extensions. No upper bound on
the interior partial products of a particular positive realization is
required. Every successful closed eigenvector trajectory has a site of maximum
norm in the initial word, since the central norm is one and all outer sites
have norm below \(1/2\). The associated eigenline is unique by the large
off-diagonal entry. Thus the same root is charged by at most \(O(T)\) sites.
The ergodic lower bound and closure argument of Section~\ref{sec:excess} now
give, for each sign separately and every large integer \(T\),
\[
 \liminf_{N\to\infty}N^{-1} n_N^\pm\{|r-r_*|<e^{-2T+C\eta T}\}
   \ge e^{-2sT}.
\]

Here the braces designate the subarc in this coordinate. For the same choice
of \(T\) the estimate holds simultaneously for both signs. Each fixed \(T\)
uses only finitely many possible initial words, and the conditional failure
bounds are uniform over them. The same set of sites is tested by subtracting
prefix counts, since both arm lengths have been fixed.

The map \(r\mapsto t\) is locally bi-Lipschitz at the chosen parameter. The
radii for adjacent integer values of \(T\) have a fixed ratio. Hence the lower
bound in \eqref{eq:concentrate} follows for any exponent strictly larger than
\(2s/(2-C\eta)\). Here the absolute constant \(C\) may be taken to be \(40\)
by the displacement estimates in Section~\ref{sec:excess}, with \(\eta\)
sufficiently small. We may therefore take this exponent strictly smaller than
the original \(s\) of the theorem. The upper bound on sample counts follows by
weak convergence on the closed arc since the endpoints have no atoms. Indeed
the potential is continuous there. The rational angles, scale choices and
exponents can be taken in countable sets and the other radii and exponents
obtained by inclusion. This proves \eqref{eq:concentrate}.

\subsection{Explicit exponents}

At any \(0<r\le 1\), the map \(M\mapsto XMX^{\mathsf T}+YMY^{\mathsf T}\) on
the span of \(I,\begin{pmatrix}0&1\\1&0\end{pmatrix}\) has matrix
\[
              \begin{pmatrix} 2+r^2& 2cr\\2cr & 1+r^2\end{pmatrix}.
\]
Iterating from \(I\) and taking the trace gives the sum of squared Frobenius
norms, within a factor two of the corresponding sum of squared operator norms.
The larger eigenvalue is \(R(r)=\mathcal R_1(r)\). Since \(R+2/R=3+2r^2\) and
\(pq=\sqrt5-2\), one has \(pq R>1\) precisely when \(r^2>(3\sqrt5-5)/2\).
Finally \(\mathcal R_s\ge R\exp(-2K(1-s))\) for \(0\le s\le1\), giving
\eqref{eq:cusp}.

An eight-letter calculation improves the elementary bound at \(r\) close to
one. Set \(H=\begin{pmatrix}50&39\\39&50\end{pmatrix}\),
\(d_0=2360679/10^7<pq\), and consider
\[
       \mathcal B(M)=d_0^8\sum_{|W|=8} h_W W M W^{\mathsf T},
       \qquad 0<h_W\le\|W\|_F^{-1/6}.
\]
For every \(999/1000\le r\le 1\) the weights specified below give \(\mathcal
B(H)-H\ge(1/10)I\) in the positive semidefinite order. Thus \(\mathcal
B^k(H)\ge(1+1/890)^k H\). For a concatenation \(M=W_k\cdots W_1\) the
inequality
\[
                 \prod_i h_{W_i}\le\|M\|^{-1/6}
\]
follows by submultiplicativity. Take traces, using \(\tr(MHM^{\mathsf T})\le
\|M\|^2\tr H\). This proves \(pq\,\mathcal R_{11/12}\ge(1+1/890)^{1/8}>1\).

Here are details of the finite verification, reproduced by
\texttt{pressure.py}. Divide the \(r\)-interval into ten equal parts. On each
part enclose \(a,b\) by their endpoint values and \(c\) by rounding its
endpoint values outwards to multiples of \(10^{-8}\). Use closed interval
operations, multiplying each new letter on the left. For each of the 256 words
let \(S\) be the sum of the upper bounds on the squares of its four entries.
Use
\[
   h_W=10^{-6}\max\{j\in\Z_{\ge0}: j^{12}S\le 10^{72}\}.
\]
The resulting \(S\) bounds \(\|W\|_F^2\), as required. Compute the intervals
for the two diagonal entries and for the upper off-diagonal entry of
\(\mathcal B(H)-H\). On each of the ten parts both lower diagonal bounds
exceed the upper bound on the absolute off-diagonal entry by at least the
following respective amounts in millionths, listed in increasing order of
\(r\),
\[
\begin{array}{rrrrr}
121190&127795&134416&141029&147650\\
154281&160908&167539&174178&180818 .
\end{array}
\]
These are integer computations throughout and give the claimed matrix inequality.

Finally \(|1+t|^2=1-r^2\). Every nondegenerate subarc in the statement
contains a rational angle as above in its interior. Hölder's inequality would
bound the mass on intervals of radius \(h\) by \(O(h^{11/12})\) for a density
in \(L^{12}\), contradicting \eqref{eq:concentrate}. This proves
Theorem~\ref{th:pressure}.

\section{A determinant bound from collisions of stationary lines}

The lower bounds in Theorem~\ref{th:pressure} concern concentrations at
particular angles. To find matching upper bounds we compare the mass in a
parameter disk with the probability that two stationary directions nearly
coincide. We need a converse estimate sensitive to both directions. The next
argument applies to general holomorphic families.

All
distributions of directions in the proof are taken at a single real
parameter, even when we perturb the matrix entries into the complex plane.

Let \(A_i(z)\) be independent matrices with a common finite law on
holomorphic determinant-one families near zero, real at zero. Write
\(M_n(z)=A_n(z)\cdots A_1(z)\), \(M_n=M_n(0)\), and let \(\Lambda(z)\)
denote the top Lyapunov exponent. Let \(\pi_+,\pi_-\) be stationary
probabilities on the real projective line for the law at zero and its
inverse law, respectively. Use the distance \(d([x],[y])=|\det(x,y)|\)
for unit representatives. Suppose that both probabilities satisfy a
bound \(Ch^\alpha\) on balls of radius \(h\) for some \(\alpha>0\), and
that for some \(0<\gamma\le\alpha\)
\begin{equation}\label{eq:negative}
 \sup_{\|v\|=1,\ v\in\R^2}\E\|M_n v\|^{-\gamma}\le Ce^{-cn}.
\end{equation}
Take unit representatives \(x,y\) of independent lines of laws
\(\pi_+,\pi_-\), independent of all letters, and put
\begin{equation}\label{eq:pair}
 C_0(h)=\Pr\{|\det(x,y)|\le h\}.
\end{equation}

\begin{proposition}\label{pr:green}
Under these hypotheses, suppose \(C_0(h)=O(h^\beta)\) for some
\(\beta>0\). For every \(0<s<\beta\),
\[
 \left(\frac1{2\pi}\Delta\Lambda\right)(B(0,h))=O_s(h^s).
\]
\end{proposition}

\begin{proof}
Set \(F_n(z)=\det(M_n(z)x,y)\). Uniformly in \(n,z\) we have
\[
 0\le \E\log\|M_n(z)\|-\E\log|F_n(z)|\le C .
\]
Indeed, for a fixed product the logarithmic loss from applying it to
\(x\) is at most minus the logarithm of the modulus of the projection on
a top right singular line. A complex linear functional of norm one,
restricted to real vectors, has real or imaginary part of norm at least
\(1/\sqrt2\). Thus the loss has bounded expectation by the ball bound
for \(\pi_+\). The same argument with \(\pi_-\) applies to the determinant
pairing after normalization. In particular \(F_n(0)\ne0\) almost surely.

Consider vectors \(u_0\in\C x,\ u_n\in\C y\) and \(u_i\in\C^2\) for
\(0<i<n\). The map
\[
 \mathcal D(z)u=(u_i-A_i(z)u_{i-1})_{1\le i\le n}
\]
between spaces of dimension \(2n\) has determinant \(\pm F_n(z)\) in
unit endpoint bases, by elimination of the internal variables. Put
\(G=\mathcal D(0)^{-1}\), \(V(z)=\mathcal D(z)-\mathcal D(0)\). Then
\[
 F_n(z)/F_n(0)=\det(I+GV(z)),\qquad \|V(z)\|\le C|z|.
\]
The last constant is independent of \(n\), since each row block of the
perturbation uses a different input site.

Set \(P_0=x,\ P_i=A_i(0)P_{i-1}\) and
\(Q_n=y,\ Q_{i-1}=A_i(0)^{-1}Q_i\). The determinant
\(\omega=\det(P_i,Q_i)=F_n(0)\) is independent of \(i\). A source \(f\)
at site \(j\) gives the solution \(u_i=aP_i\) for \(i<j\) and
\(u_i=bQ_i\) for \(i\ge j\), where \(bQ_j-aP_j=f\). The \((i,j)\) block
of \(G\) therefore has rank one and norm
\[
 \frac{\|P_{\min(i,j)}\|\|Q_{\max(i,j)}\|}{|\omega|}.
\]
With \(k=|i-j|\), this has the law of
\[
 H_k=|\det(M_k x,y)|^{-1},\qquad M_0=I.
\]
Indeed the outer products determine independent stationary lines and
the intervening product is independent of both.

We claim that for every \(0<h<1\)
\begin{equation}\label{eq:greentails}
 \Pr\{H_k\ge h^{-1}\}\le C C_0(Ch),\qquad
 \Pr\{H_k\ge h^{-1}\}\le C h^\gamma e^{-ck}.
\end{equation}
To prove the first estimate write \(M=M_k\). If \(\|Mx\|\ge1/2\) or
\(\|M^{-1}y\|\ge1/2\), the determinant test forces a distance at most
\(2h\) between the lines at the corresponding endpoint. There the two
directions are independent and stationary. If both norms are smaller than
\(1/2\), resolving \(Mx\) in an orthonormal basis starting with \(y\) and
applying \(M^{-1}\) gives
\[
 1\le\|Mx\|\|M^{-1}y\|+\|M\|\,|\det(Mx,y)|.
\]
Consequently \(\|M\|\ge3/(4h)\). Take a fresh unit representative
\(x'\) of law \(\pi_+\), independent of everything else. With conditional
probability at least \(1/2\) we have \(\|Mx'\|\ge c_1\|M\|\) by the ball
bound around the most contracted line. On this event
\[
 d([Mx'],[y])=\frac{|\det(x',M^{-1}y)|}{\|Mx'\|}\le C h.
\]
The unconditioned lines \([Mx'],[y]\) are again independent and
stationary. This proves the first estimate. For the second, condition
on \(M,x\). The ball bound for \(y\) gives an upper bound
\(C(h/\|Mx\|)^\gamma\), so \eqref{eq:negative} proves the claim.
This second bound holds also for \(h\ge1\).

For \(0<s<\beta\) we deduce
\[
              \E H_k^s\le C_s e^{-c_s k}.
\]
Indeed for thresholds \(t\ge1\) interpolate the two tail bounds at
\(h=1/t\), taking a sufficiently small positive power of the second to
retain a decay exponent in \(t\) strictly greater than \(s\). For
\(0<t<1\) the second bound may first be raised to a small positive power
so that its exponent in \(t\) is less than \(s\), since probabilities
are at most one. Integrate against \(s t^{s-1}\,dt\).

Write \(\|B\|_{S_s}^s\) for the sum of the \(s\)-th powers of the singular
values. We have
\[
                    \E\|G\|_{S_s}^s\le C_s n .
\]
For \(s\ge1\) split \(G\) into block diagonals \(G^{(l)}\) indexed by
\(l=i-j\). The blocks on one diagonal have disjoint input and output
sites, so \(\E\|G^{(l)}\|_{S_s}^s\le C_s n e^{-c_s|l|}\).
Minkowski's inequality in \(L^s(S_s)\) gives the assertion. For
\(0<s<1\), concavity applied to the diagonal of \(GG^*\) in an
orthonormal basis gives
\[
 \|G\|_{S_s}^s\le\sum_a\left(\sum_b|G_{ab}|^2\right)^{s/2}
                    \le\sum_{a,b}|G_{ab}|^s,
\]
where \(a,b\) now index individual entries. Sum the same block bounds.

Finally, for any complex \(\xi\),
\[
 \log|1+\xi|\le
 \Real\sum_{j=1}^{\lfloor s\rfloor}\frac{(-1)^{j-1}}j\,\xi^j
       +C_s|\xi|^s ,
\]
by Taylor expansion near zero and a direct bound elsewhere. Apply this
to the eigenvalues of \(B=GV(z)\). Their absolute \(s\)-th powers sum to
at most \(\|B\|_{S_s}^s\) by Weyl's majorization inequality. To see this
directly, products of the \(j\) largest eigenvalue moduli are bounded by
products of the \(j\) largest singular values, by exterior powers.
Dividing by \(t^j\), taking logs and maximizing over \(j\) including zero
compares the sums of \(\log^+(\cdot/t)\). Integration against
\(s^2 t^{s-1}\,dt\) yields the desired inequality.
The sums of the polynomial terms are real parts of traces of powers
of \(GV(z)\), holomorphic before taking real parts and vanishing at
zero. Their averages on \(|z|=h\) vanish for each realization. Averaging
first on the circle, then taking expectation, we get
\[
 \E\int_0^{2\pi}\log\left|\frac{F_n(he^{i\theta})}{F_n(0)}\right|
                \frac{d\theta}{2\pi}
 \le C_s h^s \E\|G\|_{S_s}^s\le C_s n h^s .
\]
Here we used \(\|GV\|_{S_s}\le\|V\|\|G\|_{S_s}\) and the integrability
of the boundary logarithms established at the start.

Divide by \(n\) and let \(n\) tend to infinity. Normalized expected
logarithms converge pointwise to \(\Lambda\) and are uniformly bounded
on compact parameter disks by the first estimate and finite support.
Thus the mean of \(\Lambda\) on the circle exceeds its central value by
at most \(C_s h^s\). The exponent is subharmonic, also directly from
the decreasing dyadic subsequence of normalized expected log norms,
which are subharmonic and nonnegative. Jensen's formula at radius
\(2h\) proves the proposition.
\end{proof}

\subsection{A linear disk bound for square-integrable stationary densities}

At the exponent one, integrating the individual negative moments loses
the endpoint. We obtain a linear estimate by keeping the logarithm of
the determinant and using the unitary action on square roots of densities.

\begin{proposition}\label{pr:critical}
In the setting of Proposition~\ref{pr:green}, suppose that the matrices
at zero have no common invariant projective probability and that
\(\pi_+=f\,dm,\ \pi_-=g\,dm\), where \(m=d\theta/\pi\) is normalized
angular measure on the projective line and \(f,g\in L^2(m)\). Then
\[
 \left(\frac1{2\pi}\Delta\Lambda\right)(B(0,h))=O(h).
\]
The assumptions on the stationary densities are pointwise in the
parameter. The negative moment assumption \eqref{eq:negative} may be
omitted here.
\end{proposition}

\begin{proof}
For \(A\in\SL(2,\R)\) and a unit representative \(v\), let
\[
  U_A f([v])=\|A^{-1}v\|^{-1}f([A^{-1}v]),\qquad
  P=\E U_{A_1(0)} .
\]
The angular Jacobian of \(v\mapsto[A^{-1}v]\) is
\(\|A^{-1}v\|^{-2}\). Hence \(U\) is a unitary representation and
\(|U_A u|^2\,dm=A_*(|u|^2\,dm)\). We claim that
\(\|P^k\|_{2\to2}\le Ce^{-ck}\). Otherwise the contraction \(P\)
has spectral radius one. For some \(|\xi|=1\) in its spectrum there
are unit vectors \(u_j\) with \((P-\xi I)u_j\to0\). Indeed, approach
\(\xi\) radially from outside the closed disk and normalize images of
near-maximizers for the resolvent, whose norm tends to infinity.
Consequently
\[
 \E\|U_{A_1(0)}u_j-\xi u_j\|_2^2
     =2-2\Real\langle Pu_j,\xi u_j\rangle\longrightarrow0.
\]
Each generator thus moves \(|u_j|^2\,dm\) by a quantity tending to zero
in total variation, by Cauchy--Schwarz. Any weak limit along a
subsequence would be a common invariant probability. This proves the
claim by the spectral radius formula.

Let \(\mathcal M\) denote the centered Hardy--Littlewood maximal
operator on the projective circle, including the whole circle among
the averaging sets. For fixed \(M=M_k\) and \(x\), the probability
over \(y\) of \(|\det(Mx,y)|\le h\) is bounded by
\[
  C h\,\|Mx\|^{-1}\mathcal M g([Mx]).
\]
This holds for every \(h>0\). Changing variables to \([v]=[Mx]\)
and using \(\|Mx\|^{-1}=\|M^{-1}v\|\) gives
\[
 \Pr\{H_k\ge h^{-1}\}
   \le C h\int (P^k f)\,\mathcal M g\,dm
   \le C' h e^{-ck}\|f\|_2\|g\|_2
\]
by the \(L^2\) maximal inequality.

Use \(F_n,G,V\) from the proof of Proposition~\ref{pr:green}. The ball
bounds there follow from Cauchy--Schwarz with exponent \(1/2\). Write
\(\langle\cdot\rangle_h\) for averaging on \(|z|=h\). Since \(V\)
has mean zero and norm at most \(Ch\), concavity of \(\log\det\) on
positive definite matrices gives
\begin{align*}
 2\left\langle \log|F_n(z)/F_n(0)|\right\rangle_h
 &\le \log\det\left\langle (I+GV)(I+GV)^*\right\rangle_h\\
 &\le \log\det(I+C h^2 GG^*)\\
 &\le 2\sum_{i=0}^n\sum_{j=1}^n
             \log(1+C h^2\|G_{ij}\|^2).
\end{align*}
The first inequality follows also by adding a positive scalar times
the identity and passing to the limit. For the last one use Hadamard's
inequality and \(1+\sum b_j\le\prod(1+b_j)\) for \(b_j\ge0\), with at
most two rows at each site. For \(k=|i-j|\), the tail estimate gives
\[
 \E\log(1+C h^2 H_k^2)
 \le C' e^{-ck}\int_0^\infty
              \frac{2C h^2 t}{1+C h^2 t^2}\,\frac{dt}{t}
 \le C'' h e^{-ck}.
\]
Summation gives an expected log increment \(O(nh)\). Divide by \(n\)
and apply Jensen's formula as in Proposition~\ref{pr:green}.
\end{proof}

Consequently the singular part of the restriction of the Riesz measure
to a real parameter interval is carried by the set where at least one
stationary law fails to have a square-integrable density, provided that
the action has no common invariant probability throughout the interval.
Indeed, the differentiation theorem for measures gives infinite upper
linear density almost everywhere for that singular part. For the reduced
law on \(X,Y\), conjugation by \(\operatorname{diag}(1,-1)\) sends each
matrix to its inverse. Thus it suffices to test the forward law.

\section{Exact local dimension at the triangle group parameters}\label{sec:triangle}

Set \(\psi_*=\pi/m\) with \(m\ge7\) and use \(r_*,t_*\) as in
Theorem~\ref{th:pressure}. At this angle we can sum over all ways to reach a
given projective matrix, including different words which agree only at the
chosen parameter. This is important in obtaining the same exponent in both
directions.

At \(r_*\) take the random walk on the group \(\Gamma_m\) of projective
matrices generated by \(X,Y^{-1}\), with the two original probabilities
\(1/2,1/2\). On the hyperbolic plane of curvature \(-1\) take the base point
\(o\) fixed by \(\mathrm{PSO}(2)\). Write
\[
   l(g)=d_{\mathbb H}(o,go)=2\log\|g\|,\qquad
   G(g)=\sum_{k\ge0}\Pr\{g_1\cdots g_k=g\},
\]
using either determinant-one lift for the norm. For a sufficiently large fixed width \(D\) put
\[
   S_T=\{g\in\Gamma_m:|l(g)-T|\le D\},\qquad
   H_T=\sum_{g\in S_T}G(g)G(g^{-1}).
\]
This is a product of forward and reverse Green functions. Related uses of
Green function growth in harmonic measure are developed by Tanaka
\cite{Tanaka}. The metric here is the displacement in the hyperbolic plane,
and the quantity to be estimated is a local mass in the complex parameter
plane.

\begin{theorem}\label{th:triangle}
The limit \(\beta_m=\lim_{T\to\infty}-T^{-1}\log H_T\) exists in
\((0,\infty)\), independently of the sufficiently large width. At both
\(t_*=-e^{\pm2\ii\pi/m}\) one has
\[
       \nu(B(t_*,h))=h^{\beta_m+o(1)},\qquad
       \mu_L(I_h(t_*))=h^{\beta_m+o(1)} .
\]

The same estimate holds almost surely for the lower and upper limits as
\(N\to\infty\) of \(n_N(I_h(t_*))/N\), also for the simple crossing counts
\(n_N^+\) and \(n_N^-\) separately. The collision probability of the two
independent stationary directions of the forward and inverse laws at \(r_*\)
is \(h^{\beta_m+o(1)}\).
\end{theorem}

\subsection{Orbit geometry and the exponent}

The group \(\Gamma_m\) is the orientation-preserving hyperbolic triangle group
of type \((2,3,m)\). We recall the trace argument to specify the embedding,
since different embeddings of the same abstract group can have different orbit
geometry. Compare also \cite[Section 3, especially Proposition 3.3]{FK}. The
two elements \(-J=XY^{-1}X\) and \(XY^{-1}\) have traces zero and one. The
inverse of the second times the first is \(X\) with trace \(2\cos(\pi/m)\).
The products of reflections in consecutive sides at the first two vertices of
the triangle with angles \(\pi/2,\pi/3,\pi/m\) have the same three traces
after choosing the lifts and orientations. Indeed the common-side reflection
cancels in the third product, a rotation at the last vertex. The traces
determine the pair up to conjugacy by the eigenbasis argument of
Section~\ref{sec:excess}. Both pairs are irreducible. For the triangle this
follows from the distinct centers of the rotations. A complex intertwiner can
be made real by scalar multiplication, since its conjugate is proportional to
it. The classical hyperbolic triangle tessellation theorem now identifies the
group and gives a compact fundamental polygon. The original positive
generators generate the whole group as a semigroup.

We use three elementary consequences. The orbit of \(o\) is a net with bounded
covering radius \(D_0\), the number of group elements in an orbit disk of
radius \(r\) is at most \(C e^r\), and points of the orbit a bounded distance
apart have group labels differing on the right by an element of a fixed finite
set. These follow from the compact polygon, properness and hyperbolic area
growth. The finite stabilizer of \(o\) is included in the counts.

By \eqref{eq:block}, a \(k\)-step product has displacement at least \(c k\)
except with probability \(C e^{-c k}\), for some \(c>0\), for both walks. Thus
\(G(1)<\infty\) and the hitting probability at \(g\) from the identity is
\(G(g)/G(1)\). The Markov property gives
\[
 G(gh)\ge G(g)G(h)/G(1).
\]
Discretizing a geodesic by orbit points, each bounded step can be traversed
with a fixed positive probability in bounded time. It follows that \(G(g)\ge
e^{-C(1+l(g))}\), and a change by a left or right factor of displacement \(r\)
changes \(G\) by a ratio between \(e^{-C(1+r)}\) and \(e^{C(1+r)}\). The same
holds for the inverse walk, with Green function \(G(g^{-1})\).

Use \(D>D_0+2\). Any bounded enlargement of the annulus changes \(H_T\) by at
most a constant factor. Move each orbit point radially along its ray to
distance \(T\), then to a nearest orbit point. The move has bounded length and
bounded multiplicity. We claim that, for large integers \(T,U\),
\[
                  H_{T+U}\ge c H_T H_U .
\]
For each \(g\in S_T,\ h\in S_U\) choose \(b\in\{1,J\}\) so \(\|g b
h\|\ge\|g\|\|h\|/\sqrt2\). Indeed one of two orthogonal images of a top output
vector of \(h\) has projection of modulus at least \(1/\sqrt2\) onto a top
input line of \(g\). Then \(g b h\) lies in a bounded enlargement of
\(S_{T+U}\). The map to \(g b h\) has bounded multiplicity. The point \(go\)
lies within bounded distance of the point at depth \(T\) on the geodesic to
\(g b h o\), since the triangle inequality here has bounded excess.

For example, apply the hyperbolic cosine rule to the triangle at \(o\) to
obtain an angle \(O(e^{-T})\). There are only boundedly many such \(g\), and
then \(b\) and the product determine \(h\). Applying the Green function
inequalities in both orders proves the claim.

Superadditivity up to a constant gives the limit defining \(\beta_m\), finite
by the orbit count and the Green lower bound. Nonintegral radii and different
fixed widths give the same limit by the radial comparison. In fact for \(1\le
E\le T/2\) the sum over \(|l(g)-T|\le E\) is at most \(e^{C(1+E)}H_T\), by the
same argument.

\subsection{Collisions on the ideal boundary}

Identify the ideal boundary with the real projective line. Up to the factor
two between visual angle and angle of lines, visual distances at \(o\) are
sine distances. Consider the right product \(U_k=g_1\cdots g_k\) acting on
\(o\). Its successive positions are a bounded distance apart. The angle at
\(o\) between successive positions of depth at least \(c k\) is \(O(e^{-ck})\)
by the cosine rule. The growth estimate and summation show almost sure
convergence to an ideal point with a stationary law. The direction of \(U_n
o\) for \(n\ge L T\) differs from this limit by at most \(e^{-2T}\) except on
an event of probability \(O(e^{-B T})\), where \(B\) is any prescribed
constant and \(L\) is sufficiently large. On the same event of high
probability all such depths exceed \(2T\).

The analogous assertions hold for the inverse law. Both stationary measures
have some positive Frostman exponent. Indeed \eqref{eq:block} and the
deterministic bound on inverse norms imply \eqref{eq:negative} for both laws
by choosing a small power. The projective angular derivative is \(\|g
v\|^{-2}\) at a unit vector \(v\). Thus for some fixed block length and
sufficiently small \(\alpha>0\) the mean \(\alpha\)-th powers of the
derivatives of inverse blocks are uniformly below \(1/2\).

For small angular intervals of radius \(h\), the mean \(\alpha\)-th power of
the enclosing radius of their preimages is at most \(3h^\alpha/4\), by
continuity and finite support. The block Markov operator therefore preserves
an upper bound \(C h^\alpha\) on interval masses, taking \(C\) sufficiently
large at the remaining radii. Start with uniform angle and average the
iterates, including the finitely many residues modulo the block length. This
gives a stationary probability with the asserted bound. Uniqueness follows
directly from \eqref{eq:block}, by applying the same random product to two
independent fixed input lines and using preservation of their determinant.
Hence these are the boundary laws \(\pi_\pm\) just constructed.

For \(g\in S_T\) write \(\theta_g\) for the ideal endpoint of the ray from
\(o\) through \(go\). For all large \(T\), with a sufficiently large fixed
\(d_0\),
\begin{equation}\label{eq:shadow}
  c G(g)\le\pi_+(B(\theta_g,d_0 e^{-T}))
                      \le T^C G(g).
\end{equation}
The same bounds hold for \(\pi_-\) with \(G(g^{-1})\), and for any larger
fixed aperture after adjusting constants. For the lower bound, first hit \(g\)
and use independence of the future. The endpoint of the future before applying
\(g\) stays away from the contracted input line with uniformly positive
probability. Its image is then within \(O(\|g\|^{-2})\) of the most expanded
output direction, which is \(\theta_g\) by the singular value decomposition.

For the upper bound use an integer \(n=\lceil L T\rceil\) as above, with \(B\)
larger than the constant in the exponential lower bound for \(G(g)\). If the
limit belongs to the specified interval, except on the exceptional event above
the geodesic \([o,U_n o]\) passes within bounded distance of \(go\) at depth
\(T\). A geodesic side of a hyperbolic polygon with \(n+1\) sides is within
\(O(\log(n+1))\) of the other sides, by bisecting the chain recursively and
using uniform thinness of triangles.

As the steps have bounded length, some \(U_i o\) is within \(O(\log T)\) of
\(go\). There are polynomially many possible labels there and each has hitting
probability at most \(T^C G(g)\). This proves \eqref{eq:shadow}.

The angular intervals of radius \(d_0 e^{-T}\) about \(\theta_g\) cover the
circle and have uniformly bounded multiplicity for sufficiently large \(d_0\).
Indeed the orbit is a net, and centers within this angular distance and within
bounded radial distance lie a bounded hyperbolic distance apart. For
independent \(\xi_\pm\) of laws \(\pi_\pm\) let
\(C_0(h)=\Pr\{d(\xi_+,\xi_-)\le h\}\).
Apply \eqref{eq:shadow} to these intervals. Summing products over coincident
intervals gives a lower bound up to multiplicity. Enlarging one interval by
\(e^{-T}\) gives an upper bound. Thus
\[
          c H_T\le C_0(2d_0 e^{-T}),\qquad
          C_0(e^{-T})\le T^C H_T .
\]
It follows that \(C_0(h)=h^{\beta_m+o(1)}\). In particular \(\beta_m>0\) by the Frostman bound.

Apply Proposition~\ref{pr:green} to the original generator matrices
\(X,Y^{-1}\) with complex parameter \(z=r-r_*\). By Section~\ref{sec:excess}
and Theorem~\ref{th:support}, the potential in this chart differs from the
normalized exponent only by a harmonic function. The chart is conformal.
Consequently for all \(0<s<\beta_m\),
\begin{equation}\label{eq:sharpupper}
                       \nu(B(t_*,h))=O_s(h^s).
\end{equation}

\subsection{Realizations with a controlled complex neighborhood}

A lower bound matching \eqref{eq:sharpupper} requires paths reaching each
prescribed group element. Their derivatives with respect to the parameter
could be large. We replace a path by short segments whose endpoints follow a
geodesic and whose total probability differs from the Green function by a
subexponential factor.

Fix a small \(\eta>0\). For each \(g\in S_T\) we claim that at some
deterministic length \(n_g=O_\eta(T)\), a product \(W\) of original positive
generators satisfies, with probability at least \(T^{-C_\eta}G(g)\),
\begin{equation}\label{eq:lift}
       W(r_*)=g \ \text{projectively},\qquad
       \sup_{|z|\le e^{-\eta T}}
          \|W(r_*+z)\|\le e^{T/2+\eta T}.
\end{equation}
Take a large fixed integer \(k\) to be chosen in terms of \(\eta\). Divide
\([o,go]\) into \(k\) equal parts. Restrict first to paths of length at most
\(C_1T\) ending at \(g\). These account for at least \(G(g)/2\), since beyond
that length the growth estimate makes the sum of probabilities less than
\(G(g)/2\) for large \(C_1\).

Such a path meets the \(k-1\) interior division points, in order, within
distance \(O_k(\log T)\). For the first point apply the polygon estimate used
for \eqref{eq:shadow}. From the resulting vertex repeat with the remaining
path and its geodesic chord. Corresponding points at equal fractions along two
geodesics sharing the final endpoint are at distance at most that of their
initial endpoints by convexity of hyperbolic distance. This gives the
assertion inductively, with only \(k-1\) errors of order \(\log T\). The
selected vertices are distinct and correctly ordered for large \(T\).

There are at most \(T^{C_k}\) possible lists of intermediate labels. For any
fixed list \(a_0=1,a_1,\ldots,a_k=g\), write \(b_j=a_{j-1}^{-1}a_j\). The
total Green weight of paths visiting this list in order is at most
\(\prod_jG(b_j)\), by summing over the lengths of the segments. Some list
therefore satisfies
\[
       \prod_jG(b_j)\ge T^{-C_k}G(g),\qquad
       l(b_j)\le T/k+O_k(\log T).
\]

For each \(b_j\) independently select a length at most \(C_2 T/k\) giving
probability at least \(G(b_j)/(C_3 T)\) to reach \(b_j\). The constants can be
fixed independently of \(k\), taking \(T\) sufficiently large depending on
\(k\), by the same growth bound and the Green lower bound. Concatenate these
independently sampled segments. In transfer order take the reversed input
order so the matrices multiply in the displayed order. On a fixed complex disk
the matrix of every possible segment and its first derivative on a smaller
disk have norm at most \(e^{C_4 T/k}\) by boundedness of the letters and
Cauchy's estimate. Choose \(k>2C_4/\eta\). On the disk in \eqref{eq:lift}, any
successful segment differs from its central value by at most \(e^{-\eta
T/2}\). At the center its norm is \(\exp(l(b_j)/2)\). Multiplying over the
fixed \(k\) proves \eqref{eq:lift}. This proof uses no assumption about
differentiating a word identity at the chosen parameter.

\subsection{Matching the two Green weights}

For each \(g\in S_T\) we will sample positive words realizing \(g\) and
\(g^{-1}\) independently. As their derivatives need not match, there is a
potential difficulty in prescribing the sign of the crossing. To control the
angular derivatives of both arms we follow a geodesic for a short part
adjacent to the central word.

Here is the modification of \eqref{eq:lift}. Write \(L=\epsilon T\) with
\(\epsilon>0\) fixed and \(\eta<\epsilon/20\). For the incoming arm factor
\(g=b h\), using a nearest orbit point \(bo\) at depth \(L\) along \([o,go]\).
Thus \(l(b)=L+O(1)\) and \(l(h)=T-L+O(1)\). Use \eqref{eq:lift} for \(h\),
with the smaller scale \(l(h)\) in place of \(T\) and, say, \(\eta/3\) in
place of \(\eta\). We have \(G(h)\ge e^{-C(1+L)}G(g)\). Realize \(b\) by one
deterministic path, choosing nearby orbit points on the geodesic at successive
unit distances and joining them by positive words of bounded length. This
prescription costs at most another exponential factor \(e^{-C(1+L)}\). Use the
product convention in \eqref{eq:lift}, so the deterministic factors act last
on a column.

For the other arm do the same for \(g\) in the inverse law. Its Green weight
is \(G(g^{-1})\). Reverse and invert this product to get an outgoing positive
transfer with the required distribution. Write \(A\) and \(B\) for the
incoming and outgoing transfers, respectively. Then \(A\) and \(B^{-1}\) both
equal \(g\) projectively at \(r_*\). With a common fixed unit vector \(v\)
maximizing \(\|g v\|\), we claim the two angular derivatives of \(A
v,B^{-1}v\) are bounded independently of \(T,\epsilon,\eta,g\) for
sufficiently large \(T\).

To verify this, consider one inward product \(b h\). For the random factor
representing \(h\), the derivative of its matrix is bounded by
\(e^{l(h)/2+2\eta T}\) at \(r_*\) by Cauchy's estimate. The contribution of
this derivative to the angle of \(b h v\) is bounded by
\[
 \frac{\|h v\|\,\|h'v\|}{\|g v\|^2}
              \le C e^{-L+2\eta T},
\]
since \(b\) has determinant one. For a deterministic step after a prefix of
depth \(j+O(1)\) in \(b\), the norm of the remaining product on the right,
including \(h\), is at most \(C e^{(T-j)/2}\). This follows from the distance
of that prefix to \(go\). The prefix drops out of the determinant for the
angle derivative. Thus the step contributes at most \(C e^{-j}\), and there
are boundedly many steps per unit depth. Summation proves the claim.

The same modification preserves the complex estimate in \eqref{eq:lift}. Any
segment of the prescribed path between depths \(j\) and \(k\) has central norm
at most \(C e^{(k-j)/2}\), since both points are within bounded distance of
the geodesic. For complex \(z\), expand the product by choosing at each
position either the central letter or its difference of norm \(O(|z|)\).
Bounding each remaining consecutive segment by the preceding estimate gives
\[
             \|b(r_*+z)\|\le C e^{L/2}(1+C|z|)^{C(1+L)} .
\]
Here the exponents for disjoint unperturbed segments sum to at most \(L/2\) up
to a bounded cost per chosen difference. Combining this with the bound on
\(h\) proves \eqref{eq:lift} for the full arm on the disk indicated there.
Each arm thus has a realization at a fixed length \(O_{\epsilon,\eta}(T)\), at
probability at least \(T^{-C_{\epsilon,\eta}} e^{-C L}\) times its Green
weight. The coefficient of \(L\) in the exponential is independent of
\(\epsilon,\eta\).

For the central word use \(C=X^{km}\) or \(Y^{km}\), up to constant signs,
with fixed positive realizations. Both act by the identity projectively at
\(r_*\). The matching angle
\[
       f=\arg(C A v)-\arg(B^{-1}v)
\]
vanishes modulo \(\pi\) there. The contributions from \(C\) to its derivative
have opposite signs and magnitudes at least \(c_m k\), by the computation in
Section~\ref{sec:pressure}. Fix \(k\) large enough to dominate the two arm
bounds by at least one. We therefore have a transverse match of either
prescribed sign.

For each sign group the events by the two arm lengths. There are
\(O_{\epsilon,\eta}(T^2)\) groups. Within each group different \(g\)'s give
disjoint events, so for a fixed pair of lengths we obtain a family of initial
configurations of probability at least
\[
                  T^{-C_{\epsilon,\eta}}e^{-C\epsilon T}H_T.
\]

We give details of the extension since the complex disk in \eqref{eq:lift} now
shrinks with \(T\). Use the same schedules and the original positive law as in
Section~\ref{sec:pressure}, starting at artificial length \(T\) with growth
function
\[
             \mathcal G(t)=T/2+\lambda(t-T).
\]
Take \(\eta,\tau\) small relative to \(\min(1/2,\lambda)\) and to the fixed
letter bound as in Proposition~\ref{prop:local}. At \(r_*\) both inward
vectors have length \(e^{T/2+O(1)}\). By \eqref{eq:lift} the bounds
\eqref{eq:arms} start with \(\mathcal G(T)=T/2\) on the disk of radius
\(e^{-\eta T}\). Every later independent block can still be tested on the
fixed disk in \eqref{eq:block}. For the normalized vector comparisons at stage
\(t\ge T\), we take the Cauchy estimate only on the initial disk. Its extra
factor \(O(e^{\eta T})\) changes the variation on radius \(e^{-40\eta t}\) to
\(O(e^{-33\eta t})\), since the normalized vectors have supremum \(e^{6\eta
t}\). All comparisons of analytic slopes and of the closing equation on the
smaller disks therefore retain the same bounds. As in
Section~\ref{sec:pressure}, vector lengths need only be controlled outside the
initial word. In \eqref{eq:partial} the possible extra derivative factor
\(O(e^{\eta T})\) is harmless.

All assertions are uniform over this family. In particular the sum of the
displacements, including closure, is at most \(e^{-T+40\eta T}\) for large
\(T\), so all tests take place in the inner half of the initial disk.
Conditional failure probabilities sum to less than \(1/2\) for large \(T\),
and the multiplicity of counting the same closed trajectory is \(O_\eta(T)\).
Apply the ergodic argument of Proposition~\ref{prop:local} at every
sufficiently large integer \(T\). For either sign, almost surely
\[
   \liminf_{N\to\infty}
    \frac{n_N^\pm(I_{\exp(-T+41\eta T)}(t_*))}{N}
                        \ge T^{-C_{\epsilon,\eta}} e^{-C\epsilon T} H_T .
\]
We used the extra \(e^{\eta T}\) to cover the fixed change of coordinates. The
statement holds simultaneously for sequences \(\epsilon\downarrow0\),
\(\eta=\epsilon/40\) and all integers \(m\ge7\). Adjacent integer \(T\)'s give
comparable radii. Weak convergence and absence of atoms at the arc endpoints
bound the upper limits of sample proportions by the limiting arc mass. The
lower estimate just obtained and the upper bound \eqref{eq:sharpupper}, with a
constant enlargement of disks if needed, prove all the claims of
Theorem~\ref{th:triangle}.

\section{Local dimensions approaching the center of the left arc}\label{sec:degenerate}

At \(-1\) the measure decays faster than every power of the radius. We now
determine the limiting local dimension along the triangle parameters
approaching that point. The main issue is the difference between labeled words
and group elements. They give distinct exponents, but the difference is
exponentially small in the order of the elliptic generator.

\begin{theorem}\label{th:degenerate}
For \(r\) sufficiently close to \(1\) in \((0,1]\), let \(s_c(r)\) be the
unique positive solution of
\[
                  pq\,\mathcal R_{s_c(r)}(r)=1 .
\]
Write \(s_0=s_c(1)\) and \(r_m=\sqrt{1-4\sin^2(\pi/m)}\). Then
\[
        \tfrac12<s_0<\tfrac{11}{12},\qquad
        e^{-C m}\le s_c(r_m)-\beta_m\le e^{-c m}
\]
for some \(C>c>0\) and all sufficiently large \(m\). For each \(N\ge1\) there
are constants \(B_1,\ldots,B_N\), with \(B_1>0\), such that
\begin{equation}\label{eq:pressurejets}
     \beta_m=s_0+\sum_{j=1}^N B_j m^{-2j}+O_N(m^{-2N-2}).
\end{equation}
\end{theorem}

\subsection{Uniform estimates for the pressure}

Use \(Z_n(s,r)=\sum_{|W|=n}\|W(r)\|^{2s}\). For \(r\) close to one, uniformly
for \(1/2\le s\le1\),
\begin{equation}\label{eq:quasi}
       \mathcal R_s(r)^n\le Z_n(s,r)\le C\mathcal R_s(r)^n.
\end{equation}
At \(r=1\) the four matrices \(X^2,XY,YX,Y^2\) span all two-by-two real
matrices. Indeed, at this point \(X,Y\) are the upper and lower shears with
off-diagonal entry one, so this follows by subtraction. Thus for any real unit
vectors \(u,v\) some two-letter word \(D\) has \(|u^{\mathsf T} Dv|\ge c>0\),
uniformly near \(r=1\) by compactness. Taking singular vectors shows that for
any two products \(U,V\) we can insert such a word with \(\|UDV\|\ge
c\|U\|\|V\|\). Hence \(Z_{n+k+2}\ge c'Z_n Z_k\). Iteration and the defining
limit give the upper bound of \eqref{eq:quasi}, and submultiplicativity gives
the lower bound.

It follows that \(\log\mathcal R_s(r)\) is continuous in both variables, as a
uniform limit. It is convex and nondecreasing in \(s\), with Lipschitz
constant at most \(2K(1)\). At \(s=1/2\) we have \(pq\,\mathcal
R_s\le2pq\,e^{K(1)}<1\), and at \(s=11/12\) we have a strict inequality in the
other direction by Section~\ref{sec:pressure}. This proves existence,
uniqueness and continuity of \(s_c(r)\), as well as the claimed bounds on
\(s_0\). In a neighborhood of the crossing the slopes of the secants in \(s\)
are bounded below by a positive constant, uniformly as \(r\to1\).

\subsection{Return weights for the reduced law}

Write \(a=-J,\ y=XY^{-1}\) in the projective group, so that \(X=y^{-1}a,\
Y=ya\). Use the reduced walk on the letters \(X,Y\) with probabilities
\(p,q\), and let \(\widehat G\) be its Green function at \(r_m\). For each
fixed \(m\),
\begin{equation}\label{eq:greenequiv}
                   \widehat G(g)\asymp_m G(g).
\end{equation}
Indeed, in the original walk first reduce in the abstract free product of
cyclic groups of orders two and three. At a time when the reduced word has
\(k\) order-three syllables its image in \(\Gamma_m\) is \(a^i W a^j\) for
\(i,j\in\{0,1\}\), where \(W\) records the \(k\) signs as letters \(X,Y\).
Conditionally on the past, the next step appends a syllable and never returns
to level \(k\) with probability \(\rho\) for \(k>0\) and \(2\rho\) at zero, by
Section 6. Such a departure occurs once per level, and at departure \(W\) is
the length-\(k\) prefix of the permanent independent word. Consequently the
expected number of visits with recorded word of value \(g\), summed over all
levels, lies between \(\widehat G(g)/(2\rho)\) and \(\widehat G(g)/\rho\).
Passing between recorded and actual values costs at most a sum over four left
and right factors. Both walks generate \(\Gamma_m\) as a semigroup, since
\(X^m=Y^m=1\) projectively. In particular the factors \(a\) can be inserted
with bounded cost in either walk, proving \eqref{eq:greenequiv}.

By Theorem~\ref{th:triangle}, grouping in bounded annuli shows that
\(\beta_m\) is the abscissa of convergence, with convergence for
\(s<\beta_m\), of
\begin{equation}\label{eq:return}
 \sum_{g\in\Gamma_m}\widehat G(g)\widehat G(g^{-1})\|g\|^{2s}
   =\sum_{n\ge0}\ \sum_{UV=1,\ |U|+|V|=n}
             \Pr(U)\Pr(V)\|U\|^s\|V\|^s .
\end{equation}
Here \(U,V\) are labeled words, the identity is projective and
\(\|U^{-1}\|=\|U\|\). The split into two factors will be useful when
rearranging the word.

First we show strict divergence below the labeled pressure threshold. Since
\(g^{-1}=a g^{\mathsf T}a\) projectively, we can replace the factor \(\widehat
G(g^{-1})\) by \(\widehat G(g^{\mathsf T})\) up to constants depending on
\(m\). Expand the first Green function as a sum over \(W\). The transpose word
has reversed order and exchanged letters. Choose a most frequent letter in
\(W^{\mathsf T}\). After each occurrence, independently choose whether to
insert \(m\) copies of the other letter. For fixed \(W\) the resulting words
are distinct, since the lengths of the gaps following the chosen letter
recover the choices. They all represent \(g^{\mathsf T}\). Therefore the
series is bounded below up to a positive factor by
\[
         \sum_{n\ge0}(pq)^n(1+q^m)^{n/2} Z_n(s,r_m).
\]
Using \eqref{eq:quasi} and the uniform Lipschitz bound for the log pressure,
this diverges already at \(s=s_c(r_m)-c_1 q^m\) for some \(c_1>0\).

\subsection{Closed paths in the trivalent tessellation}

We prove the opposite estimate for \eqref{eq:return}. The triangle
tessellation gives a regular tiling by \(m\)-gons, three meeting at a vertex.
Choose the base vertex fixed by \(y\) and the incident edge with midpoint
fixed by \(a\). With this oriented edge as reference, right multiplication by
\(y^{\pm1}a\) chooses one of the other two edges and moves to its far end,
with the reference edge now pointing back. Thus a word in \(X,Y\) describes a
path without immediate reversals. The two letters are the two possible turns.
A word with value one is a closed path.

A simple cycle of length \(l\) bounds \(F\) faces. If it has \(j\) concave
vertices, its interior angles are \(2\pi/3\) at \(l-j\) vertices and
\(4\pi/3\) at the others. The area formula gives
\[
         l-2j=6+(m-6)F,\qquad l\le mF .
\]
In particular \(l\ge m\) and \(j\le 3l/m\). Thus most of the turns on a simple
cycle have the same sign.

For a nonempty closed path keep the given linear order of its edges. Delete
the simple cycle ending at the first repeated vertex. If this creates an
immediate reversal, cancel the largest pair of mutually reversed paths on
either side of the deletion. What remains is again a closed path, with no
immediate reversal in its linear order. Repeat to exhaustion. Let \(b\) be the
number of cycles removed and \(L\) their total length, so \(mb\le L\).

We record the resulting pieces in the \emph{original} order of the \(n\)
letters. There is a partition into \(d\le C_0 b\) intervals, also cut at the
split between \(U\) and \(V\), with the following properties.
\begin{itemize}
\item Some intervals, of total length \(L\), belong to the simple cycles.
Within each of these intervals all letters agree with a chosen sign except for
a total of at most \(3L/m+d\) exceptions over all such intervals.
\item The other intervals are paired without crossings. The two intervals in
each pair have equal lengths and trace mutually reversed paths. Omitting the
first letter of each, their remaining words are transposes of one another.
\end{itemize}
Indeed, a deletion takes out at most three consecutive pieces in the current
path. When a piece meets a gap from an earlier deletion, split it there. The
total number of extra cuts is at most \(b\), since each deletion creates at
most one new adjacency and an adjacency can be consumed only once. Make the
cut between \(U,V\) and mirror all cuts on the paired paths. This still gives
at most a constant times \(b\) pieces. A previously deleted pair lies in a gap
between surviving edges or beyond the ends of the surviving path. Hence the
pairing is noncrossing. Interior turns are unchanged on every interval.
Reversal exchanges left and right and reverses their order, proving the
transpose assertion. The first letter of a cycle interval accounts for its one
possible additional exception.

Use submultiplicativity separately in \(U,V\), so each interval pays its norm
to power \(s\). Fix \(1/2\le s\le1\) and put
\[
                     \omega=\sqrt{pq\,\mathcal R_s(r_m)}.
\]
For a pair of intervals each of length \(k\), summing the product of their
probabilities and norm costs gives at most
\[
             C (pq)^{k-1}Z_{k-1}(s,r_m)\le C'\omega^{2k}.
\]
Here the two initial letters cost a bounded factor. For the cycle intervals
choose their signs. The number of choices of exceptions is at most \(\exp(C
L\log m/m)\), by the binomial bound since \(d\le C_0L/m\). The probability of
the specified cycle letters is at most \(p^L\). Their norm cost is at most
\(\exp(C L\log m/m)\) as well. Indeed each power \(X^j,Y^j\) has norm at most
\(1+Cj\) uniformly in \(m\), by the sine formula in
Section~\ref{sec:pressure}. There are \(O(L/m)\) constant runs across these
intervals, so the bound follows by concavity of \(\log(1+Cj)\).

Since \(\omega\ge\sqrt{2pq}>p\), for large \(m\) the entire contribution of a
fixed partition and prescribed pairing is bounded by
\[
                C^d \omega^n e^{-c L}
                  \le C^d\omega^n e^{-c' m d}.
\]
There are at most \(\binom nd C^d\) choices of partition, types, signs and
pairing, since a noncrossing matching is encoded by opening and closing
parentheses. Thus, summing all splits, the term of length \(n\) in
\eqref{eq:return} is at most
\[
              (n+1)\omega^n(1+C e^{-c'm})^n .
\]
The positive secant bound for the log pressure near the crossing now gives
convergence at \(s=s_c(r_m)-e^{-c''m}\) for any sufficiently small fixed
\(c''>0\). This proves both exponential estimates of
Theorem~\ref{th:degenerate}.

\subsection{The pressure crossing at the parabolic parameter}

We now calculate the variation of the crossing to every algebraic order.
Put \(R=(pq)^{-1}\). The issue in expanding the pressure is that the positive quadrant is
invariant at \(r=1\), while for \(r<1\) a long power of a single letter
can leave it. We show that the dual eigenprobability outside this quadrant
is exponentially small, and solve the coefficient equations on the
quadrant itself.

For \(A=X(r),Y(r)\) and \(v_\theta=(\cos\theta,\sin\theta)^{\mathsf T}\)
write \(w_A(\theta)=\|A v_\theta\|\) and
\(\tau_A(\theta)=\arg(A v_\theta)\) modulo \(\pi\). Define
\[
  T_{r,s}f(\theta)=\sum_A w_A(\theta)^{2s}f(\tau_A(\theta)).
\]
Fix \((r,s)\) near \((1,s_0)\), with \(1/2<s<1\). On the projective
circle take an eigenprobability \(\omega_{r,s}\) of \(T_{r,s}^*\),
using the Schauder fixed point theorem on probabilities after dividing
the image by its mass. Its eigenvalue is \(\mathcal R_s(r)\). Indeed,
the measure has support on at least two points since there is no common invariant
line. The integral of \(|\langle v,v_\theta\rangle|^{2s}\) against the
measure has a positive minimum over unit \(v\). Thus integrating
\(T_{r,s}^n1\) gives the sum of \(\|W\|^{2s}\) over words of length \(n\)
up to fixed multiplicative constants, by projecting onto a most expanded
input line for each \(W\).

The homogeneous function
\[
 F_{r,s}(v)=\int|\langle v,v_\theta\rangle|^{2s}
                         \,d\omega_{r,s}(\theta)
\]
restricted to unit vectors is a positive right eigenfunction with the
same eigenvalue, since transposition exchanges the two letters. These
functions are uniformly bounded above and away from zero near
\((1,s_0)\). In fact every subsequential weak limit of the probabilities
at the base point satisfies the dual equation there, with eigenvalue
necessarily \(R\) by the same argument. No such limit is a point mass.

Here \(a=(1+r)/2,\ b=(1-r)/2\) as in Section~\ref{sec:excess}. Let
\(I=[0,\pi/2]\). For \(r<1\) close to one and \(s\) close to \(s_0\),
we claim that
\begin{equation}\label{eq:escapequadrant}
 \omega_{r,s}(I^c)\le C\exp\big(-c/\sqrt{1-r}\big).
\end{equation}
Indeed the Markov operator
\[
 f\longmapsto
 \frac{T_{r,s}(F_{r,s}f)}{\mathcal R_s(r) F_{r,s}}
\]
has stationary probability proportional to \(F_{r,s}\,\omega_{r,s}\),
and its transition probabilities are uniformly bounded below. From every
line there is a uniformly positive probability of entering a fixed compact
subinterval \(I'\) of the interior of \(I\) within a bounded number of
steps. At \(r=1\), powers of \(X\) send each individual line to the
horizontal line in the limit, and \(Y\) sends that line into the interior.
The assertion follows by continuity and a finite cover.

Starting in \(I'\), every sequence of at most \(c_0/\sqrt{1-r}\) letters
stays in \(I\), for some fixed \(c_0>0\). To see this use increasing
angular lifts with \(\tau_X(\theta)<\theta<\tau_Y(\theta)\). The two
extreme paths of length \(j\) use only \(X\) or only \(Y\). For
\(j\psi\le\pi/4\) the formula
\[
 X^j=\begin{pmatrix}
 \cos(j\psi)& a\sin(j\psi)/\sin\psi\\
 -b\sin(j\psi)/\sin\psi&\cos(j\psi)
 \end{pmatrix},\qquad Y^j=(X^j)^{\mathsf T}
\]
keeps both paths inside \(I\), since \(b/\sin\psi=O(\sqrt{1-r})\)
and the starting coordinates are bounded below. Here
\(\psi\asymp\sqrt{1-r}\). Under the stationary law, being outside
\(I\) thus requires avoiding \(I'\) throughout the preceding
\(\lfloor c_0/\sqrt{1-r}\rfloor\) steps. Iterating the uniform entrance
bound proves \eqref{eq:escapequadrant}. At \(r=1\) the same argument,
with \(I\) invariant, gives \(\omega_{1,s_0}(I)=1\).

Set \(T=T_{1,s_0}\) on \(I\), \(F=F_{1,s_0}|_I\) and
\(\omega=\omega_{1,s_0}\). We explain why \(F\) is smooth up to the
endpoints and
\[
 (R-T)u=f,\qquad \int u\,d\omega=0
\]
has a unique smooth solution for every smooth \(f\) of zero
\(\omega\)-mean. First \(F\in C^1(I)\) since \(2s_0>1\). The
eigenspace at \(R\) on \(C^1(I)\) is one-dimensional. For a real
eigenfunction \(u\), both the maximum and the minimum of \(u/F\)
are preserved along all paths starting at respective extrema, by the
Markov equation. Repeated application of \(X\) sends both to the
horizontal line, so the extreme values agree.

For \(u\in C^1(I)\), write \((Tu)'=D u'+E u\), where
\[
 Dv=\sum_A w_A^{2s_0-2}v\circ\tau_A,\qquad
 Eu=\sum_A (w_A^{2s_0})'u\circ\tau_A .
\]
Here \(\tau'_A=w_A^{-2}\le1\) on \(I\), so
\(\|D\|_{C^0\to C^0}\le2<R\). In the norm
\(|u(0)|+\|u'\|_\infty\), the operator
\(u\mapsto\int_0^\theta Du'(x)\,dx\) has norm at most two.
Its difference from \(T\) is compact by the compact inclusion of
\(C^1(I)\) in \(C^0(I)\) and the formula for \(E\). The Fredholm
alternative therefore gives codimension one for the range of \(R-T\),
which is exactly the hyperplane annihilated by \(\omega\).

For every \(k\ge0\), \(R-D\) is invertible on \(C^k(I)\) by the
Neumann series. In fact the leading term of the \(k\)-th derivative
of \(Dv\) has sup norm at most \(2\|v^{(k)}\|_\infty\), and the rest
is bounded by \(C_k\|v\|_{C^{k-1}}\) for \(k>0\). Induction gives
\(\|D^n\|_{C^k\to C^k}\le C_k(1+n)^k2^n\).
Thus \(u'=(R-D)^{-1}(Eu+f')\) gives smoothness by induction,
including for \(u=F,\ f=0\).

Put \(\delta=1-r\). For each \(N\) choose polynomials
\[
 s^{[N]}=s_0+\sum_{j=1}^N d_j\delta^j,\qquad
 F^{[N]}=F+\sum_{j=1}^N u_j\delta^j
\]
with smooth coefficient functions on \(I\) so that
\[
  (T_{1-\delta,s^{[N]}}-R)F^{[N]}=O_N(\delta^{N+1})
                     \quad\text{uniformly on }I .
\]
Here and below extend the coefficient functions off \(I\) to the circle
with at least \(N+1\) continuous derivatives, for example by matching
endpoint jets with cutoff polynomials. Only their derivatives on \(I\)
enter the equations. At order \(j\) the expression to cancel is
\[
        (T-R)u_j+d_j(\partial_s T)F+f_j ,
\]
where \(f_j\) is smooth and already determined, and the partial
derivatives are at \((1,s_0)\). The integral
\(\int(\partial_s T)F\,d\omega\) is positive because on \(I\)
both norms are at least one and at least one exceeds one.
First set \(d_j\) to make the mean zero, then solve for \(u_j\) as
above. At order one \(f_1=-(\partial_r T)F\), so
\[
        d_1=\frac{\int(\partial_r T)F\,d\omega}
                    {\int(\partial_s T)F\,d\omega}>0 .
\]
For the numerator use the homogeneous formula for \(F_{1,s_0}\).
Both letter derivatives at one have diagonal entries \(1/4\) and
off-diagonal entries \(1/2\). They send every nonzero vector in the
positive quadrant strictly into its interior. The derivative of
\(\int|\langle A v,w\rangle|^{2s_0}\,d\omega(w)\) is then positive
for unit \(v\) in the quadrant since \(\omega\) is not a point mass.

Integrate the residual against \(\omega_{1-\delta,s^{[N]}}\).
On \(I^c\) it is bounded, and \eqref{eq:escapequadrant} makes this
contribution smaller than any power of \(\delta\). The mean of
\(F^{[N]}\) stays bounded away from zero by positivity on \(I\).
The dual eigenvalue equation yields
\[
 \mathcal R_{s^{[N]}}(1-\delta)=R+O_N(\delta^{N+1}) .
\]
Convexity of \(s\mapsto\log\mathcal R_s(r)\) and its value
\(\log2<\log R\) at zero give a uniform positive lower bound for
the secant slope between \(s^{[N]}\) and \(s_c(r)\) when distinct.
The crossing is therefore \(s^{[N]}+O_N(\delta^{N+1})\).
Finally \(1-r_m\) is analytic in \(m^{-2}\) at zero, with leading
term \(2\pi^2m^{-2}\). Substitution proves \eqref{eq:pressurejets}
with \(B_1=2\pi^2d_1\).

\section*{Acknowledgment}
I asked for research on problems of established interest, with
the strongest previous results checked early and the scope
extended wherever a method allowed it. I also asked for parallel
work on independent problems and checks.
Astra, an AI assistant from OpenAI, selected the braid questions,
developed the determinant comparison, the crossing construction
and the extreme-value analysis, derived the endpoint expansions
and the count of actual crossings, found the transpose pairing
and derived the regularity obstruction, developed the Green
function estimates and the expansion at the parabolic limit,
checked the arguments,
prepared the computational checks and drafted the manuscript.

\end{document}